\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={A computational characterization of Turán densities of finite families},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{5\baselineskip}}{}{}
\newcommand{\F}{\mathcal F}
\newcommand{\Pp}{\mathcal P}
\newcommand{\G}{\mathcal G}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\eps}{\varepsilon}

\newcommand{\one}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\C}{\mathcal C}
\newcommand{\A}{\mathcal A}
\newcommand{\LL}{\mathcal L}

\newcommand{\cdeg}{\delta_{\mathrm{co}}}

\newcommand{\FIN}{\mathrm{FIN}}

\newcommand{\Eq}{\sim}
\newcommand{\co}{\cdeg}
\newcommand{\V}{\mathcal V}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\Zq}{\mathbb Z/q\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\ind}{\mathbf 1}

\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Gam}{\Gamma}

\newcommand{\LLlt}[1]{\mathcal L_{< #1}}

\begin{document}

\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries
A computational characterization of\\
Turán densities of finite families\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.0, 29 December 2026
\end{center}

\noindent\textbf{Abstract.}
As the uniformity varies, the codegree Turán densities of
single forbidden hypergraphs are exactly the reals in
\([0,1)\) admitting nondeterministic lower approximation
in time exponential in the requested precision. Finite
forbidden families with arbitrary position restrictions
give the same set. For every \(k\ge3\), time \(O(2^{cm})\) at precision
\(2^{-m}\) suffices for realization by a single
\(k\)-graph whenever \(c<k-1\).
The forward algorithm uses finite tables on ordered
forests to control every root, including roots with
repeated initial labels. Conversely, we encode computations
on levels of a weighted tree and sort tape accesses to
reduce the arity of the encoding. Bounded obstructions and
categorical products yield one forbidden graph. Rationality
and algebraicity of its density are each \(\Sigma^0_2\)-complete
in every open subinterval.

\section{The spectrum of finite forbidden families}\label{sec:main}

Gao, Pikhurko, Rong and Sun~\cite[Theorem 1.1 and
Conjecture 1.2]{GPRS} realized every rational codegree
density in \([0,1)\) by a finite forbidden family in
each uniformity at least three and asked for one forbidden
graph. The exact rational problem was resolved
in~\cite{Four,High}. We determine which real numbers are
possible if we allow the uniformity to vary. The answer
is the same even if the initial problem uses several
forbidden graphs and tests the edge count on arbitrary
intersections of position restrictions.

For a \(k\)-uniform hypergraph \(H\), the codegree of a
\((k-1)\)-set is the number of vertices completing it to an
edge. Write \(\cdeg(H)\) for the least codegree. For a finite
nonempty family \(\F\) of finite \(k\)-graphs, each with at
least one edge, put
\[
 \gamma(\F)=\lim_{n\to\infty}\ \max_{H}
                 \frac{\cdeg(H)}{n},
\]
where \(H\) runs over the \(n\)-vertex graphs containing no
member of \(\F\) as a subgraph. See Mubayi and
Zhao~\cite{MZ} for existence. Write \(\gamma(F)\) for
\(\gamma(\{F\})\), and \(\Gamma_k\) for the set of these
single-graph values.

Write \(\Gamma_k^{\mathrm{fin}}\) for the corresponding
finite-family spectrum. More generally, with \(\delta_\ell\)
the minimum number of edges through an \(\ell\)-set, put
\[
   \pi_\ell(\F)=\lim_{n\to\infty}
     \max_{G\ \F\text{-free},\ |V(G)|=n}
      \frac{\delta_\ell(G)}{\binom{n-\ell}{k-\ell}} .
\]
Here \(0\le\ell<k\) and each member of \(\F\) has an edge.
Exclusion is as a subgraph. Ordinary density is the case
\(\ell=0\), and codegree density the case \(\ell=k-1\).
See Mubayi and Zhao~\cite{MZ} and Lo and Markström~\cite{LM}
for the limits.

For \(c>0\) let \(\LL_c\) consist of the \(z\in[0,1)\) with
the following approximation property. A nondeterministic
Turing machine with a fixed finite number of tapes, on input
\(1^m\), halts on every branch in time \(O(2^{cm})\).
Each branch outputs an explicit binary fraction in \([0,1]\),
with
\begin{equation}\label{eq:def}
        z-2^{-m}\ \le\ \max_{\rm branches}\ \text{output}
                      \ \le\ z .
\end{equation}
Write \(\LL=\bigcup_{c>0}\LL_c\). Equivalently,
one may maximize over guesses of length \(2^{O(m)}\)
with a deterministic verifier running in time \(2^{O(m)}\).
The direction of approximation matters for this definition.

We write \(\LLlt{a}=\bigcup_{0<c<a}\LL_c\). The notation
measures time on a branch. In particular the definition
does not charge for enumerating all branches.

Let \(\mathfrak T\) be the set of Turán densities obtained
from the above families in all uniformities \(k\ge2\), with
any system \(\mathcal S\subseteq 2^{[k]}\) of position
restrictions in the sense of Reiher, Rödl and
Schacht~\cite{RRS}. Thus the test sets \(T\) of ordered
injective \(k\)-tuples are intersections of arbitrary
relations, one on each indicated set of positions. The
density \(\pi_{\mathcal S}(\F)\) is the supremum of the \(d\) for which arbitrarily
large \(\F\)-free \(H\) can meet
\[
 \#\{\text{ordered edges of }H\text{ in }T\}
              \ \ge\ d|T|-\eps |V(H)|^k
\]
simultaneously for all such \(T\), for each \(\eps>0\).
This includes ordinary density and every minimum
\(\ell\)-degree density, \(0\le\ell<k\), normalized by
\(\binom{n-\ell}{k-\ell}\). For a single restriction on
\(\ell\) positions see~\cite[Section 2]{Spec}. All these
densities are less than one by counting copies of a fixed
member of the forbidden family in the complete graph.

\begin{theorem}\label{thm:main}
We have
\[
       \mathfrak T=\bigcup_{k\ge3}\Gamma_k
         =\bigcup_{K\ge3}\bigcap_{k\ge K}\Gamma_k=\LL.
\]

For each \(k\ge3\) the fixed-uniformity inclusions are
\[
           \LLlt{k-1}\subseteq\Gamma_k
             \subseteq\Gamma_k^{\mathrm{fin}}\subseteq\LL .
\]
\end{theorem}

Thus even if we allow all finite families and all systems of
restrictions in choosing a number, we can recover it exactly
as the codegree density of one forbidden hypergraph in every sufficiently large uniformity. In
particular every polynomial-time computable number in
\([0,1)\) occurs for a single forbidden triple system.
For the lower approximation compute two extra places, subtract the error bound, round
down and clip at zero. Examples include
\(\exp(-\pi),\ \sum_{j\ge1}10^{-j!}\) and every real
algebraic number in this interval. For the exponential
example one can use Machin's formula and the exponential
series with polynomially many terms and rational arithmetic.

\begin{corollary}\label{cor:degree}
Fix any positive codimension \(s\). The set of minimum
\((k-s)\)-degree densities of single forbidden \(k\)-graphs,
as \(k>s\) varies, is \(\LL\). Each value occurs for every
sufficiently large \(k\).
\end{corollary}

The two directions of the characterization use different
finite objects. In one direction we guess a table approximating
a given extremal problem. In the other we must construct a
single forbidden graph whose density is exact. We state
the algorithmic results for individual inputs first.

\begin{theorem}\label{thm:degree}
For every \(k\ge2\), every \(0\le\ell<k\) and every finite
family \(\F\) of \(k\)-graphs as above there is a uniform
algorithm computing rational numbers \(L_m\) with
\[
              L_m\le\pi_\ell(\F)\le L_m+2^{-m}
                     \qquad (m\ge1).
\]
For fixed \(k,\ell,\F\), \(L_m\) is the largest output of a
nondeterministic machine running in time \(2^{O_{k,\F}(m)}\)
on input \(1^m\). The deterministic search takes at most
\(2^{2^{O_{k,\F}(m)}}\) steps.
\end{theorem}

\begin{theorem}\label{thm:uniform}
The conclusion of Theorem~\ref{thm:degree} holds with
\(\pi_{\mathcal S}(\F)\) in place of \(\pi_\ell(\F)\)
for every \(\mathcal S\subseteq2^{[k]}\).
\end{theorem}

The class is strictly smaller than the computable reals in
\([0,1)\). To see this, list all the finite inputs defining
\(\mathfrak T\). Start from a closed rational interval inside
\((0,1)\) and, at step \(i\), keep one of its two outer
quarters disjoint from a certified enclosure of the \(i\)-th
density of width less than a third of the interval length.
Such enclosures are uniformly available by Theorem~\ref{thm:uniform}. The limit is computable and misses
the entire list.

\begin{theorem}\label{thm:decision}
Fix \(k\ge3\). On input of one finite \(k\)-graph with an
edge, rationality and algebraicity of its codegree density
are each \(\Sigma^0_2\)-complete under computable many-one
reductions. Hardness holds with all output densities in any
prescribed nonempty open interval in \((0,1)\).
There is a dense set of rational \(p\) in \((0,1)\) for which
equality to \(p\) is \(\Pi^0_1\)-complete, even with the
promise that the density is at least \(p\).

For \(k\ge4\) this last assertion holds at every rational
\(p\in(0,1)\) other than the points \(1-1/h\), \(h\ge2\)
an integer.
\end{theorem}

Here \(\Sigma^0_2\) denotes predicates
\(\exists i\,\forall j\, R(x,i,j)\) with decidable \(R\)
on integers, and \(\Pi^0_1\) denotes the predicates with a
single universal quantifier. The reductions for rationality
and algebraicity distinguish rational from Liouville values.

The realization proof also gives a transfer which has no
computability hypothesis on its inputs. In particular a
single output is obtained even if the two inputs are
known only through finite families.

\begin{theorem}\label{thm:unconditional}
Suppose \(r,t\ge4\). For any \(x\in\Gamma_r^{\mathrm{fin}}\)
and \(y\in\Gamma_t^{\mathrm{fin}}\) with \(x,y>0\),
\[
                     (1/x+1/y)^{-1}\in\Gamma_{r+t-2}.
\]
Moreover, for \(r\ge3\), \(x\in\Gamma_r^{\mathrm{fin}}\)
and \(k\ge r+2\), one has
\[
                       \frac{x}{1+x}\in\Gamma_k .
\]
\end{theorem}

The proof will also handle \(r=3\) or \(t=3\) when suitable
completions exist on the opposite side. In the second assertion we can therefore
start with any finite family of triples and increase the
uniformity by just two. The forbidden graph will be a
product of bounded obstructions to a partition.

\subsection{Prior results and scope of the characterization}
Xiao and Yang~\cite[Theorem 1.1]{XY} constructed single
densities arbitrarily close to one generating any prescribed
real number field. They also proved denseness of single
codegree densities for \(k\ge5\) and found intervals in
the closures for \(k=3,4\)~\cite[Theorem 1.1 and
Appendix A]{Dense}. In uniformity four the first
version of~\cite{Four} proved density using a family
of maps on the closure. Its second version obtained
the exact rational construction, also included
in~\cite{High}. For \(k>\ell\ge2\), the finite-family
result of~\cite[Theorem 1.1]{Family} prescribes every
real algebraic number in \([0,1)\) simultaneously as
\(\pi_\ell\) and as \(\pi_{\mathcal S}\) for all systems
with \(|\bigcup\mathcal S|=\ell\).

Li and Liu~\cite[Theorem 1.1]{V2} proved a simultaneous
transfer in the same uniformity. For \(k\ge3\) and a
finite nonempty family with an edge in each member, one
connected \(k\)-graph realizes invertible transforms of
all its nondegenerate position densities at once. Here
nondegeneracy means that the downward closure of
\(\mathcal S\) misses a \((k-1)\)-set. The transforms
can be fixed given \(k\) and a bound on the orders
in the family. For codegree the transformed
value at \(a\) is \(1-(q+(1-a)^{-1})^{-1}\) for a
sufficiently large integer \(q\). In particular they
already obtained \(1-m/n\) for fixed positive integer
\(m\) and every sufficiently large \(n\)~\cite[Corollary
1.2]{V2}, with a connected witness. Their Section 7.2
observes that the transforms preserve transcendence
and, for codegree, the field generated over \(\Q\). Combined with the finite-family
examples of~\cite[Theorem 1.1]{LL}, this already yields
transcendental single codegree densities in every sufficiently
large uniformity. Here the target is specified in advance,
for example \(1/\mathrm e,\log 2,\pi/4\) in triples.
Our graph may depend on the chosen density, and its
uniformity may change. Question 7.4 of~\cite{V2} asks
for increasing functions independent of the order bound,
with a single graph in the original uniformity working
for all nondegenerate systems of the given family. Our
result concerns individual values and leaves this
simultaneity question open.

Li and Liu~\cite[Lemmas 2.1 and 2.2]{V2} also reduced
position densities to a limit of minimum row completion
probabilities. Our quantitative result is the finite-table
bound of Theorem~\ref{thm:tables} for general rooted
payoffs. It controls both directions of approximation
without assuming a rate of convergence in host order.
We include a symmetric one-domain proof of the application
to position systems in Section~\ref{sec:general}.
Li and Liu~\cite[Theorem 1.1 and Corollary 1.2]{TU}
obtained Turing universality for ordinary Turán problems,
including \(\Pi^0_1\)-completeness of equality with
a fixed graph. For \(k\ge3\) their comparison reduction
also sends two nonempty finite families to two connected
\(k\)-graphs preserving the signs of the differences for
all position systems simultaneously. They proved
undecidability
of comparison with a fixed rational threshold for finite
families for every positive minimum degree parameter in
sufficiently high uniformity~\cite[Theorem 1.2]{LL}.
The strict comparisons are computably enumerable by the
bounds above. Their work on arbitrary families~\cite{Spec}
allows infima over finite subfamilies. Every real in
\([0,1)\) occurs for arbitrary codegree families, even
with strict nonattainment on finite subfamilies in the
constructions of~\cite{LZ,GPRSt}.

The related construction in~\cite[Theorem 1.1]{Comp}
uses weighted paths to prescribe values in
\(\LL_{1/128}\) sufficiently close to one for ordinary
and \((k-2)\)-uniform density, in each \(k\ge3\).
In the converse here, minimum codegree lets us test a
numerical relation separately at every vertex. We use
this to control the error down a branching tree.

\subsection{Proof structure and earlier versions}
The table upper bound occupies
Sections~\ref{sec:localopt}--\ref{sec:general}. For the
converse we first implement a machine by local tests and
then realize the tests in codegrees. The reciprocal sum transfer of
Section~\ref{sec:transfer} uses paths in links to project
a partition. Section~\ref{sec:four} adds a test at a
neighbor whose label is forced by the shadows. This lets
us read \(k-1\) arguments on a root in uniformity \(k\ge4\).
For \(k=3\) the projection in Section~\ref{sec:single}
uses the columns of a product.
We give a second, integral construction for triples in
Sections~\ref{sec:boundary}--\ref{sec:integratepairs}.
Both constructions use the same projection, with a sharp
alignment threshold for the basic class. The proof of Theorem~\ref{thm:main}
is completed in Section~\ref{sec:all3}. Sections~\ref{sec:degree}
and~\ref{sec:effective} treat the degree transfers and
the arithmetic tests. In particular
Proposition~\ref{lem:local} makes the converse effective
locally, with the same exponent \(c<k-1\).

This version supersedes the mathematical accounts
in~\cite{Code,Flow,Tables} and the first version~\cite{Previous}.
The earlier versions remain available at the cited links.
It gives a common proof of their overlapping conclusions,
strengthens the exponent bounds, and determines the
alignment threshold for the unrestricted-link construction.

\section{Finite certificates for rooted extensions}\label{sec:localopt}

\subsection{The obstruction to sampling}

For ordinary density one can sample a bounded number of
vertices in a large construction and then blow up the sample.
The cost of collisions is small. In the minimum degree problem
one has to give a good degree to a root made up entirely of
vertices in \emph{one} class. In an ordinary blowup even two
such vertices have no common extension.

Consider triples. There may be a bit for each pair, as in the
construction taking the cyclic triples of a tournament.
Retaining random bits between vertices in different classes
accounts for some of the difficulty. We must also decide which
triples to put on two vertices of class \(i\) and one of class
\(j\). The choice has to work for every pair in \(i\).
A finite pattern may use several of these pairs at once and
also several pairs from \(j\). Maximizing the number of
completions for each pair separately risks admitting the
forbidden graph.

Finite color rules also occur in the palette theorems for \((k-2)\)-uniform Turán density.
See Lamaison~\cite{Lam} for triples and Lin, Sun, Wang and
Zhou~\cite{LSWZ} for general \(k\). There the colors are
on \((k-1)\)-sets and the objective measures the overall
fraction of allowed color tuples. The minimum here includes
roots of very low frequency. Even the way vertices separate
within a label will enter the rule.

Here is our solution in outline. Each vertex starts with one of
\(N\) labels and follows a descending path in a binary tree.
The first separation of two vertices of \(i\) supplies a place
to record how their joint interactions with other classes were
sampled. Only the separations seen by an edge enter its rule.
This allows the trees to be arbitrarily deep while the rule
is finite. A separate argument makes a minimum over
\emph{all} roots possible. At a late separation the auxiliary
colors used to test it are sampled on the many small classes
present at that time. A concentration estimate summable over
the separations controls the new error. Earlier errors stay
bounded independently of how far the construction continues.

The converse, deriving a table from a limit, is the main part
of the proof. When two vertices merge, their old variables
are taken very close together. A measurable function at a
pair of close arguments need not be determined by their
common limit. For example, the first binary digit at which
two arguments differ can determine which bit of a third
argument to read. Joint limits keep the missing information.
The issue is to reuse the resulting random variables when a
third vertex merges, including in rules on subsets which see
only one of the two merges. Sections~\ref{sec:limit}
and~\ref{sec:merge} give a general procedure for this step.

\subsection{A local optimization problem}

Fix \(t\ge k\). Let \(\Pp\) be a hereditary class of
\(k\)-graphs, closed under isomorphism and restriction to
induced subgraphs, with members of unbounded order.
A test consists of a root size \(0\le l<t\) and a rational
payoff \(f\), with values in \([0,1]\), on \(k\)-graphs on
the labelled set \([t]=\{1,\ldots,t\}\). At each ordered
\(l\)-tuple of distinct vertices of \(G\) use those vertices
in the first \(l\) positions. Fill the remaining \(s=t-l\)
positions uniformly without replacement from the other
vertices. The value at the root is the mean of \(f\) on the
induced labelled graph. For a list of \(p\ge1\) tests let
\(v(G)\) be the least value over all tests and all their roots.
Put
\[
             v_n=\max_{G\in\Pp,\ |V(G)|=n}v(G)
                 \qquad(n\ge t).
\]
Tests of smaller order can ignore the extra arguments.
For example one can impose lower and upper requirements on
several induced extension frequencies by using a frequency
and its complement, with rational affine adjustments.
The indicator of an edge, with \(t=k\) and \(l=\ell\),
gives the preceding degree problem.

\begin{theorem}\label{thm:tables}
Let \(b\ge\max(2^{16t},p)\) be an integer. There is a maximum
\(D_b\) of finite tables, defined in Section~\ref{sec:tables},
such that
\begin{equation}\label{eq:main}
          D_b-t/b\ \le\ \liminf_n v_n
           \ \le\ \limsup_n v_n\ \le\ D_b+2^{10t}/b .
\end{equation}
In particular \(v_n\) converges. The number of entries in a
table is \(b^{O_t(1)}\). The admissible tables depend only on
\(\Pp,k,t,b\), and their scores are rational. For an explicit
finite list of induced exclusions, testing a table for
admissibility takes \(b^{O_{t,\Pp}(1)}\) steps.
\end{theorem}

For (noninduced) exclusion of a family \(\F\) the test just
checks each \(F\in\F\) for containment, allowing extra edges
on its vertices. To obtain Theorem~\ref{thm:degree}, take
\(t=k,\ b=2^{m+16k}\) and \(L_m=\max(0,D_b-k/b)\).
Guess the table, give output zero on failure and otherwise
compute its lower bound. The two losses in \eqref{eq:main}
sum to less than \(2^{-m}\). With these parameters an
explicit binary fraction can also be returned, by rounding
down to \(m+2\) places. The deterministic algorithm enumerates
the tables. Neither algorithm has to find an exchangeable
representation.

\section{Tables on ordered forests}\label{sec:tables}

Use \(N=b^6\) initial labels, in the order \(1,\ldots,N\).
A finite history starts with some of these labels, each
represented by one point. In each step one active point
\(x\) splits into a left and a right child, consecutive in
the order. They replace \(x\). The points at the end are
the leaves. A history is thus a plane binary forest equipped
with a total order of its splits respecting ancestry.
The level in the individual tree will play no role.

Use two kinds of colors from \([b]\).
\begin{enumerate}
\item For each set \(A\) of leaves with \(2\le |A|\le t\)
choose \(\lambda_A\).
\item Just before a split \(e\) of \(x\), for each set \(S\)
of at most \(t\) active points containing \(x\), choose
\(\chi_{e,S}\).
\end{enumerate}
There is no proper coloring requirement.

To restrict to a set of leaves keep their ancestors. Suppress
a split unless both children have a retained descendant.
At a retained split the active points of the restriction are
identified with those active points of the original history
having retained descendants. Read the colors of their sets
at this very step. Keep the indicated leaf colors. This
operation is transitive. In particular, a split suppressed
before a later one does not change where the colors for that
later split are read.

Here is a small example of restriction. Suppose the leaves
in one label are \(u,v,w\). First \(u\) separates from
\(\{v,w\}\), then \(v\) separates from \(w\).
In a triple with another label \(z\), the pairs \(uv\)
and \(uw\) use the first split, while \(vw\) uses the second.
Thus the first two triples must use the same color at the
first split for the set consisting of the splitting point
and the active point of \(z\). The two leaf colors for
\(\{v,z\}\) and \(\{w,z\}\) can still differ. A comparison
of the three rules that resamples the first split for
each of them need not preserve an exclusion on four vertices.

A table \(T\) gives one bit for each such colored history on
\(k\) leaves. On any finite history it defines a \(k\)-graph
by reading the bit on the restriction to each \(k\)-set.
It is admissible if every graph so produced belongs to \(\Pp\).
We shall use the following elementary facts.
\begin{enumerate}
\item Admissibility for a list of forbidden induced graphs
can be checked by trying every history on just the vertices
of each forbidden graph and testing for an induced copy.
This follows by restriction. The same argument works for
ordinary subgraphs.
\item A history with \(u\) leaves has at most \(u-1\) splits.
Consequently at fixed \(u,t\) it has a bounded number of
discrete choices apart from the labels and the color entries.
There are at most \(N^u\) choices of labels per shape and
at most \((u+1)2^u\) colors to give. The bounds on table size
and checking time in Theorem~\ref{thm:tables} follow.
\end{enumerate}
For finite collections of inputs these checks use no limits.

\subsection{The score}

Take a test and a history \(R\) of its \(l\) root vertices
with an assignment of the ordered positions, including all
its colors. For \(l=0\) use the empty history. Draw \(s\)
independent uniform initial labels. If they are not distinct
and outside the labels of \(R\), score zero in this draw.
Otherwise assign them to the new positions in draw order,
adding singleton trees in the initial label order. Retain the split order of \(R\) and choose
all remaining colors independently and uniformly. The score
\(D(T,f,R)\) is the expectation of \(f\) with this convention,
using \(T\) to read all edges. Define
\[
          D(T)=\min_{f,R} D(T,f,R),\qquad
          D_b=\max_{T\ {\rm admissible}}D(T).
\]
The existence of admissible tables will also follow from the
proof. The score can be computed by enumeration. For later use
we record, for our \(b\), the bound
\begin{equation}\label{eq:rootcount}
            \#\{(f,R)\}\ \le\ b^{2^{6t}}.
\end{equation}
Indeed there are at most \(t^{5t}\) choices for shapes,
ordered positions and the order of the splits, then at most
\(N^t\) choices for the labels, \(b^{(t+1)2^t}\) choices for
the colors and \(p\le b\) tests. The shape bound follows
also by choosing the initial number of points, specifying
the point to split at each step and permuting the final
points.

\subsection{Simultaneous realization at all roots}
\label{sec:down}

\begin{proposition}\label{prop:down}
For every admissible \(T\), \(\liminf_n v_n\ge D(T)-t/b\).
\end{proposition}

\begin{proof}
Start all \(N\) trees, each of mass \(1/N\). Split one
largest point at a time, breaking ties from the left, into
two children of equal mass. Just before the \(e\)-th split
there are \(M=N+e-1\) active points and their masses are at
most \(2/M\), since the largest mass is at most twice the
smallest. A random path consists of its initial label, chosen
uniformly, and independent fair choices of children. Distinct
sampled paths separate almost surely. The restriction to
finitely many such paths is well defined, with only finitely
many visible splits.

We first fix colors \(\chi\) throughout this infinite
construction. We want the score estimate to hold conditional
on each choice of root paths and root leaf colors, when the
\(s\) additional paths are sampled independently and the
new leaf colors are uniform and independent. Continue to
give zero on failure of the condition on their initial labels.
The visible splits then come entirely from the root paths.

Initially choose all the \(\chi\)'s independently and uniformly.
For fixed root paths write \(e_1<\cdots<e_a\) for their visible
splits. Fix all colors on the root as \emph{parameters},
even the root colors \(\chi\). For \(0\le j\le a\) define \(B_j\)
as the score with the following convention. At the first
\(j\) visible splits, read the actual random colors for sets
meeting a new path. At the remaining splits average over
independent uniform colors at those places. Always average
over new paths and over all missing \(\lambda\)'s. We have
\(B_0=D(T,f,R)\). Each \(B_j\), with the parameters fixed,
has conditional mean \(B_{j-1}\) over the colors at \(e_j\).
The sets to be colored there are distinct for each successful
draw of paths.

Set \(e=e_j\). Condition on all earlier colors. At step \(e\)
group the independent colors used in \(B_j\) by the first
active point in their set whose initial label is outside the
root labels. Only sets with such a point are used as random
inputs. Altering a group changes \(B_j\) by at most \(2s/M\),
since a change can matter only when one of the \(s\)
paths goes through its indexing point.
There are at most \(M\) groups. The bounded differences
inequality gives
\begin{equation}\label{eq:conditional}
     \Prob(B_j<B_{j-1}-1/b)\le
                      \exp\{-M/(2t^2 b^2)\}.
\end{equation}

It is important here to count the conditions at a step without
a bound on the last split of the root. The abstract colored
root history, \(j\) and the active locations of each root
position just before \(e\) suffice. They determine all earlier
locations by ancestry. At later visible splits only the
abstract root history and independent colors enter the
average. In particular the order of each new point relative
to any root point is already fixed by its initial label.
Thus at most
\[
                    t b^{2^{6t}} M^t
\]
conditions are needed at this step. The sum over all \(M\ge N\)
of this bound times \eqref{eq:conditional} is less than one.
Indeed, for \(M\ge b^6\) and \(b\ge2^{16t}\),
\[
       \log t+2^{6t}\log b+t\log M \le M/(4t^2 b^2),
\]
as is seen at the left endpoint and then by differentiation.
The remaining geometric sum is at most
\(8t^2b^2\exp\{-b^4/(4t^2)\}<1\).
Fix colors avoiding all failures. We can now use the actual
root colors among the parameters. Since \(a\le t-1\), the
desired conditional expectation is at least \(D(T)-t/b\).
Restoring the discarded draws can only increase it.

Finally sample \(n\) paths independently and assign the leaf
colors of all required subsets independently. The graph belongs
to \(\Pp\) by admissibility. At a fixed ordered root condition on
its paths and leaf colors. Payoffs on disjoint ordered
extensions are then independent, identically distributed and
bounded by one. Their average over \emph{all} ordered
extensions has lower tail at distance \(u>0\) from its
conditional mean bounded by
\[
                   \exp\{-2\lfloor(n-l)/s\rfloor u^2\}.
\]
Indeed use successive disjoint blocks of a random permutation
of the other vertices. The full average is the conditional
average over permutations. Jensen's inequality for the
exponential transfers the usual Hoeffding bound for blocks.
Take \(u=n^{-1/4}\) and sum over at most \(p n^t\) roots.
\end{proof}

\section{Joint limits and conditional means}\label{sec:limit}

All random seeds below are independent and uniform on
\([0,1]\) unless a dependence is specified. Equal names mean
the same seed. A formula is a measurable finite-valued function
of a finite list of seeds, with repeated arguments identified.
A list of formulas is evaluated jointly, using this convention
also across formulas. The output may be a labelled graph.

We recall the representation of exchangeable arrays, then
record precisely how we take a joint limit. The indices in that
limit will be \emph{seed names}. For example the input attached
to a vertex and the input attached to a pair of vertices are
two separate indices. This is useful when the two inputs occur
in some of the same formulas.

\subsection{Exchangeable representations}

An array indexed by \(\mathbb N\) is exchangeable if its
law is invariant under finite permutations of the indices.
It is dissociated if its restrictions to disjoint sets are
independent. We use the Aldous--Hoover representation in the
following form~\cite[Theorem 7.22, p.~325]{Kal}.
See also~\cite[Theorem 2.8]{CT} for finite relational signatures. For a
dissociated exchangeable array of bounded arity with standard
Borel values one can take independent uniforms \(W_I\) for
nonempty finite sets of indices of size at most the arity.
Each entry on an ordered tuple with set of indices \(S\)
is a measurable function of the \(W_I,\ \varnothing\ne I\subseteq S\),
with the arguments referred to the positions in the tuple.
The same representation works jointly for finitely many
arrays. Random orders on subsets, when used, can be generated
by independent parts of the uniforms, using independent
singleton marks to give a reference order. For general
exchangeable laws there is also a global seed \(W_\varnothing\).
One may combine coordinates of lower arity into an array of
the maximum arity by using tuples with repeated indices, or
work with several relations at once.

For clarity, the global seed can be fixed when the marginal
of interest is dissociated. For any cylinder event take copies
on two disjoint sets. The variance, over the global seed, of
its conditional probability is zero by independence. Apply
this to a countable determining class. This argument also
allows several dissociated marginals of a joint law to be
retained at once.

\begin{lemma}\label{lem:extend}
Suppose some coordinates of a dissociated exchangeable array
have already been represented equivariantly, using independent uniforms
\(V_I\) on nonempty subsets as above. This representation may
be retained in a representation of the whole array by adding
independent uniforms on nonempty subsets. The assertion
includes coordinates which are themselves independent uniform
marks on the individual indices.
\end{lemma}

\begin{proof}
Join the given seeds and the full array by conditional
independence over the coordinates already represented.
This law is exchangeable, by uniqueness of conditional laws
up to null sets. Represent it using \(W_I\) and fix the global
seed so as to retain both the original law of the full array
and the independent law of the \(V_I\). The relations expressing
the old coordinates as the specified functions of \(V\) also
hold almost surely. Here and below several uniforms on the
same set are treated as one, using the standard identification
of atomless standard probability spaces.

For each \(a\), the variable \(V_I\) on an \(a\)-set is
independent of all \(W_J\) on its nonempty proper subsets
\emph{jointly}. To see this, quantize \(V_I\) by any finite
partition and write \(X_I\) for the result. Quantize the
\(W_J\)'s on smaller sets by finite partitions, identical at
each size, writing \(Y_{<I}\) for those inside \(I\).
On \(n\) indices their total entropy is \(O(n^{a-1})\).
By independence of the \(X_I\) and the chain rule,
\[
 \binom na H(X_I)
       \le O(n^{a-1})+\binom na H(X_I\mid Y_{<I}).
\]
Exchangeability makes the conditional entropies equal.
Let \(n\to\infty\) and refine the partitions. This proves
the assertion, including the trivial case \(a=1\).

Now take the specified independent \(V_I\)'s as inputs.
In increasing order of size, sample \(W_I\) given \(V_I\)
and the earlier \(W_J\)'s on proper subsets, using a new
independent uniform on \(I\). In the joined representation
the \(W_I\)'s at a fixed size are independent given the
lower levels, and \(V_I\) is a function only of \(W_I\)
and its lower levels. The preceding independence therefore
gives exactly the required joint law by induction. The
sampling kernels may use a reference order from the
singleton uniforms already sampled, sorting the arguments
before using the kernel. This gives functions consistent
under relabelling. The original functions of \(V\) remain
unchanged.
\end{proof}

\subsection{Limits on lists of inputs}

\begin{lemma}\label{lem:limits}
Let \(g_n\) range over a finite list of sequences of formulas
of fixed arity, each sequence with its own fixed finite
discrete output space. Take all their evaluations on ordered
lists of distinct indices of a countably infinite supply of seeds \(U_i\).
Along a common subsequence the joint laws, including the
\(U_i\)'s, converge on every finite list. The limit formulas
may use
\[
             U_i\ (i\in I),\qquad
             V_J\ (\varnothing\ne J\subseteq I)
\]
on an input list with set \(I\). The new \(V\)'s are independent
uniforms, independent also of the old seeds.
A previously represented sublist, along whose subsequence
we work, may retain its representation, with a further
independent collection for the additional formulas.

If \(g_n\to g\) in probability on independent inputs, that
limit formula can be kept as \(g\) of the original inputs.
Finally, mark some input positions internal. Suppose a payoff
on the output has conditional expectation at least \(d\)
given the internal inputs, almost surely for each \(n\).
The same holds for the limit given all seeds indexed entirely
by internal inputs.
\end{lemma}

\begin{proof}
Take a subsequence by compactness of the product of compact
mark spaces and finite discrete output spaces. Overlaps of
the lists are included in this joint convergence.
Exchangeability and dissociation pass to the limit.
Apply the representation and Lemma~\ref{lem:extend}, retaining
the input marks and any earlier representation. Convergence
in probability gives the asserted joint law with the
original inputs, even for merely measurable \(g\).

For the last assertion hold the internal indices fixed and
make \(m\) copies of the other positions on disjoint new
indices. Before passage to the limit the probability that
the average payoff is less than \(d-u\) is at most
\(\exp(-2mu^2)\) for payoffs in \([0,1]\). This bound passes
to the limit for each fixed \(m\). In the representation of
the limit these copies are independent and identically
distributed conditional on all the internal seeds. The law
of large numbers gives the claim. Other bounded payoffs
follow by rescaling.
\end{proof}

This version is also used with inputs of several specified
kinds. We simply list the arguments in the required order
and apply the lemma with a single supply of seeds. A name
appearing twice in a formula is first made a single argument.
There are finitely many equality patterns for any bounded
list. If two formulas share a set \(J\) of argument names,
both read the same \(V_J\) from each collection they use.

\subsection{A law at the extremal value}

Put \(d=\limsup_n v_n\). Take a sequence realizing this
limsup and the limit law on every finite sample of distinct
vertices, passing to a subsequence. This law is exchangeable
and dissociated. The latter follows by comparing disjoint
samples to independent samples, for which the probability
of any intersection tends to zero. It is supported on
\(\Pp\) at each finite order.

Use the representation to obtain a formula for each edge
on the seeds of the nonempty subsets of its vertices.
The induced graph on any \(t\) positions is a formula on
the seeds of their nonempty subsets. At every test, the
expectation of the payoff conditional on all seeds inside
the root is at least \(d\) almost surely. Indeed take \(m\)
disjoint extensions of one root. In the finite graphs this
sampling differs by \(o(1)\), for fixed \(m\), from independent
extensions conditional on the root. Use the proof of the
last assertion of Lemma~\ref{lem:limits}. We keep both the
edge formula and the induced graph formula. This lets us
carry their agreement as a probability-one statement
while using the conditional assertion for a whole payoff.

\section{Merging two active points}\label{sec:merge}

We prove a lemma for the exchangeable law just obtained.
The numerical choice of \(N\) will only matter in
Section~\ref{sec:sample}. In the lemma a random table uses
a supply of independent seeds whose names refer to the
initial labels. Each name has a nonempty support, the set
of labels actually specified by the name. Thus all seeds
used by a history on initial labels \(I\) have supports
inside \(I\), and the same names are available when \(I\)
is included in a larger ordered set. We refer to the use of
a seed by its name as reading a variable.

For a test history call the \(s\) extra positions external
if they occupy singleton trees in distinct labels outside
the root labels. A color entry touches the exterior if
its set contains one of these points. We call the coloring
separated for this test if every entry touching the exterior
has a color different from all other entries. The entries
wholly on the root may agree arbitrarily. This requirement
on the exterior will cost only \(O_t(1/b)\) in the score.

\begin{lemma}\label{lem:merge}
For each finite ordered set of initial labels and every \(b\)
there is a random table, given by formulas on the seeds
described above, with the following properties.
\begin{enumerate}
\item Almost surely the table is admissible.
\item For each separated test history with external positions,
the conditional expected payoff is at least \(d\) almost
surely given all variables with supports inside the root
labels. Here the history, the assignment of the positions
and every color are held fixed.
\end{enumerate}
\end{lemma}

The first property must hold for histories much larger than
\(t\). We use the same formulas on sets of at most \(t\)
leaves in all such histories. The construction that ensures
this consistency occupies the rest of this section.

\subsection{The variables at a cut}

Read a history backwards, merging the children of a split.
At any cut, a formula on a selection of leaves has one active
argument for each point with selected descendants. The
formula knows the part of the restricted history already
read, including its colors. Its \emph{depth} \(h\) is the
number of visible splits read. For a selection of \(u\)
leaves it has \(u-h\) active points. We use \(u=k,t\),
keeping the graph on the selected leaves with its ordered
positions in the case \(u=t\). The ordered positions can
be assigned to the leaves in every way.

The independent seeds at a cut are called the resident
variables. A name consists of a nonempty set \(S\) of
active points and a descriptor on this ordered set. Different
descriptors on the same set give independent variables. To
make the naming precise, a descriptor is a finite expression
in which the only names of points are the positions in \(S\).
Transport to another ordered set of the same size replaces
those positions in order. We also speak of the name itself
as an expression with the actual points inserted.
In particular the support is part of the name. A variable
with support \(S\) is one variable regardless of how many
other active points the formula has.

Resident variables have levels. A depth \(h\) formula uses
levels from 0 to \(h\). At the leaves, on a set \(S\) of
size at least two we use the level zero name
\((S,\lambda_S)\), and on a singleton just its one level
zero name. With any fixed coloring these give exactly the
law of Section~\ref{sec:limit}. The descriptors for higher
levels are specified below. They include one distinguished
color of the split where the variable was first made
resident. This color is retained when moving the name to
a new cut.

At one backwards step write the two children as \(x_0,x_1\)
and their parent as \(x\). A formula seeing at most one
child is to pass unchanged to the preceding cut, with
its variables carried by the order-preserving replacement
\(x_i\mapsto x\) if applicable. This is the \emph{invisible}
case. For a formula seeing both children we make a new
formula of depth \(h+1\). We require two properties of the
operation.
\begin{enumerate}
\item On any finite collection of formulas at this step,
any probability-one restriction on their joint discrete
outputs still holds after the operation. The formulas can
have different depths, and either case of visibility may
occur in the same collection.
\item In a separated test, when neither child is external,
the lower bound on conditional expectation given the
variables supported on the root passes to the new formula.
\end{enumerate}

The following fact about separated tests will be used
throughout. At a cut, two different resident names in the
same formula touching an external point cannot become the
same by carrying sets with just one child to the parent.
Here we include the unaffected names in the comparison.
Indeed an original nonsingleton variable touching the
exterior retains its leaf color. Each positive-level
variable touching the exterior retains the distinguished
color assigned at its creation, on its whole support at
that step. The support is carried by bijections at each
step of inheritance. It therefore still touches the exterior
exactly when it did then. If the two names could coincide,
their levels and distinguished colors agree. For positive
levels this means birth at the same step on the very same
set, by separation. For level zero it means the same original
set, with singleton variables immediate. From the same
support both names have followed identical transports,
which preserve any distinction of descriptors. This proves
the fact. In using it inductively the new variables below
are always given the color of their entire support, even
when this support was assembled from several old names.

\subsection{One step with temporary variables}
\label{sec:temporary}

For \(u,r\in[0,1)\) put
\[
         C_n(u,r)=2^{-n}(\lfloor 2^n u\rfloor+r).
\]
For independent uniforms \(U,R\) this is uniform and within
\(2^{-n}\) of \(U\). We ignore the null endpoint. Make the
following substitutions simultaneously on the whole cut.
\begin{enumerate}
\item Names seeing neither child are unchanged.
\item For a name \(a\) seeing exactly one child, let
\(\bar a\) be its transported resident name at the parent
cut. Use \(C_n(U_{\bar a},R_a)\).
\item For a name \(a\) seeing both children, use \(R_a\).
\end{enumerate}
The \(R_a\)'s are fresh uniforms, one per distinct
child-side name needing them. Their names distinguish
the children. In all cases the substituted vector on any
finite list of distinct original names has a law absolutely
continuous with respect to independent uniforms. Indeed,
conditional on the parent variables the new tails are
independent with densities on intervals, while the unchanged
variables are themselves distinct independent uniforms.
Consequently null events of the original vector remain null.

For an invisible merge, the effective input names after
transport are distinct within the formula. Thus the output
converges in probability to the original formula on the
transported variables. To check this for measurable functions,
approximate them in probability by functions of finitely
many binary digits on product measure. Both input vectors
have that product law and the indicated digits eventually
agree.

For the visible merges use Lemma~\ref{lem:limits} on the
substituted formulas, keeping the invisible ones as just
described. A list for the lemma contains the unchanged and
transported variables actually used and the fresh \(R_a\)'s
actually used. A new independent variable is indexed by a
nonempty subset \(J\) of that list and by its collection in
the lemma. In particular if two formulas use the same such
\(J\), they share its variable in that collection.
The probability-one restrictions pass to this limit, since
they are on finitely many discrete outputs.

Call the \(R_a\)'s and the additional variables temporary.
Assign their supports at the parent cut as follows.
\begin{itemize}
\item for \(R_a\) take \(x\) and the parent images of the
points named in \(a\),
\item for a limit variable take \(x\) and the union of the
supports of the names in \(J\).
\end{itemize}
In particular every temporary support contains \(x\).
All of these names are local to the formula whenever used.
The variables coming from the representation account for
possible dependencies between any sublists of the input,
including sublists that omit the tails.

For a separated test in which the split is internal, classify
an input as internal if its support is contained in the
active root points. Distinct substituted variables touching
the exterior are independent uniforms independent of all
internal inputs, by the fact about transports above.
The internal vector may have dependent entries, but has
a density on its original coordinate space. The conditional
bound therefore holds given all internal inputs after the
substitution. The limit part of Lemma~\ref{lem:limits}
preserves this bound, since a subset \(J\) of arguments is
entirely internal exactly when the support just assigned
to its new variable is internal. This proves the desired
assertion at this intermediate stage.

\subsection{Placing the temporary variables at the parent}
\label{sec:place}

A fresh variable indexed by the actual split would let a rule
distinguish two occurrences of the same restricted history
in different parts of an ambient forest. A table must use the
same bit on both. We therefore place all new variables on
the parent cut in a way that uses only local data.

We give temporary variables positive levels. The following
allocation is used, with the simultaneous choice of limit
representations justified in Section~\ref{sec:joint}.
\begin{enumerate}
\item \(R_a\) has level one greater than the level of \(a\).
\item In the initial joint limit of Section~\ref{sec:temporary},
take the representations in increasing input depth \(j\).
A collection of extra uniforms first introduced at depth
\(j\) has level \(j+1\). A deeper formula can use both
the old and the new collections.
\end{enumerate}
Thus the temporary variables of a formula of input depth
\(h\) have levels at most \(h+1\). It still has its resident
inputs of levels at most \(h\).

We specify an injective assignment \(A\mapsto a(A)\) of the
temporary names at the step to resident names of the same
support and level. Injections here concern just the temporary
names of this step. Their images need not be disjoint from
the inherited resident names. With \(S\) the support of \(A\)
the descriptor is
\begin{equation}\label{eq:name}
  \big(\text{level},\,\chi_{e,S},\,
           \text{position of }x\text{ in }S,\,
           \text{description of }A\text{ on }S\big).
\end{equation}
For a tail \(R_a\) the description records the tail operation
and \(a\), writing either or both child names as \(x_0,x_1\).
For a limit variable record the operation, the collection
and the set of its argument names, using the same convention
recursively. Operations include their stage number within
this merge. A resident name appearing in a description
includes its descriptor and the positions of its support.
The same convention applies to tails and limit variables
made below. One may sort finite sets of expressions
lexicographically after putting in the positions.
These instructions recover \(A\) from \(a(A)\) at this
step and require only the indicated split color in addition
to data already present. No ambient step number is recorded.

A double use of the same resident variable is the reason we
need more than one level. Consider an input of depth one.
One of its inherited variables could already be \(U_{a(A)}\)
for a level one variable \(A\) created in the first limit.
Yet that limit used \emph{independent} values for the two.
A constraint known almost surely says nothing about the
diagonal where they are equal. We will approach the diagonal
and keep the resulting extra randomness at level two. This
has to be done while the original depth zero formulas acquire
exactly their previously specified depth one versions.

Proceed by stages \(r=1,2,\ldots\). At stage \(r\) place
all temporary variables of level \(r\). In place of each
one use
\begin{equation}\label{eq:place}
                         C_n(U_{a(A)},R'_A)
\end{equation}
with new independent tails. All resident inputs remain
unchanged, as do temporary inputs of other levels.
This substitution again has an absolutely continuous law
on every finite list of distinct input variables, by
injectivity on the placed variables and the fresh tails.
Take a new joint limit as in Lemma~\ref{lem:limits}.
Expressions of input depth \(h<r-1\) are already finished.
For \(h=r-1\) there is no inherited or previously placed
resident variable of level \(r\). Hence in each of those
formulas we may simply substitute \(U_{a(A)}\), by the
binary approximation argument. In particular they are
finished at this stage.

For depths \(j\ge r\) the new tails \(R'_A\), if needed,
are temporary variables of level \(r+1\), with the same
support as \(A\). The additional collections for the new
limit, introduced in increasing depth \(j\ge r\), receive
level \(j+1\). Each new limit variable has support \(x\)
together with the supports of its argument names, as before.
Record \(r\) in the operation to distinguish different stages.
No new temporary variable has level at most \(r\).
For a depth \(h\) input the last possible stage is \(h+1\),
at which plain substitution suffices.

At the last stage for a formula, plain substitution means
the limit of the same smoothing used for the whole list.
Distinctness of the targets and their absence from the
remaining inputs are needed only within the formula being
finished. Another formula, even one invisible at this step,
may already use a target. Each finished coordinate converges
in probability to its prescribed function of the input marks.
A union bound gives joint convergence on finite sets of such
coordinates, including shared targets. If other coordinates
still require a limit, Lemma~\ref{lem:limits} retains the
finished functions with the input marks.

At each stage the statements about joint restrictions and
conditional means continue to hold. For the former, use
absolute continuity and joint convergence. For the latter,
in a separated test a placed variable touching the exterior
cannot have the name of an inherited one. Its distinguished
color is from a new entry touching the exterior. It cannot
coincide with one placed at the same stage by the injection
in \eqref{eq:name}, or with one from a different stage by
level. Consequently in \eqref{eq:place} all inputs touching
the exterior still have joint product law, independently
of the internal inputs. Only the latter can see a diagonal
in the limit. Apply the last part of Lemma~\ref{lem:limits}
as in the initial substitution. This also explains why
requiring distinct colors \emph{within} the root would be
too strong. Its colors are fixed when taking a minimum.

For example, on leaves \(u,v,w\) in a single label, suppose
\(v,w\) separate last. In the backwards reading, the seed
of \(v\) becomes \(C_n(U_y,R_0)\) at their parent \(y\),
and that of \(w\) becomes \(C_n(U_y,R_1)\). In the first
limit a new variable may be indexed by the one-element
list \(\{U_y\}\). After placement its name refers just to
\(y\), its level and operation, and the split color on
\(\{y\}\). At the next merge, of \(u,y\) into \(x\), this
name is transported to \(x\). The very same kind of limit
variable can now be made from \(\{U_x\}\) in the joint
limit with the depth zero rules. If the two singleton
split colors agree, it is to be placed on the transported
name. In a depth zero rule ordinary substitution suffices.
In the rule already carrying the first merge both values
can be present. Stage one in \eqref{eq:place} keeps a new
tail and permits a new joint limit for that rule. Stage two
places the remaining variables without a further collision.
The construction treats the two kinds of rules at the same
step, even if one will only be used on a smaller selection
of leaves.

\subsection{Consistency of the choices}\label{sec:joint}

Here are the induction and the order of choices in detail.
They ensure that a formula used alone and the same formula
used with deeper ones have identical realizations, including
their dependence on all shared seeds.

Start with the depth zero formulas. Suppose formulas through
depth \(h\) have been constructed, together with the initial
limit and the placement stages for all transitions from
depths \(j<h\). To construct the transitions from depth \(h\)
use the following procedure.
\begin{enumerate}
\item At the initial substitution, add all sequences from
depth \(h\) to the earlier list. Use a subsequence of the
one already chosen for that substitution. The joint limit
extends the old joint law, including the arguments.
By Lemma~\ref{lem:limits} retain the old representations
and use a new collection of level \(h+1\) for the extension.
The tails from the substitution itself have the levels
specified above.
\item In order \(r=1,\ldots,h\), do the same at placement
stage \(r\), now using the sequences defined by the
representations just chosen at the preceding stage.
The sequences on old formulas are unchanged. Thus one
can pass to a subsequence of the one used earlier at
stage \(r\) and keep those representations. The additional
collection has level \(h+1\). If the earlier stage needed
only plain substitution, include that limiting formula,
which is already prescribed as a function of its inputs.
\item Stage \(h+1\) uses plain substitution. This gives
the required depth \(h+1\) formulas for visible merges.
\end{enumerate}
For \(h=0\) the lists being extended are empty. The initial
limit is followed by plain placement at level one. Each
induction uses only earlier choices and finitely many
applications of the limit lemma. One can use the same
ordering of input slots whenever a formula is repeated,
for example by the ordered points and their descriptors.

To spell out the joint aspect, apply the limit lemma at
each stage to the abstract lists of \emph{distinct} inputs.
Its representations are on a countable supply of indices,
so that a collection already in use supplies its variables
also on any new sets of argument names of the appropriate
sizes. The indices are instantiated by actual names only
when reading a finite history. At an initial substitution,
two inherited names may have the same parent image.
At a placement, a proposed name may already be an input.
The list on which we take the limit identifies these
coincidences in the actual arguments of \(C_n\), retaining
the distinct tails. Which names coincide is determined
inside the restricted history by the naming rule. Across
different lists any overlap is allowed by the limit lemma.
In particular a formula of depth zero can share variables
from its first joint limit with a depth two formula at
the same merge. Treating the two limits separately with
new independent representations would lose this property.

For fixed \(b,t\) all these lists are finite up to ordered
relabelling. At most \(t\) points occur in a formula, with
at most \(t-1\) visible steps. A substitution introduces
at most one tail per affected argument. Each limit adds
at most one variable per nonempty subset of the input
list per collection. Taking the union over the finitely
many colors, orders and earlier histories gives the next
finite list. No bound on the order of a forbidden graph
enters this construction. In particular the large internal
lists will never have to be enumerated when testing a table.

\begin{proof}[Proof of Lemma~\ref{lem:merge}]
Use the resulting formulas at the initial labels, with
independent resident variables there, to produce all the
table entries. Fix a finite colored history of arbitrary
order. At its leaves consider all edge formulas and all
induced \(t\)-vertex formulas. Initially the graph belongs
to \(\Pp\) almost surely and the latter formulas agree
with their edges. Now merge points in reverse chronological
order. At any one step all visible formulas, of whatever
depth, and the invisible ones are covered by the joint
construction. The two probability-one statements therefore
persist. At the initial labels these are exactly the
outputs on the restrictions of the given history. Invisible
steps just carried names by order-preserving maps, and every
visible step used the colors on precisely its retained
sets. There are only countably many finite histories and
colorings. Almost surely all the assertions hold together,
which proves admissibility and the required agreement.

For the second assertion apply the conditional statement
to the \(t\)-vertex payoff, starting at the leaves. All
its visible merges are internal. At the end the resulting
graph is almost surely the one read from the edge table by
the first assertion. Variables supported inside the root
but not used by a formula are independent of its inputs
and can be included in the conditioning.
\end{proof}

\section{Sampling a finite table}\label{sec:sample}

\begin{proposition}\label{prop:sample}
For the class and tests of Theorem~\ref{thm:tables},
\(D_b\ge d-2^{10t}/b\).
\end{proposition}
\begin{proof}
Use the random table of Lemma~\ref{lem:merge} on \(N=b^6\)
initial labels. Fix \(f,R\) in the score calculation and
condition on all seeds supported inside its initial labels.
Write \(q\le l\) for their number, counting labels. On a
fixed ordered list of \(s\) distinct labels outside these
\(q\), average the payoff over the missing colors.
There are at most
\[
                       L=(t+1)2^t
\]
entries in all. For each pair of entries with at least one
missing, the probability that they have the same color is
\(1/b\). It follows from the conditional conclusion of the
lemma and the nonnegativity of the payoff that the conditional
expectation of this average is at least \(d-L^2/b\).
This holds almost surely for every list.

Disjoint lists of new labels use disjoint sets of seeds
apart from the conditioned ones. To see this directly, a
shared name must have its entire support in the intersection
of the two sets of labels, which contains only root labels.
Use the random permutation argument from
Proposition~\ref{prop:down} on the \(N-q\) available
labels. It applies also to independent variables with
different means satisfying the same lower bound.
The probability that the average over distinct lists falls
below \(d-(L^2+1)/b\) is at most
\[
                     \exp\{-2\lfloor(N-q)/s\rfloor/b^2\}.
\]
The missing probability in the actual score from a collision
of labels is at most \(t^2/N\).
By \eqref{eq:rootcount} a union bound is less than one,
since \(\lfloor(N-q)/s\rfloor\ge N/(2t)\).
Thus some admissible table gives
\[
             D(T)\ge d-\frac{L^2+1}b-\frac{t^2}N
                    \ge d-2^{10t}/b.
\]
\end{proof}

Propositions~\ref{prop:down} and~\ref{prop:sample} give
Theorem~\ref{thm:tables}. The cost of collisions in the
last proof was charged only on draws of new labels or new
colors. This is why the estimate is uniform in the
forbidden family and does not depend on the probability
that a particular root pattern occurs.

\section{Uniformity conditions as rooted problems}
\label{sec:general}

For \(k\ge2\) let \(\mathcal S\) be any family of subsets of
\([k]\). Choose an arbitrary relation \(Q_S\subseteq V^S\)
for each \(S\in\mathcal S\). Write \(K(Q)\) for the ordered
tuples \(v\) of distinct vertices with \(v|_S\in Q_S\)
for all these \(S\). For a \(k\)-graph \(G\) on \(n\) vertices
the density test is
\begin{equation}\label{eq:rrs}
       \sum_{v\in K(Q)} \big(\one_G(v)-d\big)\ge-\eta n^k
                         \qquad\text{for every }Q ,
\end{equation}
where \(\one_G(v)\) is the edge indicator. In the notation
of Reiher, Rödl and Schacht~\cite[Definitions 2.1 and 2.2]{RRS},
\(\pi_{\mathcal S}(\F)\) is the supremum of \(d\in[0,1]\)
for which, for every \(\eta>0\), there are arbitrarily large
\(\F\)-free graphs satisfying \eqref{eq:rrs}. The original convention allows
repetitions. Deleting those tuples increases the normalized
left side by at most \(\binom{k}{2}/n\), uniformly in the
selectors, and leaves the limiting density unchanged.

We use ordinary subgraph exclusion. The empty family of exclusions gives
one. If \([k]\in\mathcal S\) and \(\F\) is nonempty, the
answer is zero. Indeed one may select all nonedges, and a
graph missing \(o(n^k)\) edges contains each fixed graph
for large \(n\) by sampling. Assume henceforth that
\([k]\notin\mathcal S\).

Li and Liu~\cite[Proposition 2.3]{Spec} express these
values as infima over finite subfamilies by removal.
For a finite family in uniformity \(k\ge3\), their
row formulation~\cite[Lemmas 2.1 and 2.2,
pp.~4--5]{V2} uses a separate domain for each face
size from the first untested size through \(k-1\),
and forbids records for every ordering of the input
graphs. It gives the limit for every nondegenerate
system, meaning one whose downward closure misses a
\((k-1)\)-set. A single relation on one domain with
positions for all nonempty faces is convenient for
our quantitative table theorem. We prove this version
directly, also for infinite families.

\subsection{The auxiliary relation}

We first note that Theorem~\ref{thm:tables} applies unchanged
to a relation on ordered tuples of distinct vertices, with
no permutation invariance required. At each set of the
given arity return the vector of its bits in all orders.
In the table the plane order provides the reference order.
Restrictions preserve it. In the limit the vector is read in
that same order, using the exchangeable array on ordered
tuples. Every simultaneous statement in the proof, including
agreement with the induced structure on \(t\) positions, is
a statement about finite-valued outputs. The concentration
arguments apply to the payoff in the given positions.
From now on a hereditary class of such relations is permitted.

Let
\[
       \mathcal A=2^{[k]}\setminus\{\varnothing\},
       \qquad a=2^k-1,\qquad
       \mathcal C=\{I\in\mathcal A:I\subseteq S
                              \text{ for some }S\in\mathcal S\}.
\]
Order the \(a\) positions with the members of \(\mathcal C\)
first, in any fixed order. A relation \(R\) has one bit
on each injective assignment of its \(a\) positions to
its underlying set. Require invariance under the action
of permutations of \([k]\) on \(\mathcal A\).

Think of each nonempty subset of up to \(k\) original
vertices as one new vertex. For a forbidden \(F\), give
distinct elements \(z_B\) of the domain of \(R\) to
all the nonempty \(B\subseteq V(F)\) of size at most \(k\).
Forbid the simultaneous requirements
\begin{equation}\label{eq:expanded}
      R\big((z_{\{v_i:i\in I\}})_{I\in\mathcal A}\big)=1
                 \qquad\text{for each edge }
                          \{v_1,\ldots,v_k\}\text{ of }F .
\end{equation}
The order on each edge is immaterial by invariance.
Call the resulting hereditary class \(\widehat{\Pp}\).
It has arbitrarily large members, including zero relations.
For finite \(\F\) there is a finite check, on each expanded
vertex set and on \(a\) points for invariance.

\begin{theorem}\label{thm:reduction}
The value \(\pi_{\mathcal S}(\F)\) equals the limiting
maximum in \(\widehat{\Pp}\) of the minimum extension
proportion for the first \(|\mathcal C|\) positions of \(R\).
The assertion holds also for infinite \(\F\).
\end{theorem}

For example, \(k=3,\ \mathcal S=\{\{1,2\},\{2,3\}\}\) gives
seven positions, of which the three singletons and the
two specified pairs are fixed in the minimum. The positions
for \(\{1,3\}\) and \(\{1,2,3\}\) are averaged. The extra
singleton positions allow the input density to depend on
vertex data even if some of the tests are on pairs.

\subsection{Selection in a limit}

We include the limit argument because the required conditioning
has to respect \emph{which} faces can be tested. See also
Elek and Szegedy~\cite{ES} on hypergraph limits and
Towsner~\cite{Tow} on the corresponding sub-\(\sigma\)-fields.

\begin{lemma}\label{lem:selection}
Suppose a sequence of graphs with orders tending to infinity
satisfies \eqref{eq:rrs} at \(d\) with \(\eta\to0\).
After passing to a subsequence its sampled limit has an edge
function \(W((U_I)_{I\in\mathcal A})\) with independent
uniform seeds, invariant almost surely under permutations
of positions, such that
\begin{equation}\label{eq:observe}
          \E[W\mid (U_I)_{I\in\mathcal C}]\ \ge\ d
                                \quad\text{almost surely}.
\end{equation}
The same seeds on shared subsets are used in all edge
evaluations.
\end{lemma}

\begin{proof}
We construct a countable list of zero-one observations on
each size of ordered tuple, starting with the edge indicator.
They are sequences of functions on the finite graphs. Include
all argument permutations, and work downwards in size.
For each size \(j\ge2\), each cylinder indicator \(f_n\)
of the observations already present at that size, and every
\(\delta=1/m,\ m\ge1\), make the following addition.
Use the uniform product measure on the \(j\) sampled vertices,
allowing repetitions with arbitrary values there.
There are partitions generated by a bounded number of
zero-one functions on nonempty proper subsets of the
\(j\) positions such that, writing \(h_n\) for the conditional
expectation of \(f_n\) on the partition,
\begin{equation}\label{eq:energy}
  \left|\E\left[(f_n-h_n)
        \prod_{\varnothing\ne A\subsetneq[j]} g_A(v|_A)\right]\right|
                                                \le\delta
\end{equation}
for all zero-one \(g_A\). Indeed start with the trivial
partition. Whenever the inequality fails, adjoin the
witnessing functions. The squared \(L^2\) norm of the
conditional expectation increases by more than \(\delta^2\)
by orthogonality and Cauchy--Schwarz. Pad lists by zeros to
a common bound for this \(j,m\). Add these functions at
their respective lower sizes. There are only countably many
additions, and no subsequent step adds functions of a size
already treated.

Pass to a subsequence on which every finite joint distribution
on a finite sample converges, and the values of the \(h_n\)'s
on their finitely many cells converge, setting values on
empty cells to zero. The limit has marks \(Z_I\) on nonempty
sets \(I\) of at most \(k\) sample indices, containing all
the observations in every order. They are random elements
of standard Borel spaces. The singleton marks are independent
and identically distributed. For \(j\ge2\), conditional on
all marks of sizes less than \(j\), the \(j\)-marks are
independent and the law at \(I\) depends only on the marks
on its own proper subsets.

To verify the last assertion, take a cylinder indicator \(f\)
of \(Z_I\) and a product \(g\) of cylinder indicators on
other sets of size at most \(j\). In the finite graphs
condition on the vertices outside \(I\). Every factor of
\(g\) then uses a proper subset of \(I\), or is constant.
Combine factors using the same positions. Equation
\eqref{eq:energy} and passage to the limit give
\[
                   |\E[(f-h_\delta)g]|\le\delta ,
\]
where \(h_\delta\) is measurable on the proper-subset marks
of \(I\). The error from repeated sampled vertices tends
to zero. A weak \(L^2\) subsequential limit as \(\delta\to0\)
is still measurable there and has the same integrals as
\(f\) against all these products. The monotone class theorem
identifies it as the conditional expectation given all
other marks of size at most \(j\). Applying this one set
at a time gives the assertion.

Split each singleton seed into independent coordinates for
the mark and for sorting. Generate higher marks in order of
size using an independent uniform \(U_I\) on each set. We
can average each conditional kernel over relabellings by
the finite permutation group, obtaining an equivariant
version by exchangeability. Even conditional on all sorting
coordinates, sorting local arguments, sampling and undoing
the sort gives the original kernel in the original positions.
In particular the generated edge bit is invariant almost
surely and has an everywhere invariant modification. For a
downward closed collection of sets, we may generate its
marks first. In generating the remaining marks, each kernel
consults those marks only on proper subsets of its argument.
The conditional law of the remaining marks given the seeds
of the downward closed collection thus depends only on its
marks.

Finally a cylinder prescribing observations on sets in
\(\mathcal C\) is a product of face tests. Assign each
condition to a containing \(S\in\mathcal S\).
Therefore \eqref{eq:rrs} implies \(\E[W\mid (Z_I)_{I\in\mathcal C}]
\ge d\), first by integration against cylinder indicators
and then by approximation. The preceding downward closure
property proves \eqref{eq:observe}.
\end{proof}

\subsection{The two directions of the reduction}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
First take an \(\F\)-free sequence as in
Lemma~\ref{lem:selection}. Give each of \(M\) new vertices
an independent uniform mark and use \(W\) on injective
assignments of the \(a\) positions. This yields a relation
in \(\widehat{\Pp}\) almost surely. In fact, on a given
assignment in \eqref{eq:expanded}, the graph read on
\(V(F)\) has exactly the sampled limit law, which avoids
\(F\). There are finitely many assignments to consider at
a fixed \(M\), up to isomorphism. Given the marks of any
root of size \(|\mathcal C|\), the expectation over a fresh
extension is at least \(d\) almost surely. The disjoint
block argument of Proposition~\ref{prop:down} with \(a\)
in place of \(t\) gives minimum extension proportion at
least \(d-o(1)\) with probability tending to one.

Conversely let \(D\) be the limiting maximum of that
minimum extension proportion. For each \(n\) take a relation
in the class on \(M\ge n^{3k}\) points with minimum
proportion at least \(D-o(1)\). Give every nonempty subset
\(B\subseteq[n]\) of size at most \(k\) an independent
uniform element \(Z_B\) of the domain. With probability
\(1-o(1)\) these are all distinct. In that event define the
edges by the bit in \eqref{eq:expanded}. Invariance makes
the graph well defined, and it is \(\F\)-free.

We prove the simultaneous inequality for the selectors.
On an independent vector \((z_I)_{I\in\mathcal A}\) of
uniform domain elements, extend the relation by zero on
noninjective inputs. Let \(P\) be its conditional mean given
the \(\mathcal C\) coordinates. For distinct fixed values
there we have
\[
                     P\ge D-o(1)-a^2/M
\]
by the degree bound. Reveal the remaining coordinates in
some fixed order. Write the bit as \(P\) plus the successive
conditional expectation differences \(g_A\), one for each
\(A\in\mathcal A\setminus\mathcal C\). The bounded function
\(g_A\) has mean zero in \(z_A\) with the other variables
held fixed.

For such an \(A\) evaluate \(g_A\) at the sampled marks
of each ordered tuple \(v\) of distinct original vertices,
and call this \(h(v)\). Put \(h=0\) on repetitions.
Write \(\E_v\) for the uniform mean on \([n]^k\).
Since no \(S\in\mathcal S\) contains \(A\), successive
applications of Cauchy--Schwarz give
\begin{equation}\label{eq:cube}
  \left|\E_v h(v)\prod_{S\in\mathcal S}\one_{Q_S}(v|_S)
        \right|^{2^{|A|}}
     \le \E_{v^0,v^1}\prod_{\omega\in\{0,1\}^{A}}h(v^\omega).
\end{equation}
On the right take two independent choices at each position
of \(A\), a single choice elsewhere, and use the copy
specified by \(\omega\) on \(A\). For the inequality assign
each selector to a position of \(A\) that it misses. At
that position square after averaging in the position,
using Cauchy--Schwarz in the other variables to remove the
assigned factors of absolute value at most one. This
duplicates that position. Continue through \(A\), removing
all copies of the corresponding factors.

The right side is nonnegative and does not involve the
selectors. Its expectation over the marks is \(O_k(1/n)\).
Indeed if the \(k+|A|\) sampled vertices are all distinct,
the mark on the \(A\)-set of one corner appears in no
other factor. Integration in that mark gives zero. The
remaining draws have probability at most
\(\binom{k+|A|}{2}/n\). In fact every other corner lacks
one vertex of this \(A\)-set, so none of its coordinate
marks can equal the mark being integrated as a random
variable. Markov's
inequality, for the finitely many \(A\), gives \(o(1)\)
on the left before taking the power, uniformly for all
choices of selectors with probability \(1-o(1)\).
Intersect this event with injectivity of the marks and add
back \(P\) on the distinct tuples. This proves
\eqref{eq:rrs} at \(D\) with error tending to zero.
\end{proof}

Taking \(t=a,\ l=|\mathcal C|\) and the bit of \(R\) as
payoff now gives the algorithm in Theorem~\ref{thm:uniform}
by Theorem~\ref{thm:tables}. For a fixed \(k\) the
blowup in arity is constant. The direct degree tables in
Theorem~\ref{thm:degree} use only \(k\) positions.

\section{Consequences for finite and infinite exclusions}

\begin{corollary}\label{cor:finite}
If \(\Pp\) is defined by any list of induced exclusions,
the limiting value for the tests is the infimum of the
values for finite sublists. For error at most
\((2^{10t}+t)/b\) a sublist of size at most the number
of tables suffices.
\end{corollary}
\begin{proof}
For each inadmissible table retain one exclusion witnessing
this. The finite list so obtained has exactly the same
admissible tables at parameter \(b\). Apply
\eqref{eq:main} to both lists and use monotonicity.
\end{proof}

The orders of the retained graphs can be arbitrarily large.
For examples where the infimum is not attained see Lin
and Zhou~\cite{LZ}.

\begin{corollary}\label{cor:arithmetic}
For finite forbidden families, the comparisons of two
minimum degree Turán densities by \(<,>,\ne\) are computably
enumerable and those by \(\le,\ge,=\) are co-computably
enumerable. Rationality and algebraicity each have a
definition with an existential block of integer quantifiers
followed by a universal block and a decidable predicate.
The same assertions hold for all the position systems of
Theorem~\ref{thm:uniform} and for the limiting payoffs with
finitely many induced exclusions and unbounded order.
\end{corollary}
\begin{proof}
Enumerate precisions and detect disjoint certified intervals.
For rationality ask whether one rational belongs to every interval.
For algebraicity, quantify over a nonzero integer polynomial
which has a real zero in every interval. The interval test is
decidable by real root isolation, and the intervals shrink
to the value. Conversely, a polynomial vanishing at the
value passes every test.
\end{proof}

In particular the undecidable test for exceeding a fixed threshold in
Li and Liu~\cite[Theorem 1.2]{LL} is computably enumerable.

\section{Precision of the local tests}\label{sec:precision}

Consider first a binary tree. Give a vertex at depth \(n\)
a mass \(w_n=w_0 4^{-n}\). The whole level then has mass
\(w_0 2^{-n}\). We can ask for a calculation on a square
of side \(2^n\) using a binary relation on the level.
With absolute error \(\eps\) in a local degree test, a
cell near mass \(\eps\) may disappear. If we used the
first \(n\) binary digits of the answer, this loss would
cost order \(\sqrt\eps\). The final codegree argument can
afford only \(O(\eps)\).

Use instead base \(16\), and store the remaining fraction
of the answer multiplied by the cell mass. If \(p_n\)
is this quantity and \(d_{n+1}\) the next digit, we ask for
\[
              p_n=\frac{d_{n+1}}{16}w_n+\frac14 p_{n+1}.
\]
The factor \(1/4\) makes the errors summable. The unseen
digits now cost at most order \(\eps^2\).
In the proof we vary the branching number to improve the time
bound. The strict separation of the two scales makes the
stability constant independent of the verifier and of
how many initial levels are checked by a direct list.

\subsection{A stable system of local tests}\label{sec:tests}

We describe the finite data that will be converted into a
hypergraph. There are finitely many disjoint nonempty classes,
with the uniform probability measure on each, written \(\mu_X\)
for class \(X\). A vertex can have finitely many flags and
real registers in \([0,1]\). There are bit relations on tuples
of vertices from specified distinct classes. We use at most
one bit on any given list of classes, even up to permutations.
There are two kinds of constraints.
\begin{enumerate}
\item Discrete rules forbid finitely many configurations on
a bounded number of variables, using flags and relation bits.
Variables of a common class may coincide. These rules hold
exactly and do not inspect the numerical registers.
\item A numerical test at a vertex \(v\) of class \(X\)
is a rational linear equality or inequality using its
registers, constants and quantities
\begin{equation}\label{eq:read}
        \mu_Y\{u:R(v,u)=1,\ u\text{ has a specified flag}\}
                         \qquad(Y\ne X).
\end{equation}
One or both conditions inside the measure may be omitted.
The test may be conditional on flags of \(v\).
\end{enumerate}
A solution with error \(\eps\) allows additive error at
most \(\eps\) in each numerical test, at every vertex.
One class \(A\) has an output register \(u\). We distinguish
some vertices of \(A\) by a root flag.

\begin{proposition}\label{prop:system}
Fix an arity \(A_0\ge2\), an exponent \(0<c<A_0\) and
a bound on the number of tapes. Suppose \(0<\beta<1\)
has the upper version of \eqref{eq:def}, with minimum
branch value in \([\beta,\beta+2^{-m}]\), in time
\(O(2^{cm})\) with this tape bound. There is a system of
arity at most \(A_0\) with the following properties.

\begin{enumerate}
\item As all prescribed class sizes tend to infinity, there
are solutions of error \(o(1)\) with every \(u\le\beta\).
\item In any solution with sufficiently small error \(\eps\)
there is a root, and every root satisfies
\(u\ge\beta-C\eps\).
\end{enumerate}

The classes, flags, relations, numerical tests, positive
error threshold and constant \(C\) may be fixed in terms of
these three bounds alone. Only the discrete prohibitions
need depend on the program. They can be computed from it
given an explicit clock and a rational exponent as above.
\end{proposition}

Choose \(a\ge1\) with \(c(a+4)<A_0a\) and put \(d=a+2\).
\[
 B=2^d,\qquad D=4B,\qquad \alpha=\frac1{2B},\qquad w_0=1/4 .
\]
The intended cells are indexed by finite words over
\(\{0,\ldots,B-1\}\), including the empty word. In each
class the cell at word \(z\) has mass \(w_0\alpha^{|z|}\).
The total over all words is \(1/2\). Unused vertices can
have all incidences empty.

\subsection{Cells and their copies}

Use classes \(A,H,K\) and additional classes \(X\) called
copies. There is a matching relation \(\Eq\) between \(H\)
and \(K\), and from each of \(A\) and the copies to both
\(H,K\). A match is intended to mean membership in the
same cell. Forbid three corners of a bit rectangle equal
to one and its fourth corner zero, for each relation.
Require also that on any triple from \(H,K\) and a third
class, two matches imply the third. At every vertex equate
the measures of its matched sets in all classes to which it
has a matching relation. For example at \(h\in H\) these
include \(K,A\) and every copy. Put
\[
             w(a)=\mu_H\{h:a\Eq h\}\qquad(a\in A).
\]
At roots require \(w(a)=w_0\). Equate the proportion of
roots in \(A\) to \(w_0\) by a test at \(H\). Require all
roots to have identical \(H\)-neighborhoods, and vertices of
\(A\) sharing an \(H\)-neighbor to agree on the root flag
and a digit in \(\{0,\ldots,D-1\}\).

Here and below we explain the rules by stating their
implications, each with a bounded list of variables.
For example equality of the \(H\)-neighborhoods of two
roots is tested on two roots and one arbitrary \(h\).
No test requires that distinct variables in one class be
different vertices.

If \(w(a)>10\eps\), the matched sets of \(a\) in \(H,K\)
are nonempty and completely matched to one another. They
determine a block in each class, namely all vertices
matching some member of the other anchor class \(H\) or
\(K\) in this cell. Indeed take \(h\Eq a\Eq k\).
The neighbors of \(h\) in any third class are exactly
those of \(k\), by triangle closure. Changing \(h\) or
\(k\) inside the cell leaves these sets unchanged. Every
vertex in a third block has exactly the original matched
sets in \(H,K\), again by triangle closure. In particular
each block has mass \(w(a)+O(\eps)\), with absolute error
at most \(3\eps\), by the equalities at \(a,h,k\).
Two such cells are equal or disjoint in every class.
The same conclusion follows starting from a vertex of a copy
whose \(H\)-neighborhood has measure greater than \(10\eps\).
This observation will supply an \(A\)-vertex at the next step.

\subsection{Child relations}

For each letter \(i\) choose a separate copy \(X_i\) and
a bit \(R_i\) on \(A,X_i\). The two numerical tests are
\begin{align}
  \mu_{X_i}(R_i(a,\cdot))&=\alpha w(a), \label{eq:out}\\
  \mu_H\{h:v\Eq h\}&\ge \alpha\,\mu_A(R_i(\cdot,v))
                          \qquad(v\in X_i).\label{eq:in}
\end{align}
We use the notation \(\mu(R)\) for the measure of the set
where a bit is one. Impose the following discrete rules.
\begin{enumerate}
\item Two vertices on the same side sharing an \(H\)-neighbor
have identical \(R_i\)-neighborhoods. Two sharing an
\(R_i\)-neighbor have identical \(H\)-neighborhoods.
Both assertions apply on either side.
\item A vertex on the receiving side of an arrow may not share
an \(H\)-neighbor with a root. Receivers for distinct letters
may not share an \(H\)-neighbor.
\end{enumerate}

Suppose \(w(a)\ge 30\eps/\alpha\) and \(w(a)>0\).
Take a receiver \(v\) using \eqref{eq:out}. The entire
\(A\)-block of \(a\) points to it. By \eqref{eq:in} its
matched set in \(H\) has measure at least
\(\alpha(w(a)-3\eps)-\eps>10\eps\).
It therefore belongs to a full cell. All receivers of \(a\)
lie in that cell, and the entire \(X_i\)-block of that cell
receives the arrow. In particular for any \(A\)-representative
\(a'\) of the child,
\begin{equation}\label{eq:child}
                    |w(a')-\alpha w(a)|\le4\eps.
\end{equation}
Its parent among the reached cells is unique, since
agreement of the letters and a common receiver force equality
of the parent \(H\)-sets. No child is a root. Thus two different
words cannot lead to the same cell, by tracing back from
a putative identification.

Consequently for a fixed constant \(C_0\), for example
\(100/\alpha\), whenever \(w_0\alpha^n\ge C_0\eps\)
and \(\eps\) is sufficiently small, the whole tree through
level \(n\) exists with
\begin{equation}\label{eq:wt}
       |w(a)-w_0\alpha^j|\le 7\eps\qquad (j\le n).
\end{equation}
This follows by summing \eqref{eq:child} as a geometric
series starting from the root test. The assertion is valid
at every finite level if \(\eps=0\), which would preclude
a finite solution.

\subsection{Finite rules on the tree}\label{sec:logic}

We can use additional Boolean relations of arity up to
\(A_0\) on the reached cells. For each argument of each bit
allocate a fresh copy. Store the bit on the corresponding
tuple, requiring equality on any two choices of representatives
matched to the same cells. Explicitly, for each argument
include an \(A\)-vertex and a common \(H\)-neighbor for it
and the two representatives. Quantify over all these choices
in the equality rule. For a discrete prohibition on cells,
include such witnesses from \(A,H\) for every incidence of
a relation. A child step is witnessed by \(R_i(a,v)=1\)
and a common \(H\)-neighbor of \(v\) and the child in \(A\).
Every reached tuple can supply all the witnesses. The
rules used below have only positive requirements for the
presence of these witnesses. The stored bits themselves may
be required to have either value. This convention also
allows partial finite trees and empty incidences on unused
vertices. In arity two this uses only one bit per pair of
classes, including the matching and child relations.

Every implication here is universal on its witnesses.
The same cell may fill several argument positions through
distinct copy classes. A requirement that a bit be zero
uses representatives carrying that value. It never tests
the absence of a representative.

We next specify a list of discrete prohibitions that checks
a computation on every full level of the tree. At the cell
\(0^j\) let the digit flag be \(d_{j+1}\), and put
\[
                  b_n=\sum_{j=1}^n d_j D^{-j}.
\]
The condition to be checked at level \(n\ge1\) is
\begin{equation}\label{eq:prefix}
  \text{some branch at precision }m=(d+2)n=(a+4)n
             \text{ outputs at most }b_n+2D^{-n}.
\end{equation}
It implies \(b_n\ge\beta-2D^{-n}\).
All true base-\(D\) prefixes of \(\beta\) pass, since
\(\beta-b_n\le D^{-n}\).

\subsection{Verifying a computation by sorting its memory accesses}
\label{sec:network}

A rectangular computation history with one axis for time and
one for tape cells would use two long addresses for each
entry. We instead record one access per tape per step and
check the consistency of the accesses in address order. We
give the encoding in detail, since the arity of the relations
will determine the exponent in the result.

Use a fixed integer \(a\ge1\) with
\[
             c(a+4)<A_0a.
\]
Recall that \(d=a+2\), so that \(D=2^{a+4}\).
For a word of length \(n\), view each letter as \(a\) data
bits and two mark bits. A \emph{plain} word has both mark
tracks zero. At level \(n\) the time indices are all
\(A_0\)-tuples of plain words, ordered by concatenating
their data bits, most significant first. We have
\[
         h=A_0an,\qquad T=2^h
\]
steps and use \(h\)-bit tape addresses. On each tape the
record at a step consists of its address and time, the
symbol read and the symbol written. The control state and
transition are recorded once per step, common to all tapes.

\medskip
\noindent\textit{Indexing the entries.}
For each of a fixed number of bits we may store an array
\begin{equation}\label{eq:packed}
         U(t),\qquad U(t,i),\qquad U(t,i,j)
       \quad(0\le t<T,\ 1\le i,j\le h)
\end{equation}
using only \(A_0\)-ary relations. To store \(i\), specify
its word number and its position within a letter by the
choice of relation, and mark its depth in the first mark
track of that word. Use the second track for \(j\). All
other marks are zero, also when both indices use the same
word or depth. Thus each argument of the relation is still
one word of length \(n\). The same storage is available on
every full level simultaneously.

Here are explicit conventions for addressing these arrays
by universal rules. Use the first words \(0^p\), \(1\le p\le n\),
as depth indices. The first word is recognized by a unary
bit true at the root and inherited precisely under the zero
letter. Equal depth and the comparison of depths on pairs
of words are initialized when at least one word is the
root and otherwise copied from the parents. Consecutive
depths on the first path are witnessed by a child step.
The first and last permitted depths are recognized using
the root and equality of depth to the first word \(0^n\).
An index \(i\) is therefore given by two bounded indices
and one first word. Consecutive indices are tested by the
usual carry, advancing the bit within the letter, then the
depth, then the word number.

A fixed finite automaton reading one word, or a pair of
equal-length words synchronously, may be evaluated by unary
or binary relations. Require its initial state at the empty
word or pair and the transition equality at children of
every witnessed parent or parent pair. This forces its value
on all reached words. Among the resulting predicates are
being plain, having exactly one mark in a track, erasing
the marks of a decorated word to get a given plain word,
and equality, first, last and immediate succession of plain
addresses. For example, succession of two bit strings has
an equal prefix, one \(0,1\) position, and only \(1,0\)
thereafter. At a decorated word with a unique mark, the
depth of the mark can be compared with a given first word
by a binary bit. When the last letter carries the mark use
the depth comparison. Otherwise inherit the answer from the
parent, with the first word unchanged. In the same way one
reads any specified data bit at the mark. To test whether
two plain words differ by flipping one specified bit, use
the decorated version of the first word, check its mark
depth, and compare it synchronously to the second word,
complementing just that bit at its marked letter.

These predicates suffice to attach a reading in
\eqref{eq:packed} to any prescribed plain tuple and its
one or two bit indices. The needed decorated words are
variables in the prohibition, with all the indicated
conditions. There is exactly one such word in the full
tree at each required place. Arbitrary coincidences between
the words are allowed. Each rule below involves only a
bounded number of readings and tests of these predicates.
Their conjunctions and implications can therefore be imposed
by forbidding the finite list of failing bit patterns, with
the copy and anchor witnesses described above.

\medskip
\noindent\textit{Input and transitions.}
We use a fixed multitape interpreter with a bounded number
of tapes. For any prescribed bound on the number of tapes
of the approximating machine we may choose the interpreter
once. It has a program tape and a work tape per simulated
tape, with finitely many additional tapes. For a fixed
program \(P\) each step of the simulated machine costs
\(O_P(1)\) steps. For instance represent a symbol by a
block of fixed width given in the program. Scan the blocks
at the heads, look up a possible transition in the finite
program, and rewrite and move the heads one block at a time.
The finite strings used in these operations have lengths
bounded in terms of \(P\) alone, and a bound on their
processing time is computable from \(P\). A two-way tape
may be folded into two tracks of a one-sided tape. We use
one-sided tapes initially blank, with heads at zero, and
forbid a move off the left end.

We prescribe a loading phase. At times \(0,\ldots,n-1\)
write the successive digits \(d_1,\ldots,d_n\) on the input
tape, at time \(n\) write a delimiter, and then write the
fixed program and an end marker, moving right each time.
The other tapes remain blank and stationary. Next rewind
and start the interpreter. To locate these steps, the
comparison of the numerical address of a plain word \(y\)
with the depth of a first word \(x\) is forced as follows.
At depth zero of \(x\) use whether \(y\) has address zero.
At \(x0\) return a negative sign if \(y\) has address zero,
and otherwise copy the sign for \(x\) and the immediate
predecessor of \(y\) on its level. The predecessor is
included in the rule. A time tuple with any nonzero word
before the last has value at least \(2^{an}>n\). For the
others the comparison on the last word therefore locates
every digit and the delimiter. At time \(|x|<n\) use the
digit at \(x\). The program and the subsequent start are
located by fixed chains of immediate time successors from
the delimiter. The loading and running states are disjoint,
and only the stated loading transitions and the transition
at the end marker are permitted. In particular no step
may restart the loading phase.

At consecutive steps require consistency of the chosen
transition with the state, all symbols read, all symbols
written, the next state and the prescribed head movements.
Require the initial data and acceptance by the last step.
An accepting state has idle transitions. Rejection has no
continuation. The head address is stored one bit at a time.
A move by one is checked with a carry or borrow bit at
each digit, starting at the low bit and forbidding final
overflow or underflow. This uses only \(U(t,i)\) and readings
at the next time and adjacent bit indices. These checks
allow guessed read symbols. We next force them to be correct.

\medskip
\noindent\textit{Sorting each tape separately.}
Use \(T\) wires indexed by the same strings as time. At the
input, wire \(t\) carries the entire record for time \(t\).
In particular each time bit is checked against the indexing
tuple. A layer in direction \(j\) pairs the wires that differ
in bit \(j\), and either keeps or swaps the two records.
Take the \(2h\) directions
\[
                    1,2,\ldots,h,\ h,h-1,\ldots,1 .
\]
This is a rearrangeable network of the type introduced by
Beneš~\cite{Benes}. To see directly that it realizes any
permutation, make a bipartite multigraph between the first
input pairs and the final output pairs in direction one.
Each record joins its input pair to its desired output pair.
Every vertex has degree two. Alternate two colors around
each even cycle, including a pair of parallel edges. The
first layer can send each color to its own first-bit value
and the last layer can deliver it from there. Between these
layers the two subnetworks act on the remaining bits.
Induction, starting with a single wire, proves the assertion.

Store the two passes in separate relations. A layer is
indexed by its direction \(j\) and its pass. Its switch
choice is a bit on a wire and this layer, required equal on
the paired wires. The data before and after the layer have
the form \(U(t,i,j)\) for address and time bits, and
\(U(t,j)\) for the two symbols. Require, for each bit or
symbol, the prescribed copy from the chosen input, and
identify the output with the input of the next layer.
The switch choice is common to the entire record.
Adjacent layers, including the reversal, use only the
successor and endpoint tests above. These requirements
preserve every record with its multiplicity.

Require the output records to increase strictly in the pair
(address, time) in lexicographic order. For consecutive wires,
comparison of each field is given by a three-valued prefix
comparison at each bit of the first wire, initialized at
equality and updated from the two bits until the first
difference. This uses the second form in \eqref{eq:packed}.
At the first wire and at each change of address require a
blank read symbol. Otherwise require the read symbol to be
the preceding write symbol. Since the records form a
permutation, every tape now has exactly the reads determined
by its past writes. Conversely any genuine run passing the
final test supplies these records and the switches to sort
them. Thus a choice satisfying the rules exists exactly
when the specified computation can accept.

\medskip
\noindent\textit{Space for the run and activation.}
After loading, the program calls the upper approximation
machine at precision \(m=(a+4)n\) and accepts precisely if
its output passes \eqref{eq:prefix}. An explicit binary
fraction can be compared with the indicated dyadic threshold
in linear time in the output length and \(n\), using a
fixed number of additional tapes. The total time, including
loading, is \(O_P(2^{c(a+4)n}+n+1)\). It is less than
\(T-1\) for \(n\ge n_0(P)\), where one may take \(n_0\ge1\)
computably from an explicit clock and the strict inequality
\(c(a+4)<A_0a\). No head can then reach the right boundary
during the run. For effectivity we may take a rational
exponent strictly between \(c\) and \(A_0a/(a+4)\).
All states, symbols, index offsets and finite automata above
are fixed independently of the program.

Gate each verification at level \(n\) by including the first
word \(z=0^n\) and a path of \(n_0\) child steps ending at
\(z\), with arbitrary starting word. Require every wire
word and all its decorations in the check to have the depth
of \(z\). The words indexing digits and bit depths use the
earlier comparisons. The auxiliary recursions defining the
address predicates themselves apply at all depths.
For \(1\le n<n_0\) enumerate the possible digit prefixes
by running the clocked machine on all branches. Forbid each
failing prefix on the first path from the root through level
\(n\), including its last cell. This proves
\eqref{eq:prefix} on every full level. Partial levels and
extra cells cannot remove any of the witnesses on those
levels. For attainment one may put accepting runs on the
whole infinite tree first and restrict to any complete
initial segment, since all prohibitions are universal.
Only the lengths and list of discrete prohibitions depend on
the program.

\subsection{Reading the answer}

Use a mark on \(H\) and on \(X_0\), allowed to vary within
a block. At each \(k\in K\) equate the masses of marked
neighbors in \(H\) and \(X_0\). Put
\[
 \begin{split}
 p(a)&=\mu_H\{h:a\Eq h,\ h\text{ marked}\},\\
 p^+(a)&=\mu_{X_0}\{v:R_0(a,v)=1,\ v\text{ marked}\}.
 \end{split}
\]
The remaining tests at \(a\) with digit \(e(a)\) are
\begin{equation}\label{eq:register}
 p(a)=\frac{e(a)}D w(a)+\frac{1}{\alpha D}p^+(a),
       \qquad w_0u(a)=p(a)\quad\text{at roots}.
\end{equation}
The first equation is imposed everywhere. Each digit gives
a separate conditional equation, so all coefficients are
rational. We have \(1/(\alpha D)=1/2\).

\begin{proof}[Proof of Proposition~\ref{prop:system}]
Choose the largest \(n\) with \(w_0\alpha^n\ge C_0\eps\)
for small positive \(\eps\), so that \(n\ge1\). For the
first path write \(p_j\) for \(p(a)\) on the cell \(0^j\).
At the next cell a vertex of \(K\) witnesses the equality
of the marked masses up to error \(\eps\). The outgoing
arrow covers exactly the required block. By
\eqref{eq:wt} and \eqref{eq:register},
\[
 \left|p_j-\frac{d_{j+1}}D w_0\alpha^j
                    -\frac{p_{j+1}}{\alpha D}\right|
                     \le 9\eps\qquad(0\le j<n).
\]
Iterating, using \(p_n\ge0\), gives \(p_0\ge w_0 b_n-18\eps\).
Now \(D^{-n}\le\alpha^n<C_0\eps/(w_0\alpha)\).
Use \eqref{eq:prefix} and the root equation to get the
claimed lower bound with a constant independent of the
program.

For example one may take
\[
      \eps_* = w_0\alpha/C_0,\qquad
      C=(19+2C_0/\alpha)/w_0.
\]
At \(0<\eps\le\eps_*\) the required level is at least one.
The three local errors are at most \(\eps\),
\(7\eps(D-1)/D\) and \(\eps/2\), and the root equation
costs one further \(\eps\) before division by \(w_0\).
These estimates also cover the directly checked short levels.

For the converse use the intended masses down to any fixed
depth \(N\), with all the specified matches and arrows and
no further ones. Give first cells the true digits of
\(\beta\). Set digits elsewhere to zero. In the two marked
classes use the remaining fraction
\(D^j(\beta-b_j)\) of the block at \(0^j\), taking \(b_0=0\),
and mark nothing in other blocks. Use the terminating expansion when available. Set \(u=\beta\) at roots and zero
elsewhere. At levels less than \(N\) all numerical tests
are exact. At a leaf the omitted arrow and tail cost
\(O(w_0\alpha^N)\). Choose accepting computations independently
on the complete levels, assigning the relation bits to
the corresponding blocks. All discrete rules hold exactly.
Unused vertices have no matches, arrows or marks, and lose
no numerical accuracy. For fixed \(N\), rounding the masses
and marked counts within each class costs \(o(1)\) as its
size grows. Taking \(N\) to infinity sufficiently slowly
proves the first assertion.
\end{proof}

\section{From local tests to minimum codegree}\label{sec:code}

We now give the conversion, including the changes needed
when one bit depends on more than two cells. The arithmetic
is important here. If a test has an error of size \(\delta\),
we must charge this error to lost degree elsewhere, without
changing the target.

\subsection{Cyclic windows}

We use cyclic windows as in~\cite{XY,Family}. Choose
\[
  0<a/h<\xi<b/q<1,\qquad bh-aq=1,\qquad 0<h<q,\qquad
        \beta=\frac{b-q\xi}{h\xi-a}\in(0,1).
\]
Use a sequence with \(b/q,\xi\to x\) for a fixed irrational
\(0<x<1\) and \(\min(h,q-h)\to\infty\). The number of
classes, registers and numerical tests from
Proposition~\ref{prop:system} stays bounded along the sequence.
The program and the discrete prohibitions may change.

Take \(q\) labels in \(\Z/q\Z\) with windows \(W_i=(i,i+b]\)
in forward cyclic order. If a probability law \(v\) has
\(v(W_i)\ge \rho\ge\xi\) for every \(i\) of positive mass,
then it has full support. Writing \(f_i=v(W_i)-\rho\),
\[
 t=\sum_i f_i=b-q\rho,\qquad
 M=h\rho-a=\frac{1-ht}{q},\qquad t/M\le\beta,
\]
with strict inequality for \(\rho>\xi\). More precisely
\begin{equation}\label{eq:inverse}
 v_j=M+\sum_{i\notin I_j}f_i,\qquad
      I_j=\{j+lb\bmod q:0\le l<q-h\}.
\end{equation}
Conversely these formulas give the law for any nonnegative
\(f\) of the indicated sum. To see the support assertion,
map a positive label to the last positive label in its
window. A cycle of length \(u\) making \(v'\) turns gives
\(\xi\le v'/u\le b/q\) by summing the masses and lengths of
its steps. A fraction strictly between \(a/h,b/q\) has
denominator at least \(h+q\), forcing \(u=q\).
The inverse formula has consecutive differences
\(v_j-v_{j+b}=f_{j-1}-f_j\) and sum \(qM+ht=1\).
These determine the law. In particular \(M\le v_j<2/q\)
and \(v_{i+1}\ge M+f_i\). At \(\rho=\xi\), for \(i\ne j\),
\begin{equation}\label{eq:gap}
         v(W_i\cap W_j)\le \xi-(h\xi-a).
\end{equation}

If one of the first successors \(i+1,j+1\) lies outside
the other window, delete it and use the preceding bound.
If both lie in the other window, both cyclic separations
are at least \(q-b+1\). Each window then loses \(q-b\)
labels in the intersection. For large \(q\) this loses
at least \(2M\), while \(f_i\le t<M\). This also proves
\eqref{eq:gap} when the windows cover more than half the circle.

The law in \eqref{eq:inverse} has discrepancy less than \(1/q\)
on every cyclic interval of indices. Indeed the coefficient
of \(f_i\) in the sum there is
\[
 \one_{\{1\le[h(j-i)]_q\le h\}}
 = \left\lfloor\frac{h(j-i)-1}{q}\right\rfloor
   -\left\lfloor\frac{h(j-1-i)-1}{q}\right\rfloor ,
\]
where residues are taken in \(\{0,\ldots,q-1\}\).
The difference from the expected count \(h|I|/q\) on an
interval \(I\) is less than one. Now sum with weights
\(f_i\), using \(qM+ht=1\) and \(t<1/q\).

We shall also need a weaker hypothesis \emph{before} the
exact lower bound on window masses is known.

If \(q\to\infty\) and probability laws on the circle scaled
to length one give every arc of length \(x+o(1)\) mass at
least \(x-o(1)\), they converge to length measure uniformly
on arcs. Indeed every weak limit gives every closed arc of
length \(x\) mass at least \(x\), by first enlarging the
arc. Integration over its starting point gives equality
almost everywhere. The Fourier coefficients of the indicator
of this arc at nonzero integers are nonzero by irrationality
of \(x\). Thus the limit is uniform and a finite grid gives
uniformity on arcs. The same argument works with the mass
condition at all lattice starting points, since an arbitrary
slightly enlarged arc contains one of the given arcs.

\subsection{Placement of the special labels and the completion lists}
Fix the number of groups, labels in each group, test rows
and requested spacings in the following construction. We
also allow all four bounds to grow as fixed powers of
\(L=\log(2q)\) if, for some fixed \(\kappa>0\),
\begin{equation}\label{eq:large}
                \min(h,q-h)\ge q^\kappa .
\end{equation}
The label \(w\) below is an index for an error term and
is separate from the group labels, which we call special.
The interval \(S\) may also contain unused labels. We
reserve the word ordinary for indices outside \(S\).

\begin{lemma}\label{lem:blocks}
For any \(L^{O(1)}\) groups of \(L^{O(1)}\) labels each,
we can place the groups \(G_j\) and one extra label \(w\)
in an interval \(S\) of \(o(q)\) consecutive indices at zero.
They may have gaps between all chosen indices greater than
any prescribed fixed power of \(L\). There are disjoint sets
\(E_j\) of indices, all excluding \(w\), such that for every law in \eqref{eq:inverse},
\begin{equation}\label{eq:comparable}
 \max_{i,i'\in G_j}|v_i-v_{i'}|\le\sum_{l\in E_j}f_l .
\end{equation}
If \(f\) is supported on \(w\), all the chosen group labels
have mass \(M\).
\end{lemma}
\begin{proof}
Use coordinates \(i=lb\bmod q\). In these coordinates \(I_i\)
starts at \(l\) and has length \(c_0=q-h\). Put
\(D=\lfloor\min(h,c_0)/5\rfloor\).
Assign the groups disjoint intervals \(J_j\) of nearly equal
length within \([0,D)\), and choose \(w\) with coordinate
in \([2D,3D)\). The changes of membership in \(I_i\) within
a group occur only in \(J_j\) and \(J_j+c_0\), which we take
together as \(E_j\) in the original labels. These sets are
disjoint, and \(w\) belongs to every \(I_i\) in use. This
proves \eqref{eq:comparable}.

For any fixed short arc before zero, a bounded number of
consecutive \(b\)-steps suffices to meet it, uniformly over
the starting position for large \(q\). This follows by
taking a sufficiently dense finite initial segment of the
irrational rotation by \(x\). Each coordinate interval therefore offers arbitrarily many
candidates, and under \eqref{eq:large} more than any
fixed power of \(L\). Greedy choice gives the required
spacing in the original labels. Shrinking the arc sufficiently
slowly gives \(S\), which we may enlarge by \(o(q)\) at
both ends to leave gaps for additional choices.
\end{proof}

There is a set \(D_*\) away from \(S\) and two subsets
\(D^0,D^1\) of it for which the masses of both subsets
are greater than \(\xi\), the intersection has mass less
than \(\xi\) even with \(S\) added, and
\begin{equation}\label{eq:listgap}
  v(W_i\cap(D_*\cup S\cup\{j,l\}))<\xi
                  \qquad\text{for all }i,j,l.
\end{equation}
For each of the rows we may specify
membership of each special label and a bit \(\chi\).
We get a base set \(U\subseteq S\cup D_*\) of mass
\begin{equation}\label{eq:base}
 v(U)=\rho+\chi f_w+\sum_{i\in P_U} f_i-\sum_{i\in N_U} f_i ,
\end{equation}
with all auxiliary indices distinct across rows and
different from \(w\).

Choose \(20\lambda<x\) and \(x+8\lambda<1\), strengthening
the latter to \(x+8\lambda<1/3\) for the single triple
construction. The set
\[
 (2\lambda,4\lambda]\ \cup\ (5\lambda,x+2\lambda]\
                     \cup\ (x+4\lambda,x+5\lambda]
\]
has length \(x\) and its intersection with every arc of
length \(x\) has length uniformly below \(x\). Enlarge it
slightly to a neighborhood of its closure of length
\(x+\nu\) inside \((\lambda,x+6\lambda)\), preserving
the gap. Take the corresponding indices for \(D_*\).
Delete two different disjoint intervals each of length
\(3\nu/4\), one for each bit value, to give \(D^0,D^1\).
The arc estimate proves all strict inequalities.
Start \(U\) at a window with left end \(5\lambda q+o(q)\).
Adding the indicator of \(W_P\) and subtracting that of
\(W_Q\) inserts \((P,Q]\) and removes \((P+b,Q+b]\)
for a move on the left within the window length.
Use one move with endpoints \(2\lambda q+o(q),4\lambda q+o(q)\),
then short disjoint moves surrounding just the requested
special labels in \(S\), and for \(\chi=1\) a move starting
at \(w\) in a free gap. Every endpoint other than \(w\)
and each starting window are chosen fresh. This gives
\eqref{eq:base}, with the negative endpoints in \(N_U\).

More explicitly, choose the spacings around the group
labels and \(w\) larger than ten times the number of rows.
The short moves can include any prescribed group label
while avoiding the others. For the move from \(w\) use
only unused indices on its right. All the short insertions
are in \(S\), which we enlarge slightly if necessary. Their
deletions are near \(xq\), inside the retained long interval.
The two ends of the long move and the starting window may
vary in neighborhoods of width \(o(q)\) wide enough for
distinct choices, since \(D_*\) contains a neighborhood of
all three limiting intervals. In particular the selected
sets \(U\) really have zero-one indicators.

\subsection{Reading a system of tests}\label{sec:reading}

Let \(r\ge3\) and \(A_0\le r-1\). In an \(r\)-graph
the roots are the \((r-1)\)-sets. A pure root (all labels
equal to \(i\)) may be completed only in \(W_i\).
We designate some types of roots with all labels distinct
and special as symbol or test roots. There is one group of
special labels for each of \(N\) independent copies of the
system of Proposition~\ref{prop:system}, including one
label per class and the additional labels described below.

We use vertex flags and one bit on each tuple of the
specified distinct classes. To read such a bit on an
\(s\)-tuple, pad to \(r-1\) with distinct private labels.
The resulting symbol root may be completed only in
\(D^i\cup S\) when the bit is \(i\), subject also to
the other rules on an edge. In particular all of \(D^i\)
is available. Use the same scheme with \(s=1\) for
each flag bit. The bit belongs to the original tuple. All choices of padding read the same value. For an unpadded
symbol the use of distinct lists of classes is essential.
All discrete prohibitions apply to the original data.

A register at a vertex \(v\) of class \(A'\) is the average
of bits from \(v\) to a fresh private label. Read these
bits by the same symbol rule, padding when required.
Every inequality has its own test root consisting of \(v\)
and \(r-2\) fresh distinct labels. Use its base set \(U\)
with \(\chi=0\). To add a register, exclude its label
from \(U\) and allow completion there on bit one. To
subtract it, include the label and delete the same
completions. Constants use whole private labels. For
\eqref{eq:read} make the same change on \(Y\) with the
given bit and flag conditions. A conditional inequality
makes the changes only when active. Equality uses both
signs. An edge restriction is tested on the data of its
vertices, so it is immaterial whether the full symbol
root with its padding lies inside that edge.

For precision, introduce a register for each occurrence
of \eqref{eq:read} and impose its equality to that term in
two separate inequalities. Clear the fixed denominators
and give repeated summands distinct private labels,
using further register equalities. Each row then reads
at most one class term, with coefficient \(1\) or \(-1\).
All the new registers have intended values in \([0,1]\). We introduce none for a sum which could exceed one.
The error in the original tests is at most a fixed multiple
of the error in the new ones. Finally in every group add a
row at class \(A\) with \(\chi=1\) subtracting \(u\),
at all vertices of \(A\).

To make the loss explicit, after clearing the original
denominators take \(R\ge1\) at least the maximum sum of
absolute coefficients in a row and the maximum number of
changed terms in an implemented row. If each implemented
row has error at most \(\delta\), the equality for an
auxiliary copy and that for its source cost at most
\(2\delta\) per original occurrence. Thus
\(K_0=1+2R\) suffices for the loss in the original tests.
Clearing denominators only increases the scale.

There are no competing requirements on the completions
needed by the tests. For \(r\ge4\) two test roots of
different types use at least \(r+1\) labels in their union,
since all padding is private. A completion at a special
label is allowed at every symbol root concerned.

For \(r\ge4\) also exclude all the labels of the test
root itself and every unused special label from its base
set. This prevents two roots of the same type on an edge
with a repeated test label from interfering with a required
completion. Fix the same exclusion of unused special labels
in the triple case.

An ordinary completion outside \(S\) creates no new designated root,
and a test root with distinct labels cannot belong to an
edge containing a pure root. For \(r=3\), if a test pair
has labels \(i<j\) in the order along the short interval,
include \(i\)
and exclude \(j\) in the base set, as required by the
pure rule. Exclude unused special labels. Every special
completion other than an endpoint uses a private register
label, a constant label or a class label in a term
\eqref{eq:read}, never a test padding label. The other
pairs in such a triple are unrestricted or symbol pairs,
which allow \(S\). At a pure pair the other pairs allow
its repeated endpoint by this same convention. This verifies
compatibility in all cases.

Once the vertex and tuple data are fixed, all prohibitions
have bounded witnesses, and pullback under a graph
homomorphism preserves the rules. Indeed tuple bits have
distinct labels and all discrete rules allow repeated
assignments to variables of a common class. The real-valued
registers and inequalities are implemented through degree. No global frequency requirement is imposed on a subgraph.

\begin{lemma}\label{lem:exact}
For all sufficiently large \(q\) the pure and designated
roots alone give asymptotic minimum codegree ratio at most
\(\xi\) in this class. There are examples at every large
order with all these roots of ratio at least \(\xi-o(1)\),
with \(f\) supported at \(w\) in the limiting law at
\(\rho=\xi\).
\end{lemma}
\begin{proof}
Take the latter law and round the sizes. All special
labels have mass \(M\) and \(f_w=M\beta\). Use part 1 of
Proposition~\ref{prop:system} independently in each group
and the prescribed bits. Realize each register to within
\(o(1)\) by the appropriate number of ones to its private
label, separately at each vertex. These register bits have
no other discrete obligations. Include all allowed edges.
Every test root sees its base plus \(M\) times the signed
expression, up to \(o(1)\) in normalized degree. At the
output the loss is at most \(M\beta+o(1)\). Pure and symbol
roots have the required degree by construction.

For the upper bound suppose a fixed ratio \(\rho>\xi\)
holds along orders tending to infinity and pass to a limiting
law. The pure roots force full support. Put \(z=f_w/M\)
and let
\[
  e_j=\frac{1}{M}\left(\sum_{i\in E_j} f_i+
         \sum_{U\text{ in group }j}\sum_{i\in P_U}f_i\right),
             \qquad \sum_j e_j\le 2(t/M-z).
\]
In group \(j\) all special masses differ from their least
mass \(M_j\ge M\) by at most \(Me_j\). Replace each by
\(M_j\) in the changes to the base sets. This costs at
most \(Me_j\) per term, plus \(o(1)\) uniformly in the
vertices since \(q\) is fixed. By \eqref{eq:base}, dividing
by \(M_j\) yields numerical tests with errors at most
\(C_1 e_j+o(1)\), and the output gives
\(z\ge u-e_j-o(1)\) at every vertex of \(A\).
Part 2 of Proposition~\ref{prop:system} therefore gives
\(z\ge\beta-C_2e_j\) after taking limits, increasing \(C_2\)
to cover errors outside its small-error range using
\(0<\beta<1\). Both constants are independent of the number
of groups and the program.

Let \(R\) bound the number of changed terms in any row,
and \(K_0\) the fixed loss in recovering the original tests
from the normalized ones. One may take
\[
 C_1=K_0(1+R),\qquad C_2=\max\{1+CC_1,2C_1/\eps_*\}.
\]
For \(e_j<\eps_*/(2C_1)\) the stability estimate applies
at all sufficiently large orders. For the other groups
\(\beta-C_2e_j\le0\). In the output row the subtracted
term has coefficient at least \(M\) before normalization,
so its upper bound is \(M(z+e_j)+o(1)\). With \(N>2C_2\),
the smallest \(e_j\) yields
\[
 \beta\le z+\frac{2C_2}{N}(t/M-z)\le t/M .
\]

This contradicts \(t/M<\beta\).
\end{proof}

\subsection{Finite forbidden families}\label{sec:dense}

For the moment use the preceding class on the whole vertex
set, allowing every edge subject to its rules. In particular
we do not restrict edges with no pure or designated root.
Write \(\mathcal A\) for this class.

\begin{lemma}\label{lem:dense}
Under the hypotheses of Lemma~\ref{lem:exact}, \(\xi\) is the
codegree density of a finite family of \(r\)-graphs for all
sufficiently large \(q\). For every fixed \(Q\) and
positive tolerance in the proportions, by taking \(q\) large
enough the avoiding examples can be partitioned into \(Q\)
nearly equal parts so that each missing edge has at least
\(r-1\) vertices in one part.
\end{lemma}
\begin{proof}
In the lower construction every other root can use every
ordinary label not already present. These completions
create no pure or designated root and have mass
\(1-o_{q\to\infty}(1)\). In a missing edge there are
\(r-1\) vertices of a single label or \(r-1\) special
vertices. Treat all the labels of \(S\) as one block and
every other label as a block. Every block has mass \(o(1)\)
as \(q\to\infty\), by \eqref{eq:inverse}. Cutting the list
of blocks near the successive multiples of \(1/Q\) proves
the partition claim.

It remains to prove a bounded obstruction statement. We
give details since the arity of a discrete prohibition may
be much larger than \(r\). Work in a sufficiently large
\(n\)-vertex host of minimum codegree at least \(\xi n\)
outside \(\mathcal A\). Choose a fixed large sample of order
\(m\) at ratio \(\xi-\eta\) by the hypergeometric tail
bound, conditioning on each root and taking a union bound.
Choose \(\eta>0\) small and \(m\) large so that in every
sample labeling respecting the pure rule each label occurs
at least \(r-1\) times. Otherwise limiting laws with a
missing label contradict full support.

For each such labeling fix one pure root of each label in
the sample. Give every outside vertex the list of labels
compatible with all fixed roots it completes. An empty list
is an immediate obstruction to this labeling. With nonempty
lists a vertex completes at most \(b\) of these roots,
and equality determines its label, since the corresponding
sets of \(b\) windows are distinct. Pin these vertices
and the sample. There are at most
\((b-q\xi)n+O(m)\) unpinned vertices by summing the
codegrees. Any complete choice from the lists satisfies
\(v(W_i)\ge\xi\) for the empirical law, by the fixed roots.

For each \((r-1)\)-set of unpinned vertices record which
monochromatic labels allow all its pinned neighbors.
At most one is possible. Indeed, two would bound its
normalized degree by
\[
             \xi-(h\xi-a)+(b-q\xi)+O(m/n)<\xi
\]
by \eqref{eq:gap} and \(\beta<1\). Keep one pinned witness
for every rejection when needed. Impose the resulting
auxiliary constraints on unpinned vertices. Any two
assignments on the same subset respecting these constraints
differ on at most
\(J_0=(r-2)q(q-1)\) vertices, since \(r-1\) changes
from one fixed label to another are impossible.

For fixed complete vertex labels a failure of the full
rules has a bounded witness with these labels. In fact
each required bit has at most one choice compatible with
the neighbors of any one padded root reading it, since
\(v((D^0\cap D^1)\cup S)<\xi\). All padding exists on
the sample. A rejected choice has a one-neighbor witness.
After these choices and the flag bits, every remaining
failure is an edge violation or a specified discrete
prohibition. This proves the bounded assertion even though
the determination of a bit may use a vertex outside its
original tuple.

For completeness start with an assignment satisfying the
auxiliary constraints. Record a witness of failure, then
branch on changing one as yet unchanged unpinned vertex
in the witness to another listed label. At each node
record a new failure, stopping at depth \(J_0\) after
recording that failure as well. Include all vertices used
in this search, together with the sample and the pinned
certificates of the auxiliary constraints on the recorded
unpinned sets. Any admissible labeling of this bounded
subgraph extending the sample differs from the initial
assignment on at most \(J_0\) of its unpinned vertices.
It must follow some branch, always changing to its actual
label, until contradiction. If even the auxiliary constraints
are inconsistent, take a minimal inconsistent set. Assign
all but one vertex consistently, try each listed label
at the remaining vertex and run the same search using
only auxiliary violations, keeping that last vertex fixed.
Take the union over sample labelings. This gives a bound
\(M_0\) independent of \(n\), as in the search
of~\cite[Lemma 6.2]{Family}.

For instance a failed rule involving \(s_0\) vertices
and \(b_0\) readings of Boolean values uses at most
\(s_0+(r+1)b_0\) vertices, allowing one padded root
and up to two rejecting neighbors per reading. A bit
with both alternatives rejected needs at most \(r+1\)
vertices. Include also the pure, edge and auxiliary
violations in choosing \(W\). Put
\[
 K_1=W\left(1+q\sum_{i=0}^{J_0}(qW)^i\right),\qquad
 M_0=m+q^m\left(K_1+q\binom{K_1}{r-1}\right).
\]
The extra pinned vertices certify the auxiliary constraints
on the recorded unpinned set. Their labels are forced by
the original sample, so no further round of certificates
is needed. In the minimally inconsistent case compare the
two assignments on the recorded set with the fixed last
vertex removed. They both satisfy the auxiliary constraints
there. Trying the correct label of that last vertex costs
one of the \(q\) initial branches and no unit of depth.

Forbid every \(r\)-graph of order at most \(M_0\) outside
\(\mathcal A\). All lower examples avoid them, and above
\(\xi\) the bounded obstruction and Lemma~\ref{lem:exact}
apply. This proves the lemma.
\end{proof}

\subsection{Monotone changes of variable}

An increasing rational fractional linear change of variable
regular at \(z\in\LL_c\) with image in \((0,1)\) preserves
\(\LL_c\). A decreasing one gives the upper version used
in Proposition~\ref{prop:system}. Indeed clip the branch
outputs to a closed rational interval about \(z\) where the
map has bounded derivative and values in \([0,1]\).
Use a constant number of extra places and round in the
required direction. Before applying the map truncate the
branch output down to the required number of places.
This avoids any dependence of the arithmetic cost on the
full length of a branch output. The extra precision may
depend on the coefficients, even though the exponent \(c\)
does not. The argument works uniformly on a fixed compact
subinterval of regularity.

These operations need only a fixed number of extra
tapes, since the coefficients may be included in the
program. The same holds for coefficients in a fixed
real quadratic field. On a compact interval of regularity,
enclose the square root by bisection and the value by
interval arithmetic to the desired precision, allowing a
further constant number of places. This costs polynomial
time on the truncated input. Taking the appropriate
endpoint gives the required direction of rounding.

Take \(A_0=r-1\). We have proved for all \(r\ge3\)
\begin{equation}\label{eq:families}
   \LLlt{r-1}\subseteq \Gamma_r^{\mathrm{fin}} .
\end{equation}
The rational values are available even for single graphs
by~\cite{High}. For an irrational \(\xi\in\LL_c\),
\(0<c<r-1\), apply Lemma~\ref{lem:dense} as follows.

Take any sufficiently late upper continued fraction
convergent \(b/q\) with its predecessor \(a/h\).
Writing \(\xi=(bv+a)/(qv+h)\) with \(v>1\) gives
\(\beta=1/v\in(0,1)\), a decreasing function of \(\xi\)
for the fixed convergents. Both \(h\) and \(q-h\) tend to
infinity, the latter being at least the denominator two
steps back. Because the numerical tests are fixed independently of
the program, arbitrarily slow growth of these two
denominators suffices.

\section{A transfer from two finite families}\label{sec:transfer}

\subsection{The two shadows and the exact threshold}

The starting point is the reciprocal addition of Xiao and
Yang~\cite[Lemma 3.2]{Dense}. Their five-uniform construction
uses two shadows on opposite sides of a partition. We work with
shadows of orders \(r,t\) in uniformity \(r+t-2\), including
two triple systems in uniformity four. We obtain a transfer at
the exact value, with finite families as inputs. The new issue
is already visible when \(x=y\). Take two equal classes \(A,B\)
and allow an edge with three vertices in one class and one in
the other if the triple belongs to a prescribed system of
codegree ratio \(x\). Exclude edges with two vertices on each
side. A root with two vertices in \(A\) and one in \(B\) has
minimum completion rate \(x/2\), as desired. But a triple
missing from the system on \(A\) has no completion at all
until we add edges inside \(A\).

Two requirements on these internal edges pull in opposite
directions. Every missing triple needs many neighbors. Yet
the entire product of the large samples used in the upper bound
must never fit inside one class. For small \(x\) we use a tournament
on a partition of the triple system. Every color must have a
successor in a large product, while three colors on a directed
triangle admit no completion. This will force both \(A\) and \(B\)
to occur in the product.

There remains a quantifier issue. If we sample at a rate strictly
above the proposed threshold \(g\), the sample size can grow without
bound as the excess tends to zero. Each choice of sample size could
give a different forbidden graph. Instead we fix a base of rate
below \(g\). In uniformity four, for
a pair \(a\in A,b\in B\), the graph of pairs
\(uv\) with \(abuv\) an edge has no edge across the partition.
Its minimum degree in the host is linear. Consequently a bounded
number of short paths suffice to determine the sides of all vertices
of a forbidden configuration once the base colors are known.
The paths also work in a product because the other coordinates can
follow a walk of any prescribed length from any starting vertex.
This last fact lets us use a different obstruction in every factor.

The categorical product \(\prod_i H_i\) of a finite nonempty list
of \(k\)-graphs has vertex set \(\prod_i V(H_i)\). A \(k\)-set is
an edge if it projects to an edge in every factor. A list of vertices
is \emph{compatible} if its entries are distinct in every coordinate.
In particular the neighborhood of a compatible root is the product
of its projected neighborhoods. We use classes closed under taking
subgraphs and isomorphism, called monotone classes.

For \(s>0\), say that a monotone class \(\V\) of \(k\)-graphs
\emph{excludes products at \(s\)} if, for some \(m_0\), no product
of \(k\)-graphs \(H_i\) with
\[
             |V(H_i)|\ge m_0,\qquad \co(H_i)\ge s|V(H_i)|
\]
belongs to \(\V\). The order bound is uniform in the number of
factors. In particular, if \(s'>s\), the same exclusion at \(s'\)
holds after deleting any fixed number of vertices per factor,
provided the original factors are sufficiently large.

For use in this section set \(\gamma(\varnothing)=1\), since
a vacuous restriction allows the complete graph. Let \(\F\)
be a finite family of \(r\)-graphs with
\(\gamma(\F)=x\in(0,1]\). We require an \(r\)-graph \(U\)
and an \((r+1)\)-graph \(V\) on the same \(m\) vertices, for all
sufficiently large \(m\), with
\begin{equation}\label{eq:input}
\begin{gathered}
 U\text{ is }\F\text{-free},\quad \co(U)\ge (x-o(1))m,\quad V\in\V,\\
 |N_V(T)|\ge(x-o(1))m\qquad
             \text{for every }r\text{-set }T\notin E(U).
\end{gathered}
\end{equation}
All errors are uniform over the specified roots. We call \(V\)
a completion of the missing edges at rate \(x\). Only the
second graph is subject to product exclusion. For the empty
family the complete \(r\)-graph and the edgeless
\((r+1)\)-graph meet this condition at every \(s>0\), since
no edges are missing.

\begin{theorem}\label{thm:transfer}
Let \(r,t\ge3\), \(k=r+t-2\), and let \(\F,\G\) be
finite families of \(r\)-graphs and \(t\)-graphs, respectively.
Assume that \(\F\ne\varnothing\). We allow \(\G=\varnothing\).
Write \(x=\gamma(\F), y=\gamma(\G)\), both positive, and put
\[
                    g=(1/x+1/y)^{-1}.
\]
Suppose that for some \(s\in(0,g)\) the following conditions hold.
\begin{enumerate}
\item If \(t=3\), the family \(\F\) satisfies \eqref{eq:input}
for a class \(\V_A\) excluding products at \(s\).
\item If \(r=3\), the family \(\G\) satisfies \eqref{eq:input}
for a class \(\V_B\) excluding products at \(s\).
\end{enumerate}
Then \(g\in\Gamma_k\).
\end{theorem}

\subsection{The lower bound and the two shadows}

For a partition \(A,B\) of a \(k\)-graph let the weight of an
edge be its number of vertices in \(B\). The shadow on \(A\)
consists of the \(r\)-sets in \(A\) occurring in edges of weight
\(t-2\). The shadow on \(B\) consists of the \(t\)-sets in \(B\)
occurring in edges of weight \(t\). Call a partition admissible if
\begin{enumerate}
\item there is no edge of weight \(t-1\),
\item the two shadows are respectively \(\F\)-free and \(\G\)-free.
\end{enumerate}
For each internal class \(\V_A,\V_B\) left unspecified by the
theorem use the class of edgeless \(k\)-graphs, which excludes
products at \(s\). Let \(\C\) be the monotone class of \(k\)-graphs
with an admissible partition whose two induced graphs belong
to \(\V_A,\V_B\), respectively.

Take class proportions \(g/x,g/y\), rounding to integers.
On \(A\) take a near-extremal \(\F\)-free \(r\)-graph \(U_A\)
and an empty \(k\)-graph \(V_A\) if \(t\ge4\). If \(t=3\) take
the pair \(U_A,V_A\) supplied by \eqref{eq:input}, using \(r=k-1\).
Do the same on \(B\) with \(r,t\) and the families interchanged.
Include the internal edges of \(V_A,V_B\). The crossing edges
are given by the following table.
\[
\begin{array}{cl}
\text{weight}&\text{condition for inclusion}\\\hline
 t-2 & \text{the \(r\) vertices in \(A\) form an edge of \(U_A\)}\\
 t-1 & \text{never included}\\
 t   & \text{the \(t\) vertices in \(B\) form an edge of \(U_B\)}\\
 \text{other} & \text{always included}
\end{array}
\]

A root with \(t-2\) vertices in \(B\) extends in \(A\) at
rate \(x-o(1)\) relative to \(A\). A root with \(t-1\) vertices
in \(B\) extends in \(B\) at rate \(y-o(1)\) relative to \(B\).
For a root with at most \(t-3\) vertices in \(B\) and at least
one there, every unused vertex of \(A\) works. A root entirely
in \(A\) extends to all of \(B\) when \(t\ge4\). When \(t=3\)
it extends to all of \(B\) if it belongs to \(U_A\), and has
the internal completions from \eqref{eq:input} otherwise.
The remaining cases follow by exchanging the two sides, since
\(k-(t-1)=r-1\). Thus \(\co\ge(g-o(1))n\) on \(n\) vertices
in \(\C\).

Conversely, fix \(\eps>0\). A sufficiently large \(n\)-vertex host
\(H\) of minimum codegree at least \((g+\eps)n\) has no admissible
partition with both classes of size at least \(k\). Indeed fix
\(t-2\) vertices of \(B\) and vary an \((r-1)\)-set in \(A\).
All neighbors must be in \(A\) by the excluded weight.
Likewise, fixing \(r-2\) vertices in \(A\) and varying a
\((t-1)\)-set in \(B\) forces all neighbors into \(B\).
Thus both shadows have minimum codegree at least \((g+\eps)n\),
and both classes have linear size. The shadow bounds would give
\[
       (g+\eps)n\le(x+o(1))|A|,\qquad
       (g+\eps)n\le(y+o(1))|B|,
\]
contradicting \(|A|+|B|=n\). We shall apply this observation to
the full host, without restrictions on its internal edges.

\subsection{A coordinate determining the partition}

We first analyze products of dense bases. The argument uses the
swap method of Xiao and Yang~\cite[Lemma 3.2]{Dense}. A single
excluded weight suffices for the swap argument. It leaves open
the possibility of a coloring depending on parity in several
factors, which we rule out using the first shadow.

\begin{lemma}\label{lem:coordinate}
Fix \(s<d<g\). For all large \(m\), consider a product of
\(m\)-vertex \(k\)-graphs of minimum codegree at least \(dm\).
Suppose it has a partition witnessing membership in \(\C\).
After deleting at most \(k-1\) vertices from each factor, the color
of every remaining tuple depends on a single coordinate, and
each of the two colors occurs on at least \(k\) entries of that
coordinate.
\end{lemma}
\begin{proof}
Write the coloring \(f\) in \(\mathbb F_2\), with \(B\) of color
one. A swap exchanges one coordinate of a compatible pair.
Call it odd if it changes the sum of the two colors in
\(\mathbb F_2\). After deleting any bounded number of vertices
per factor both colors still occur, since a constant coloring
would put the remaining product in one of \(\V_A,\V_B\).

If an odd swap occurs, orient it so the pair weights are
\(j,j+1\) with \(j=0\) or \(1\). Append \(k-3\) tuples of
total weight \(t-2-j\), successively avoiding all entries already
used. This is possible since \(0\le t-2-j\le k-3\) and both
colors remain available. Complete the
resulting compatible root coordinatewise. The same tuple completes
the root after the swap, since the projections as sets are unchanged.
The two edge weights are \(t-2+b,t-1+b\) for the bit \(b\) of
the completion. One of these weights is \(t-1\), so no swap is odd.

For one coordinate split the array into rows indexed by that
coordinate and columns indexed by the remaining tuples. The sum
on the four corners of every rectangle with distinct rows and
compatible columns is zero in \(\mathbb F_2\). For arbitrary
columns insert a third column avoiding both in every coordinate
and add the two identities. Hence changing one coordinate changes
the bit by an amount independent of all other coordinates.
Changing coordinates successively from a reference tuple yields
\[
                   f(v)=c+\sum_i f_i(v_i)
                            \quad\text{in }\mathbb F_2 .
\]
The same expression holds trivially with just one factor.

In each factor remove any bit class of size below \(k\), deleting
at most \(k-1\) entries. Absorb the constant coordinates into \(c\).
For a varying coordinate \(i\) let \(S_i\subseteq\mathbb F_2^k\)
be the set of ordered bit vectors on its remaining ordered edges.
Any \(k-1\) prescribed bits can be realized at any \(k-1\)
positions and extended to an ordered edge. Thus \(S_i\) meets
every edge of the \(k\)-dimensional cube. It has size at least
\(2^{k-1}\), and equality forces one parity class. Indeed the complement
is independent, and an independent set of size \(2^{k-1}\) accounts for
all cube edges by regularity. The two sets then give the unique
bipartition of the connected cube.

If two coordinates vary and one has more than \(2^{k-1}\) vectors,
their sum is the entire cube, since each translate of one meets
the other. Fixing ordered edges elsewhere and aligning in order
would give an edge of weight \(t-1\). If at least two coordinates vary
and all their sets have size \(2^{k-1}\), the output vectors form a
parity class. The class containing weight \(t-1\) is forbidden.
In the other class every compatible root with \(r\) vertices in
\(A\) and \(t-3\) in \(B\) must extend to a vertex of \(B\).
The output weight is \(t-2\), since \(t-3\) has forbidden parity.
Choose a compatible list with \(t-3\) vertices in \(B\) and as
many vertices in \(A\) as the order of a fixed member of \(\F\).
We can do so by successively deleting entries, since a constant
coloring is excluded after bounded deletions. Every \(r\)-subset
of the list in \(A\) therefore belongs to the first shadow.
This contradicts \(\F\)-freeness. There is thus exactly one varying coordinate.
\end{proof}

\subsection{A bounded obstruction for each base coloring}

For a \((k-2)\)-set \(R\) in a \(k\)-graph \(H\), let
\(L_R(H)\) be the graph on \(V(H)\setminus R\) with
\(uv\) an edge if \(R\cup\{u,v\}\) is an edge of \(H\).
If \(R\) contains exactly \(t-2\) vertices of \(B\) in a partition
without an edge of weight \(t-1\), the endpoints of every edge of
\(L_R(H)\) have the same color.
This constraint on paths is the only information we need to
transmit beyond a fixed sample.

Fix \(d\) as in Lemma~\ref{lem:coordinate} and choose \(m\)
sufficiently large in terms of \(g,d,s,\F,\G,\V_A,\V_B\).
A \emph{base} is a set \(W\) of \(m\) vertices inducing minimum
codegree at least \(dm\). Consider the following requirement on
a \(k\)-graph \(E\) with a base \(W\).

\begin{quote}
For every \(W'\subseteq W\) with \(|W\setminus W'|\le k-1\), and
every coloring of \(W'\) with at least \(k\) vertices of each
color, there exist a \((k-2)\)-set \(R\subseteq W'\) with exactly \(t-2\)
vertices in \(B\) and a set
\(W'\subseteq X\subseteq V(E)\) such that
\begin{enumerate}
\item every vertex of \(X\setminus R\) is connected in
\(L_R(E[X])\) to \(W'\setminus R\), allowing paths of
length zero,
\item the coloring of \(W'\) has no admissible extension to \(E[X]\).
\end{enumerate}
\end{quote}
Call this requirement \((*)\). The internal conditions defining
\(\C\) are absent from \((*)\).

\begin{lemma}\label{lem:bounded}
There is an \(M\) independent of \(\eps\) such that, for each
\(\eps>0\), every sufficiently large \(n\)-vertex \(k\)-graph
\(H\) with \(\co(H)\ge(g+\eps)n\) contains a graph \(E\) of
order at most \(M\) with a base satisfying \((*)\).
\end{lemma}
\begin{proof}
For every \((k-2)\)-set \(R\) the minimum degree of \(L_R(H)\) is
at least \(gn\). Hence it has at most \(1/g\) components, each
of diameter at most \(D=\lceil3/g\rceil\). In fact the open
neighborhoods at positions \(0,3,6,\ldots\) on a shortest path
are disjoint.

Choose \(W\) uniformly among the \(m\)-sets. We may arrange
simultaneously that \(W\) is a base and that for each \((k-2)\)-set \(R\subset W\)
every component of \(L_R(H)\) contains at least \(k\) members
of \(W\). To see the first assertion condition on any \(k-1\)
sample positions and apply the hypergeometric lower-tail bound
to the remaining \(m-k+1\) positions. For the second assertion condition on
\(k-2\) positions and use the same bound for each component, whose
size is at least \(gn\). The combined failure probability is at
most \(O_{g,k}(m^{k-1})\exp(-\Omega_{g,d,k}(m))\). We fix \(m\) large
enough that this is less than one.

Given \(W'\) and its coloring as in \((*)\), choose such a set \(R\). Every component still meets \(W'\).
If two vertices of \(W'\) of opposite colors lie in one component,
adjoin to \(W'\) a shortest path between them. This gives \(X\)
because all edges of the path must be monochromatic.

Otherwise there is a unique componentwise constant extension to
\(V(H)\setminus R\). Together with the given colors on \(R\)
it fails admissibility by the two shadow bounds above. Retain a
violating edge or a copy in a shadow of a member of its forbidden
family. In the latter case retain also a completing set for
each edge of the copy. These vertices number at most
\[
    L=\max\bigl(\{k\}\cup
       \{|V(F)|+(k-3)|E(F)|:F\in\F\cup\G\}\bigr).
\]
For each retained vertex outside \(R\) take a shortest path
in its component to \(W'\). Let \(X\) be the union of \(W'\),
the retained vertices and these paths. Any admissible extension
would agree on the retained vertices with the coloring just
constructed, giving the same violation.

Take the induced graph on \(W\) and all the resulting sets \(X\).
There are at most \(3^m\) choices of the partially colored base,
so \(M=m+3^m L(D+1)\) suffices.
\end{proof}

\subsection{Lifting the paths to a product}

\begin{lemma}\label{lem:lift}
No nonempty finite product of \(k\)-graphs with bases satisfying
\((*)\) belongs to \(\C\).
\end{lemma}
\begin{proof}
Suppose a partition of the product witnesses membership in \(\C\).
Restrict to the product of the bases and apply
Lemma~\ref{lem:coordinate}. Call the distinguished coordinate
active and its factor \(E\). Write \(W'\) for the trimmed
base in \(E\), and \(Z\) for the product of the other trimmed
bases. Each row \(v\in W'\) has a common color on all
\((v,z)\), \(z\in Z\). Apply \((*)\) to this coloring to
obtain \(R,X\). For just one factor the given partition on
\(X\) is already a contradiction, so we can assume that there
are other factors.

If \(uv\) is a link edge in \(L_R(E[X])\) and row \(u\)
has constant color on \(Z\), row \(v\) has the same constant color.
Indeed fix \emph{any} \(z\in Z\). Take an ordered edge through
each coordinate of \(z\) inside the corresponding trimmed base.
Such edges exist by the base codegree bound. Aligning them with
\(R\cup\{u,v\}\), with \(z\) in position \(v\), gives a product edge whose
first \(k-2\) positions have exactly \(t-2\) entries in \(B\). Its last two colors must agree.
Induction along the paths gives a coloring of all of \(X\)
constant on each row over \(Z\).

This coloring is admissible on \(E[X]\). An edge of weight \(t-1\) would lift
by aligning with arbitrary edges in the other trimmed bases.
For a violation in a shadow, assign the vertices of the forbidden
copy compatible transverse tuples from \(Z\), possible since
\(m-(k-1)\ge L\). For each edge of the copy fix a witnessing
edge of \(E[X]\). Its prescribed positions on the shadow side
number either \(r\) or \(t\), both at most \(k-1\). In each other trimmed base
extend the prescribed entries to an edge, first filling arbitrary
distinct positions up to \(k-1\), then using the codegree bound.
Align these edges with the witnessing edge in \(E[X]\).
The positions on the other side can be filled separately for
each shadow edge. The resulting copy in the product shadow contradicts
admissibility there. This proves the assertion and contradicts
\((*)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
Take one representative of every isomorphism type of order at
most \(M\) with a base satisfying \((*)\), and let \(P\) be their
categorical product. The collection is finite and nonempty by
Lemma~\ref{lem:bounded} applied to complete hosts. By
Lemma~\ref{lem:lift} and monotonicity every member of \(\C\)
is \(P\)-free. This gives \(\gamma(P)\ge g\).

For the opposite bound fix \(0<\eps<1-g\). In an \(n\)-vertex
host \(H\) of minimum codegree at least \((g+\eps)n\), choose
a sample size \(N\) sufficiently large in terms of \(\eps\) for
Lemma~\ref{lem:bounded} at \(\eps/2\). Increase \(N\) so that at
least half the \(N\)-sets have minimum codegree at least
\((g+\eps/2)N\) for all large \(n\), by the same conditioning
and union bound as for the base.
Each such set contains one of the
factors. For some factor \(E\) of order \(v\) we have
\(\Omega(n^v)\) labeled copies by double counting, as any single
copy belongs to at most \(\binom{n-v}{N-v}\) samples.

Use these copies as edges of a \(v\)-partite \(v\)-graph on
\(v\) copies of the host vertex set. The complete multipartite
subgraph theorem of Erdős~\cite{Erdos} gives a complete partite
subgraph with \(|V(P)|\) vertices per class. Its classes use
disjoint original vertices since each transversal is an injection.
Thus \(H\) contains a blow-up of \(E\) which contains \(P\) by
projection to its \(E\)-coordinate. Only \(N\) and the lower
bound on the order of \(H\) have depended on the excess. This
proves \(\gamma(P)\le g\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unconditional}]
If \(r,t\ge4\), both completion requirements in
Theorem~\ref{thm:transfer} are vacuous. For the second assertion
a single edge gives zero. For \(x>0\), use a family \(\F\)
realizing \(x\), let \(t=k+2-r\ge4\), and take
\(\G=\varnothing\). If \(r=3\) the sole completion requirement
is on this empty family. Substituting \(y=1\) proves the claim.
\end{proof}

\section{Completions of missing triples below one half}
\label{sec:small}

For an integer \(h\ge1\) let \(Q=3^h\). On the words of length
\(h\) over \(\{0,1,2\}\), orient each pair by the first coordinate
where the words differ, using \(0\to1\to2\to0\). Call the resulting
tournament \(T_h\). Every vertex has \((Q-1)/2\) outneighbors, by
summing \(3^{h-j}\) over the possible first differences \(j\).
For any pair of vertices, at most \(Q/3\) third vertices form a
directed triangle with them. Indeed a third word differing earlier
than the pair compares identically with both. At the first difference
of the pair the third word must use the remaining letter, since
otherwise one vertex of the triangle beats both others or loses
to both.

Let \(\D_h\) consist of \(4\)-graphs admitting a labels in \(T_h\). The allowed multisets of labels on edges are as follows.
\begin{enumerate}
\item \(i,i,i,j\) with \(i\to j\),
\item \(i,i,j,l\) with \(i,j,l\) distinct and their tournament
transitive.
\end{enumerate}
For example, a triple of three different labels on a directed
triangle has no possible fourth label. A pure triple of label
\(i\), on the other hand, may use any outneighbor of \(i\).

\begin{lemma}\label{lem:tournament}
The class \(\D_h\) excludes products at every \(s>0\).
If a triple system \(U\) on \(m\) vertices contains every triple
from three different parts of a partition into \(Q\) classes
of proportions within \(\eta\) of \(1/Q\), it admits a graph
\(V\in\D_h\) such that for every triple \(R\notin E(U)\),
\[
  |N_V(R)|/m\ \ge\
  \min\left\{\frac{Q-1}{2Q},\,\frac23-\frac2Q\right\}-Q\eta .
\]
\end{lemma}
\begin{proof}
Assume such a product has a labeling. Whenever a present
label can be eliminated by deleting at most two entries in each
factor, do so. We remove at most \(2Q\) entries per factor. For
sufficiently large factors the remaining product is nonempty and
every compatible triple still has a completion there. Any three
remaining labels, with repetitions allowed, can be realized on
a compatible triple. Indeed the projections of two previous
choices cannot eliminate a remaining label.

Let \(S\) be the set of remaining labels. For any \(i\in S\)
a compatible triple of label \(i\) requires an outneighbor in
\(S\). A finite tournament in which every vertex has an
outneighbor has a directed triangle. Indeed following outgoing
edges gives a directed cycle, and a chord of a shortest cycle
of length greater than three gives a shorter one. A compatible
triple on the three labels of this triangle has no completion,
a contradiction.

For the numerical bound label the classes by the words and use
all allowed edges. A missing triple either is pure, in which case
it has all the outneighbor classes available, or has two labels
\(i,j\), in which case every class outside \(\{i,j\}\) making
a transitive triple with \(i,j\) is available. The two counts
above give the assertion.
\end{proof}

\section{Adjoining an independent set}\label{sec:enlarge}

Write \(\Psi(t)=1/(2-t)\). We recall the finite-family
version of the standard transfer for this map
\cite{ADLY,XY}, including the lower construction we need.

\begin{lemma}\label{lem:join}
For a finite family \(\F\) of \(k\)-graphs of density \(t<1\),
there is a finite family \(\F^+\) of density \(\Psi(t)\)
avoided by every graph admitting a partition into an
\(\F\)-free class and an independent class.
The family \(\F^+\) can be taken to be a singleton if \(\F\)
is a singleton.
\end{lemma}
\begin{proof}
Take \(k-1\) disjoint members of \(\F\), with repetitions
allowed. To every transversal of their vertex sets attach a
fresh member of \(\F\), joining the transversal to each of its
vertices. Use all choices independently to form \(\F^+\).
In a partition as above each of the original copies contains a
vertex in the independent class. The transversal of these
vertices has its attachment entirely in the other class,
a contradiction. Taking the \(\F\)-free part of proportion
\(b=\Psi(t)\) with near-optimal minimum codegree and using
all crossing edges gives the lower bound, since
\(1-b+tb=b\).

Conversely, in a large host with \(\co\ge(b+\eps)n\), there
are \(k-1\) disjoint original copies since \(b>t\). Each
transversal neighborhood \(W\) has size at least
\((b+\eps)n\) and induces minimum codegree at least
\(|W|-(1-b-\eps)n\). Its relative minimum codegree is at least
\(1-(1-b-\eps)/(b+\eps)>t\) by a fixed margin. Hence all
attachments can be found disjointly, as there are only boundedly
many vertices to avoid. With a single input graph the choices
give just one isomorphism type.
\end{proof}

\begin{proposition}\label{prop:complete}

For every irrational \(x\in\LLlt{2}\) and every
\(s\in(0,1)\), there is a finite family \(\F\) of triple
systems of density \(x\) satisfying \eqref{eq:input} for a class
excluding products at \(s\). In the second line of
\eqref{eq:input} we can require at least \((x+\lambda)m\)
neighbors for some fixed \(\lambda>0\).
\end{proposition}
\begin{proof}

For \(0<x<1/2\), choose \(h\) large and \(\eta\) small
so the lower bound of Lemma~\ref{lem:tournament} exceeds
\(x\). Apply Lemma~\ref{lem:dense} as in \eqref{eq:families}
with \(Q=3^h\), then Lemma~\ref{lem:tournament}.
The identity
\[
         \frac1{1-\Psi(t)}=1+\frac1{1-t}
\]
reduces the general case to passing from \(t\) to \(b=\Psi(t)\).
Indeed subtracting integers from \(1/(1-x)\) until it lies
in \((1,2)\) reduces the claim to that case, preserving membership in \(\LLlt{2}\)
and irrationality under the inverse change of variables.

Use the assertion for \(t\) with parameter \(s/2\). Denote the
graphs by \(U_C,V_C\), the class by \(\V_C\), and the surplus by
\(\lambda\). Choose a single \(4\)-graph \(F_0\) with
\(0<v=\gamma(F_0)<s/2\), possible by Piga and
Schülke~\cite{PS}. The class of \(F_0\)-free graphs excludes
products at \(s/2\), since copies of \(F_0\) in all sufficiently
large factors can be aligned.

Split the \(m\) vertices into \(C,D\) of proportions \(b,1-b\)
up to rounding. On \(C\) take the given pair at order \(|C|\).
For the new triple system use \(U_C\), all triples meeting
both parts and none inside \(D\). Lemma~\ref{lem:join} gives
the finite forbidden family and the first line of
\eqref{eq:input}. The missing triples are precisely the triples
of \(D\) and the missing triples inside \(C\).

A difficulty arises if we simply join every triple in one part
to every vertex of the other. Even with both internal graphs
empty, the resulting \(4\)-graph with equal parts has minimum
codegree ratio approaching \(1/2\). We use the surplus at \(C\)
to prevent this case. Fix an integer \(J\ge3\) so large that
\(3(1-b)/J<b\lambda/2\).

Define the new monotone class \(\V\) by allowing any partition
\(C,D\) with internal \(4\)-graphs in \(\V_C\) and the
\(F_0\)-free class, respectively. Allow all edges with three
vertices in \(D\), and no edge with two in each part. For
each \(w\in D\) require a map \(f_w:C\to[J]\) such that the
three \(C\)-vertices on any edge with sole \(D\)-vertex \(w\)
have pairwise distinct values under \(f_w\).

This class excludes products at \(s\). Indeed, suppose such a
product has a representation. Both parts survive any deletion
of at most \(J+1\) entries per factor by the internal exclusions
at \(s/2\), for sufficiently large factors. Choose a tuple
\(w\in D\) and \(J+1\) tuples of \(C\), all compatible, by
successively avoiding used entries. Two of the latter tuples
agree under \(f_w\). Together with \(w\) they have no completion,
contrary to positive codegree in every factor.

For the construction of \(V\) use \(V_C\) on \(C\) and a
near-extremal \(F_0\)-free graph on \(D\). Take independent
uniform values of all maps and include all permitted crossing
edges. Each triple of \(C\) has independent chances at least
\(1-3/J\) of extension by the vertices of \(D\). By concentration
and a union bound we may ensure that each such triple has at least
\((1-3/J)|D|-o(m)\) such extensions. A missing triple in \(C\)
therefore has normalized degree at least
\[
      b(t+\lambda)+(1-b)(1-3/J)-o(1)
                   \ge b+b\lambda/2-o(1).
\]
A triple of \(D\) has normalized degree at least
\(b+(1-b)v-o(1)\). Thus both kinds have a fixed positive surplus,
as required for the next step.
\end{proof}

\subsection{Completions for larger roots}
\begin{proposition}\label{prop:many}
If \(r\ge4\) and \(x\in\LLlt{r-1}\) is irrational, the
family in \eqref{eq:families} can be chosen to satisfy
\eqref{eq:input} for a class excluding products at every
positive rate, with a fixed positive surplus.
\end{proposition}
\begin{proof}
Use the partition of Lemma~\ref{lem:dense} with \(Q\) large
and tolerance \(\eta\) small enough that
\(1-2/Q-2\eta>x\). For \(V\) take all edges of multiplicity
type \((r,1)\) or \((r-1,1,1)\). Each missing root may use
all classes it misses. Suppose a product at positive rate
admits these types. As in Lemma~\ref{lem:tournament}, delete
any color removable at a cost of at most \(r-1\) entries
per coordinate, until no such color remains. At least two
colors remain since the product still has edges. Choose
two compatible tuples of each of two colors, then fill
arbitrary compatible positions up to a root of size \(r\)
and extend to an edge. If the largest multiplicity in this
edge is at least \(r-1\), the only possible type is
\((r-1,2)\). Neither this nor smaller maximum multiplicity
is permitted.
\end{proof}

\begin{corollary}\label{cor:pair}
For every \(k\ge4\), \(\LLlt{2}\subseteq\Gamma_k\).
\end{corollary}
\begin{proof}
It suffices to treat \(0<g<1/2\) by Lemma~\ref{lem:join}
and \(\gamma(\text{one edge})=0\). Indeed the inverse
step subtracts one from \(1/(1-g)\).
For irrational \(g\) take \(x=y=2g\). For rational \(g\)
choose a quadratic irrational \(g/(1-g)<x<1\) and put
\(y=gx/(x-g)\). Both inputs are irrational in
\(\LLlt{2}\) and \(0<y<1\). Use \(r=k-1,\ t=3\).
Proposition~\ref{prop:complete} supplies both completions
when \(k=4\). For \(k\ge5\) apply Proposition~\ref{prop:many}
to the first input and \eqref{eq:families} to the second.
Theorem~\ref{thm:transfer} gives \(g\).
\end{proof}

The following rational inputs work even if the second family
is arbitrary.

\begin{lemma}\label{lem:high}
For \(k\ge5\) and every integer \(h\ge2\), the number
\(x=1-1/h\) is attained by a finite family of \((k-1)\)-graphs
satisfying \eqref{eq:input} for a class excluding products at
every \(s>0\).
\end{lemma}
\begin{proof}
Start with a single \((k-1)\)-edge and apply
Lemma~\ref{lem:join} \(h-1\) times. The resulting graph of
density \(1-1/h\) is avoided by the complete \(h\)-colorable
\((k-1)\)-graph \(U\) on balanced classes, whose edges are all
nonmonochromatic \((k-1)\)-sets. Indeed one can remove its last
independent class and use induction. Its minimum codegree is
\((x-o(1))m\).

Allow in \(V\) only edges having \(k-1\) vertices in one class
and one in a different class. Taking all these edges supplies
every missing \((k-1)\)-set with \((x-o(1))m\) completions.
The monotone class admitting such a coloring, with unrestricted
class sizes, excludes products at every positive rate. Choose
two product edges whose entries are disjoint in every coordinate
by finding two disjoint edges in each factor. From each edge
select two vertices of different colors. Among the resulting
four compatible tuples no color occurs more than twice.
Extend them to an edge in the product using \(k\ge5\) and the
positive codegrees of the factors. No color can occur \(k-1\)
times, a contradiction.
\end{proof}

\begin{corollary}\label{cor:high}
If \(k\ge5\), \(h\ge2\), and \(y\in(0,1)\) is the codegree density
of any finite family of triple systems, then
\[
                   \left(\frac{h}{h-1}+\frac1y\right)^{-1}
                         \in\Gamma_k .
\]
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:transfer} with the first input supplied
by Lemma~\ref{lem:high}.
\end{proof}

\section{Using every position of a root}\label{sec:four}

The reciprocal sum in Corollary~\ref{cor:pair} loses one
position. In a four-graph, for example, the first shadow
can store a bit of two arguments on a pair. To read a
third argument we use the opposite vertex of the actual
four-edge. There are two difficulties. The tree on the
other side must reach the required depth even if that
side has a small deficit in degree. Also, the vertex
completing a root may change when an edge is lifted to
a product. We control the first loss by taking the two
window denominators on different scales. For the second
we retain a list test only at neighbors whose labels
are forced by a bounded set of edges.

\begin{proposition}\label{prop:four}
For every \(k\ge4\),
\(\LLlt{k-1}\cap(0,1/2)\subseteq\Gamma_k\).
\end{proposition}

\subsection{The side parameters and the two trees}

Fix \(g\in\LL_c\cap(0,1/2)\) with \(0<c<k-1\).
Use the shadows of Section~\ref{sec:transfer}, of orders
\(r_A=k-1\) on \(A\) and \(r_B=3\) on \(B\).
Thus weight counts vertices in \(B\), weight two is
forbidden, and weights one and three give the two shadows,
respectively. Our target rates satisfy
\[
         \frac1{X_A}+\frac1{X_B}=\frac1g,\qquad
         X_i=\Psi^{j_i}(\xi_i),\qquad 0<\xi_i<1 .
\]
In a triple shadow we require \(\xi_i<1/2\).
When \(r_A\ge4\) take \(j_A=0\).

Choose a quadratic irrational \(g/(1-g)<X_B<1\)
so that \(X_A=gX_B/(X_B-g)\) is irrational. For rational
\(g\) this follows from the inverse formula for \(X_B\).
For irrational \(g\) choose \(X_B\) in one of
\(\Q(\sqrt2),\Q(\sqrt3)\) missing \(g\), possible since
the intersection of the two fields is \(\Q\). Then
\(X_A\in(0,1)\) belongs to \(\LL_c\).
Indeed the increasing change of variable above has
bounded derivative near \(g\), and rational bisection
for the fixed square root adds only polynomial time at
the required precision. Use inverse joins on each triple
shadow as in Proposition~\ref{prop:complete}. Thus
\(\xi_A\) is irrational in \(\LL_c\) and \(\xi_B\) is
quadratic irrational.

The classes in each tree system are local to that system.
Use the same parameters \(a,d,\alpha,D,w_0\) of
Proposition~\ref{prop:system} on both sides, with
\(c(a+4)<(k-1)a\). Use arity \(k-1\) on \(A\) and
arity two with exponent \(1/4\) on \(B\), increasing \(a\)
if necessary. Allow a fixed number of arithmetic tapes.
On either side write \(q,b,h,a_0\) for the window
parameters, using \(a_0\) in place of \(a\) in the window
formulas. Choose the windows from the upper convergents
of \(\xi_i\) as after \eqref{eq:families}. In particular
\(\beta_i=(b_i-q_i\xi_i)/(h_i\xi_i-a_{0,i})\) has the
required upper approximation, in polynomial time for
\(B\). Use \(N\) paired groups, for a sufficiently large
constant specified below. The order of choice is essential.
First fix the tests and \(N\), then fix the entire system
on \(B\), including a sufficiently large \(q_B\).
Finally take \(q_A\) arbitrarily large.

The labels on side \(i\) are \(j_i\) separate block
labels and the \(q_i\) labels of a core. Prohibit shadow
edges within one block. All other shadow edges meeting a
block are unrestricted by the label rules. Within a core
use the dense rule of Lemma~\ref{lem:dense}, modified only
for bits of arity \(k-1\) on \(A\). Its pure rule, all
numerical tests and all lower arity readings are unchanged.
On \(B\) additionally forbid in the shadow the finite
family \(\F_B\) of density \(X_B\) obtained by
Lemma~\ref{lem:dense} for this core followed by \(j_B\)
joins. Each member has an edge.

For a group on \(A\), match its tree to the paired tree
on \(B\). Use a bit on a pair consisting of a main class
representative of a cell of the first tree and one of the
second. Read it with \(k-3\) fresh private padding labels
in the first core. Require all pairs of roots to match.
For every matched pair and every letter, require all
witnessed children of that letter to match, using the arrow
and common-anchor witnesses of Section~\ref{sec:logic}.
Impose constancy on cell blocks by the same witnesses.
Hence whenever both trees are full through depth \(n\),
all corresponding cells through depth \(n\) match.

For each bit of arity \(k-1\) use \(k-2\) fresh copy
classes in the first core and the main class in the paired
group on \(B\). To evaluate the bit on \(k-1\) cells of the
first tree, use representatives of the first \(k-2\) cells
in the copies and a representative on \(B\) matched to
the last cell. Require the answer to be constant on all
such choices for fixed cells. To express this, include
the representatives, the common-anchor witnesses for the
cell incidences and the two match readings in the
antecedent. Use the same convention for each occurrence
in a discrete prohibition, including those with required
value zero.

Thus each new bit is read on a root with \(k-2\) distinct
special labels on \(A\) and one specified label on \(B\).
The \(k-2\) labels are a private set for this reading and
are never a designated root of the \(A\)-shadow. In the
case of the match bit require independence of all padding
as before. No numerical inequality reads the new bits.
Extra matches can only add tests, and matching exactly
equal words is available for the lower bound.

In the \emph{strong} version a new bit of value \(e\)
allows as neighbors of its root only the block labels
on \(A\) and the core labels in \(D^e\cup S\) there.
This condition is on the actual \(k\)-edge, since the
last argument is the other-side vertex. Below we will
also use a weaker version. Only the strong version
will have restrictions on the two internal \(k\)-graphs.

\begin{lemma}\label{lem:twotrees}
Let \(\varepsilon_A,\varepsilon_B\) be the numerical
errors in one pair of groups after recovering the
original tests. If the errors are sufficiently small,
each root output on \(A\) satisfies
\[
             u_A\ge\beta_A-C(\varepsilon_A+\varepsilon_B)
\]
for a constant independent of both programs and window
denominators. Both systems attain their prescribed data
to vanishing error simultaneously.
\end{lemma}
\begin{proof}
Apply the cell estimates on both sides with common error
\(\varepsilon_A+\varepsilon_B\). To the full depth in
\eqref{eq:wt} every bit of arity \(k-1\) has a representative for
every reading, including decorated words and all earlier
depths. The verification of \eqref{eq:prefix} on \(A\)
is therefore unchanged. The register proof of
Proposition~\ref{prop:system} gives the assertion.
For attainment use the same slowly increasing truncation
depth for both trees and match words identically. A bit
on \(k-2\) copies and the other-side cell is assigned its
value on the \(k-1\) words in the first system.
Irrelevant readings may be filled arbitrarily.
\end{proof}

\subsection{The lower bound and the internal graphs}

Use proportions \(g/X_A,g/X_B\) for the sides. In a
side of target \(X=\Psi^j(\xi)\) take \(j\) blocks
of proportion \(1-X\) each, relative to that side,
and a core of proportion
\[
               T_0=1-j(1-X)=\frac{1-X}{1-\xi}.
\]
These are the proportions from \(j\) successive joins.
Round all sizes within bounded error. Use the attaining
laws in the cores and Lemma~\ref{lem:twotrees}. Include
the crossing edges as in Section~\ref{sec:transfer},
subject also to the strong list condition.

For clarity, fix a vertex of \(B\). In the \(A\)-core
any set of \(k-2\) vertices reading a new bit with this
vertex has every completion in \(D^e\). Any other
\((k-2)\)-set in such a completion contains the ordinary
index and is neither pure nor designated. Conversely
the extra lists accept all of \(S\), so none of the
required completions at the original test, symbol or
pure roots is lost. Indeed a competing new list on a
different root sees a special completing index, and a pure
root cannot coexist with the \(k-2\) distinct special
indices unless \(k=4\), when the repeated index is
itself special. Any root in the core subject to neither
kind of restriction can use every ordinary label absent
from it. Thus for every fixed vertex of \(B\) the
resulting \((k-1)\)-graph on \(A\) has relative
codegree at least \(X_A-o(1)\), by the core bound and
the joins. For a fixed set of \(k-3\) vertices of \(A\),
the triples on \(B\) are the unmodified ones at rate
\(X_B-o(1)\), and their union over all such choices
avoids \(\F_B\).

In either core of shadow order \(r\), every \(r\)-set
which might fail to extend with some prescribed opposite
vertices has \(r-1\) indices equal or \(r-1\) special.
The partition in the proof of Lemma~\ref{lem:dense}
puts those \(r-1\) vertices together. For \(k=4\)
apply Lemma~\ref{lem:tournament} on each core, and on
adjoining each block use the internal construction of
Proposition~\ref{prop:complete}. Its proof needs a fixed
positive surplus only on the indicated triples and
supplies it again for these and the triples of the new
block. For \(k\ge5\) take the multiplicity types in
the proof of Proposition~\ref{prop:many} on \(A\) and
the edgeless graph on \(B\). That proof needs only the
partition just described. Consequently the internal
graphs are in monotone classes excluding products at a
common fixed \(s\in(0,g)\).

Let \(\C\) require these classes and the strong rules.
All the data restrict to subgraphs. A root with one
vertex of \(B\) uses neighbors on \(A\), and one with
two uses neighbors on \(B\). A root in \(A\) either
sees all of \(B\) or has relative degree at least
\(X_A-o(1)\) internally. The same argument applies to
a root in \(B\) when \(k=4\). For \(k\ge5\) a root with
exactly three vertices in \(B\) meets \(A\) and can
add any unused vertex of \(B\). A root with four or more
in \(B\) can add any unused vertex of \(A\). This proves the lower
bound \(g-o(1)\) in \(\C\).

\subsection{The two error budgets}

We derive the upper bound even if the internal conditions
and all neighbor-list tests for the new bits are omitted,
provided their discrete rules still hold. Suppose a
sequence of such partitions has both sides of size at least \(k\) vertices each and limiting lower ratio \(g'>g\). We may
take a fixed \(g'>g\) below the ratios. For each side
of limiting proportion \(u_i\), the shadow has relative
codegree at least
\[
                    \rho_i=g'/u_i
\]
in the limit. Indeed fix an \((r_i-1)\)-set on the side and
\(k-r_i\) vertices opposite it. Every completion is on
the first set's side by the forbidden weight.
In particular both sides have linear order. Pass to
limits of all label proportions. The forbidden family
on \(B\) gives \(\rho_B\le X_B\). Hence
\begin{equation}\label{eq:rates4}
 \Delta=\rho_A-X_A>0,\qquad
 0\le X_B-\rho_B\le K\Delta .
\end{equation}
This follows by subtracting the two reciprocal sums,
using \(1/\rho_A+1/\rho_B=1/g'<1/g\).

On either side omit subscripts and write \(T\) for the
relative size of the core. Each block has mass at most
\(1-\rho\) by its internal roots, including trivially
a block of zero mass. Write
\[
 T_{\min}=1-j(1-\rho),\qquad
 d=1-\frac{1-\rho}{T},\qquad
 d_{\min}=1-\frac{1-\rho}{T_{\min}} .
\]
The last two expressions are used when \(T_{\min}>0\).
Then \(T\ge T_{\min}\), and the core shadow has relative
rate at least \(d\ge d_{\min}\). At \(\rho=X\) we have
\(d_{\min}=\xi\), with derivative \(1/T_{\min}^2\ge1\).
For side \(A\), therefore, \(d_A\ge\xi_A+\Delta\).
The pure rule and \eqref{eq:inverse} give
\(d_A\le b_A/q_A\), so \(\Delta=O(q_A^{-2})\).

All data on side \(B\) are fixed. By \eqref{eq:rates4}
we may thus assume \(T_{\min,B}>0\) and \(d_{\min,B}\)
arbitrarily close to \(\xi_B\). In particular it lies
strictly above \(a_{0,B}/h_B\) and satisfies
\[
 b_B-q_B d_{\min,B}<h_B d_{\min,B}-a_{0,B}.
\]
The cycle and inverse arguments apply to \(B\) as well,
using \(d_{\min,B}\) as the lower endpoint if necessary.
On both sides use \(d_i\) as the window threshold and set
\[
 t_i=b_i-q_i d_i,\quad M_i=h_i d_i-a_{0,i},\quad
 z_i=f_{w_i}/M_i,\quad R_i=t_i/M_i-z_i\ge0 .
\]
On \(A\), subtraction at \(\xi_A\) gives
\begin{equation}\label{eq:amplify}
 \beta_A-t_A/M_A
    =\frac{(q_A+\beta_A h_A)(d_A-\xi_A)}{M_A}
    \ge q_A^2\Delta ,
\end{equation}
since \(M_A\le1/q_A\). On \(B\), by bounded derivative
on a fixed neighborhood and monotonicity in \(d_B\),
\begin{equation}\label{eq:loss}
             t_B/M_B-\beta_B\le K_B\Delta
\end{equation}
with \(K_B\) independent of \(q_A\).

Define \(e_{i,l}\) for group \(l\) of side \(i\) as in
Lemma~\ref{lem:exact}, so \(\sum_l e_{i,l}\le2R_i\).
That proof on \(B\) and Lemma~\ref{lem:twotrees} on
\(A\) give, after taking limits,
\[
 z_B\ge\beta_B-C e_{B,l},\qquad
 z_A\ge\beta_A-C(e_{A,l}+e_{B,l}).
\]
Indeed each numerical test has error bounded by its
own side's constant times the corresponding group error,
up to \(o(1)\). The output test bounds each root as
before. For large errors increase \(C\) using
\(0<\beta_i<1\). The constant depends only on the two
fixed systems of numerical tests and their stability
constants. In particular choose \(N>4C\) before the
window denominators. Averaging over the paired groups
and using \eqref{eq:loss} gives
\[
 R_B\le K_B\Delta+(2C/N)R_B\le K_B\Delta+R_B/2,
 \qquad
 \beta_A-t_A/M_A\le(2C/N)(R_A+R_B)-R_A
                              \le K_B\Delta .
\]
This contradicts \eqref{eq:amplify} once \(q_A^2>K_B\).
The dependence of \(K_B\) on the first denominator
causes no loss because the second was free.

\subsection{A weaker test with a bounded witness}

Call the rules excluding a shadow edge in one block and
requiring the pure windows within the core the
\emph{basic rules} of the shadow. With vertex labels
given, call a neighbor \(v\) on \(A\) forced if every
alternative to its label is rejected by a shadow edge
containing \(v\), using the labels of its other
vertices and only the basic rules. This has a bounded
witness, with one \(k\)-edge per rejected label.

For a fixed coarse coloring define a weak labeling by
dropping the two internal conditions and applying the
additional list restriction at a root reading a new bit
only to its forced neighbors. Keep the entire discrete
rule system for the bits and all the other shadow
restrictions, including \(\F_B\). This is a hereditary
rule. A witness to being forced in a subgraph remains
one in the larger graph with the same labels. Both the
weakened condition and the other violations have bounded
witnesses once all labels and bits are given.

\begin{lemma}\label{lem:weak}
For each \(\varepsilon>0\) and each sufficiently large
host of ratio at least \(g+\varepsilon\), any coarse
coloring with at least \(k\) vertices on each side has
a restriction admitting no weak labeling, on at most
\(L_1\) vertices. Here \(L_1\) is independent of
\(\varepsilon\), and the host order threshold may
depend on \(\varepsilon\).
\end{lemma}
\begin{proof}
An edge of weight two or a forbidden copy in the
\(B\)-shadow already gives the required restriction,
retaining one witnessing \(k\)-edge per shadow edge.
Otherwise the two shadows have codegrees at least \(gn\)
in an \(n\)-vertex host. In this proof use the baseline
rates \(\rho_i=gn/|i|\), \(i=A,B\), so that
\(1/\rho_A+1/\rho_B=1/g\). If the conclusion fails, for each
integer \(l\) some \(\varepsilon_l>0\) admits arbitrarily
large counterexamples with no witness of size at most
\(l\). Choose one of order at least \(l\), large enough
that the upper bound at \(\varepsilon_l\) excludes a weak
labeling of the whole coloring. All estimates concerning small
witnesses use only the baseline rates.

Pass to limiting proportions. We have \(\rho_B\le X_B\)
in the limit and hence \(\rho_A\ge X_A\). On a side
with \(\rho\ge X\), any limiting law satisfying the basic
rules at relative rate at least \(\rho\) has
\[
 d\ge d_{\min}\ge\xi,\quad d\le b/q,\quad
            \rho\le X^+:=\Psi^j(b/q).
\]
The last bound follows since \(d_{\min}\) is the inverse
of \(\Psi^j\). Such a law on \(A\) exists under the
counterexample assumption. Indeed take samples in its
shadow of orders growing sufficiently slowly, with relative
rate at least \(\rho_A-o(1)\), retaining one witness per
sampled shadow edge. They have weak labelings. Thus, in
the limit,
\[
 X_A\le\rho_A\le X_A^+,\qquad
 (1/g-1/X_A^+)^{-1}\le\rho_B\le X_B .
\]
The second interval shrinks to \(X_B\) as \(q_A\to\infty\).

We give the uniform margins needed for the bounded search.
In any limiting basic labeling at the rates just obtained,
write \(p_l\) for the mass of block \(l\),
\(\delta_l=1-\rho-p_l\), and \(v\) for the conditional
core law. On both sides \(T_{\min}\) is positive and
\[
 d\ge d_{\min}>a_0/h,\qquad
 t_{\min}:=b-qd_{\min}<h d_{\min}-a_0 .
\]
For \(B\) this follows by the strict inequalities at \(X_B\)
and the last interval bound, for \(A\) by monotonicity.
The core has full support by the cycle argument. Also
\(T\le(1-\rho)/(1-b/q)\), whence
\(\sum_l\delta_l=T-T_{\min}=O(q^{-2})\), since
\(t_{\min}<1/q\) and the core rates are bounded away
from one. In particular every block has positive mass.
The exact quantity controlling the number of unforced
vertices is
\begin{align}
 L &= Tt+\sum_l\delta_l
      = T_{\min}t_{\min}-(q-b-1)(T-T_{\min})
       \nonumber\\
   &< T_{\min}(h d_{\min}-a_0)\le TM .
                                                   \label{eq:pin4}
\end{align}

For each label on side \(i\) consider the list of outputs
under the basic rules for a root of \(r_i-1\) vertices
of this label. For a block the
list omits exactly that block. For a core label \(i\)
the list contains every block and the core window \(W_i\).
For two different core labels the intersection of their
lists has mass at most \(\rho-TM\), by the proof of
\eqref{eq:gap} at \(d\), since \(t<M\). For two different
blocks it has mass \(1-p_l-p_{l'}\). For one block and
one core label it has mass at most \(\rho+Tt-p_l\).
Both latter bounds are strictly below \(\rho-L\) for
large denominators, as each block has mass bounded below
and \(L\le 1/q\). For either old or new symbols the two
lists have intersection of mass at most
\[
               1-T+T v((D^0\cap D^1)\cup S)<\rho-L.
\]
Indeed the gap relative to \(d\) is bounded below
independently of the denominator along our choices, by
the arc estimate and the construction of the symbol
lists. For \(B\) this holds first at \(X_B\) for large
\(q_B\), and then throughout the required small interval
for large \(q_A\). For \(A\) we choose the lists after
fixing \(X_A\). In particular the \(L\) loss is absorbed
in every strict gap. From now on both denominators are
fixed. All inequalities required strictly hold with
uniform margins by compactness.

Choose a sufficiently large fixed sample on each side,
of relative shadow ratio at least \(\rho_i-\tau\) for
a small fixed \(\tau>0\), retaining a witnessing
\(k\)-edge for each sampled shadow edge. In every basic labeling of the
sample all labels occur at least \(r_i-1\) times on side \(i\). Otherwise taking
\(\tau\) to zero and orders to infinity gives a limiting
law contradicting the support just proved. The same
compactness argument applies to the full empirical laws
obeying all basic root bounds, with vanishing errors.
We describe the search for each labeling of the two
side samples, including only these samples as initially
pinned, irrespective of the additional witnesses.

Choose one monochromatic anchor root per label on each
side. List the possible labels of an exterior vertex on
that side from the anchors it completes in the shadow. An empty list
ends the search for this sample labeling. Pin each vertex
with a unique choice. For any complete choice from all
lists the empirical law satisfies the basic root bounds
at \(\rho_i\) by the anchors. Each vertex not pinned
misses at least one permitted incidence at the anchors
for its chosen label. Indeed the sets of anchors allowing
a given label are pairwise incomparable by inclusion.
A block label is allowed by every core anchor and misses
its own block anchor. A core label is allowed by all block
anchors and exactly \(b\) of the core anchors, in distinct
cyclic intervals for distinct labels. Counting missing
incidences gives at most
\[
              (L+o(1))|i|
\]
unpinned vertices on side \(i\). Each core anchor has
slack equal to the core proportion times its window slack,
and the block anchors have slacks \(\delta_l\), giving
exactly the sum in \eqref{eq:pin4}. Moreover any vertex
outside the samples pinned by the anchors is forced by
the basic rules.

On each \((r_i-1)\)-set of unpinned vertices of side \(i\),
at most one
monochromatic label is possible against all pinned
neighbors. Two choices would bound its rate by the
intersection mass plus \(L+o(1)\), strictly below
\(\rho_i\). For every rejection one pinned neighbor
and an edge witnessing the shadow incidence suffice. Use
these as auxiliary constraints. Two assignments to the
same subset respecting them differ at no more than
\(\sum_{i=A,B}(r_i-2)d_i'(d_i'-1)\) positions, where
\(d_i'=q_i+j_i\) is the alphabet size on that side.
Indeed on side \(i\) the same ordered change cannot
occur \(r_i-1\) times.

For fixed complete vertex labels any failure has a bounded
certificate. A basic violation has one edge. In its absence
the old bits are fixed by their shadow neighborhoods as
before. At a new root the full \(k\)-graph gives at least
\(gn\) actual neighbors on \(A\). All but at most
\((L+o(1))|A|\) are forced, counting the bounded sample
among the exceptions. The symbol intersection bound
therefore gives at most one possible value. A rejection
uses one neighbor, with its basic forcing witnesses.
All padding is present. This proves the certificate
claim for absent bits and for failed discrete rules as
well. The shadow membership of each required set is
witnessed separately and requires no information about
the fine labels of its opposite witnesses.

Apply the branching search of Lemma~\ref{lem:dense} with
the displayed disagreement bound in place of \(J_0\)
and the sum of the two alphabet sizes in place of \(q\)
as a bound on choices. Start from a consistent assignment
of the auxiliary constraints and branch on changing one
previously unchanged vertex in each failure certificate.
In case of inconsistency apply the minimal-set version
of that search to the auxiliary constraints. Record all
tested vertices and the pinned witnesses for the auxiliary
constraints on the recorded unpinned sets. Include the
edges witnessing all needed shadow incidences with the
anchors, also for every newly used pinned vertex. Their
opposite witnesses need only a coarse color, so no further
certification is needed. A weak labeling on the resulting
restriction would follow one branch to a contradiction.
The union over the finitely many sample labelings gives
a bounded witness, as asserted.
\end{proof}

\subsection{Passage from strong to weak labelings in a product}

\begin{proof}[Proof of Proposition~\ref{prop:four}]
Repeat the base and path construction from
Section~\ref{sec:transfer}, interchanging the two sides
there. Thus \(r=3,t=k-1\) in that notation, counting
side \(A\) as bit one and using the forbidden family
on \(B\) as the first shadow restriction. Use a rate
strictly between the internal exclusion rate \(s\) and
\(g\). Lemma~\ref{lem:coordinate} still applies to a
strong labeling of the product of bases. Its parity
contradiction uses only the first forbidden family.

Let \(L_1\) bound the witness size of Lemma~\ref{lem:weak},
increased to at least \(k\). In condition \((*)\) replace
the failure of admissible extension by the following
condition. The link paths from the partially colored
base either force conflicting colors, or force the coarse
colors of a set \(Z\) of size at most \(L_1\) admitting
no weak labeling with these colors. The link set itself
already has its colors from the base. This is a bounded
requirement with the same diameter and base order estimates
as in Lemma~\ref{lem:bounded}, using \(L_1\) for the
number of vertices to connect. Indeed, if no component
has conflicting prescribed colors, the paths determine
a coloring of the whole host. Lemma~\ref{lem:weak}
supplies \(Z\). Thus there is again a fixed finite list
of factors, containing a factor in every sufficiently
large host above the threshold by any fixed excess.

Suppose their product has a strong labeling. The active
coordinate and path argument of Lemma~\ref{lem:lift}
forces the stated coarse colors for every transverse
tuple in the trimmed bases. A conflict is impossible.
In the other case we will obtain a weak labeling of \(Z\).
Take the base order large enough that the remaining
transverse orders and all their codegrees exceed \(2L_1+k\).
Choose one transverse tuple for each vertex of \(Z\),
mutually compatible, and take the fine labels, flags and
all bit readings on the indicated representatives.
For a single factor we can simply restrict its data.

Every shadow edge in \(Z\) lifts with any prescribed
compatible representatives of its vertices. In each
trimmed factor fill arbitrary distinct positions up to
\(k-1\) and use the codegree for the last one. The opposite
vertices have the prescribed coarse color regardless
of these choices. Thus all shadow rules descend, including
the forbidden family on \(B\), and discrete prohibitions
hold on the chosen representatives.

Consider an actual edge of \(Z\) at a new bit root
with a forced neighbor \(z\) on \(A\).
Complete the \(k-1\) chosen representatives of the root
to this edge, taking a new transverse tuple for \(z\)
avoiding the entries chosen for all vertices of \(Z\).
For each rejected alternative label at \(z\), lift the
corresponding basic shadow edge with this new tuple
and the original representatives of the other shadow
vertices. Such a lift is available separately for each
alternative. Therefore the label of the new representative
of \(z\) must be the original one. The bit at the root
has not moved. Its strong list condition in the product
now proves the weak list condition in \(Z\). This supplies
the forbidden weak labeling, a contradiction.

Thus the product is outside \(\C\). The lower construction
is product-free by heredity. The positive-proportion sampling
and blowup argument in the proof of
Theorem~\ref{thm:transfer} gives the matching upper
bound. Hence this single product has density \(g\).
\end{proof}

\section{Finite obstructions and products}\label{sec:single}

For a single forbidden triple system we use a more restrictive
class than that of Lemma~\ref{lem:dense}. This allows us
to determine the labels against a sample without branching.
We will then have to determine them once more in a product,
where a fixed row can carry many different labels.

\subsection{Determination of the labels against a sample}
Use an alphabet of \(d\) vertex labels and a symmetric rule
on \(k\)-tuples of labels, with repetitions permitted.
For a list \(I\) of \(k-2\) labels let \(M[I,a]\) be the
allowed output labels on a root colored \(I,a\). The class
\(\A\) requires this edge rule and may forbid finitely many
labeled subgraphs. A graph belongs to a class of labelings
when it admits such a labeling. Its law \(u\) is the vector
of proportions in a given labeling.

\begin{lemma}\label{lem:obstruction}
Fix \(0<g<1\). Suppose that every limiting law \(u\)
in \(\A\) at codegree ratio at least \(g-o(1)\)
along orders tending to infinity has full support and,
for each pair \(a\ne b\), admits a list \(I\) with
\begin{equation}\label{eq:separate}
                      u(M[I,a]\cap M[I,b])<g .
\end{equation}
In a subclass \(\C\) allow also bits on specified types
of tuples with distinct labels, including singletons.
Each bit is read on a root obtained by fixed private
padding, possibly empty. For each value \(c\) of that bit
all such roots must have neighbors in a list \(L_c\) of
labels for the type, with \(u(L_0\cap L_1)<g\) in every
limit above. Further rules on the labels, edges and bits
are allowed if violations have bounded witnesses with the
labels and bits given. All rules are preserved by restriction.

There is a \(B_0\) such that every sufficiently large graph
of codegree ratio at least \(g\) outside \(\C\) has a
subgraph of order at most \(B_0\) outside \(\C\).
\end{lemma}
\begin{proof}
By compactness, for small enough \(\tau>0\) and all large
orders a labeling in \(\A\) at ratio at least \(g-4\tau\)
has at least \(2k\) vertices of each label, and the stated
intersections have mass at most \(g-5\tau\), choosing \(I\)
as needed. Otherwise a sequence with \(\tau\downarrow0\)
would give a contrary limit.

In the given \(n\)-vertex graph choose a sample \(W\) of
large fixed size \(m\) with ratio at least \(g-\tau\),
such that all but at most \(\tau n\) exterior vertices
\(v\) satisfy
\[
 |N(v,R)\cap W|\ge(g-2\tau)m
       \qquad\text{for all }R\in\binom W{k-2}.
\]
Both estimates follow by conditioning on the indicated
sample positions and applying a hypergeometric lower tail
bound. For each \(v\), conditional also on its exclusion,
the failure probability is at most
\(m^{k-2}\exp(-\Omega_{\tau,k}(m))\). Apply Markov's
inequality to the number of failures.

Fix a labeling of \(W\) in \(\A\). A good exterior vertex
has at most one label consistent with its incident edges
to \(W\). Indeed realize \(I\) on \(R\) to distinguish
two candidates by \eqref{eq:separate}. If none is possible
retain that vertex. Otherwise \(W\) and the good vertices
give a forced set \(U\) of size at least \((1-\tau)n\).
Any violation of \(\A\) there has bounded size and its
labels are forced by retaining \(W\). In the absence of
such a violation the gap bounds apply on \(U\), since its
codegree ratio is at least \(g-\tau\). For each remaining
vertex the same argument against \(U\) gives at most one
label. Retain one edge to \(U\) for each rejection needed.
This certifies any requested label or the impossibility of
labeling one vertex, using at most \((k-1)d\) extra
vertices besides that vertex and \(W\).

If the forced labels are in \(\A\), use padding from \(W\)
to read any required bit. Two values are impossible by
the intersection bound on the whole graph. Each rejection
uses one neighbor with its label certificate. Thus a bit
with no value or a violation of any further rule has a
bounded witness. For a failed rule on \(a_0\) vertices
using \(a_1\) readings allow \(a_0+(k+1)a_1\) vertices
before the label certificates. Let \(B_1\) bound this
quantity, \(k+1\), and all vertex-rule witness sizes.
Taking the union over all sample labelings gives, for example,
\[
                  B_0=m+d^m(1+(k-1)d)B_1 .\qedhere
\]
\end{proof}

\subsection{Construction of the forbidden graph}\label{sec:obstruction}

We will use ordinary factors in all uniformities. In
uniformity three an extra factor enforces the following
mapping property.

We recall the additional requirement used in~\cite[Section 12]{High}.
A phased triple system has vertex labels in \(\mathbb Z/3\mathbb Z\)
summing to 1 on every edge. An aligned product is the induced
subgraph of a product of one or more such systems on the tuples
of common phase. Compatible pairs still have the whole product
of their projected neighborhoods, since the output phase is
prescribed.

For \(g<1/3\), say that \(g\) is realized with alignment if for
every \(1/5<\theta<1/3\) there is a single \(P\) of density
\(g\) having a homomorphism to every aligned product of sufficiently
large phased factors at ratio at least \(\theta\), uniformly
in their number. We will also require arbitrarily large graphs
at ratio \(g-o(1)\) admitting no homomorphism from \(P\).
For an ordinary realization we use just this last requirement
and \(\gamma(P)=g\).

Here is how we choose the factors. Suppose \(\C\) is closed
under pullback by homomorphisms, has examples at ratio \(g-o(1)\)
of unbounded orders, and has no examples of arbitrarily large
orders at any fixed ratio above \(g\). Suppose also that
Lemma~\ref{lem:obstruction} applies. Fix any small \(\eta>0\).
Use as ordinary factors all types of order \(m\) at ratio
at least \(g-\eta\) containing a subgraph of order at most
\(B_0\) outside \(\C\). Here and below the orders \(m\) can
be taken arbitrarily large after \(\eta,B_0\) are fixed.
For alignment choose \(1/5<\theta_0<\theta\) and include
one further factor \(A_0\), the aligned product of all phased
types of a fixed sufficiently large order \(m_0\) at ratio
at least \(\theta_0\). Sampling a phased set of order \(m_0\)
in each factor shows that \(A_0\) maps to every aligned
product in the requirement. We may use a projection repeatedly.

If the resulting product \(P\) is outside \(\C\), it has
the desired properties. For the upper bound, fix \(\eps>0\)
and first sample a large constant number \(N(\eps)\) of vertices
at ratio at least \(g+\eps/2\) in a host at ratio at least
\(g+\eps\). A positive fraction of the samples work. Each contains
a bounded obstruction by the lemma. Sample down to \(m\) vertices
keeping its vertices to obtain an ordinary factor. This last
sampling uses slack \(\eta\), independently of \(\eps\), and
\(N(\eps)\) may be taken as large as needed. Some ordinary type
therefore occurs with positive density by counting extensions
to \(N(\eps)\) vertices. The complete partite subgraph theorem
of Erdős~\cite{Erdos} gives a blow-up of that type containing
\(P\), as in~\cite[Lemma 2.1]{High}. The lower bound follows
by pullback. For the empty list of transverse factors in product
arguments we use one empty tuple compatible with itself and
allow the repeated list of empty tuples.

In the sampling statements here and below we may retain
a prescribed bounded set of vertices, including all those
of an obstruction. Conditional on the retained set and
the positions of a root, the unexposed positions are a
uniform sample from the remaining vertices. The fixed
positions cost at most their number divided by the sample
size in the expected ratio, up to a vanishing error in
the host order. A hypergeometric tail bound and a union
bound over the roots give the stated assertion.

\subsection{Column types and recovery of the data}
\label{sec:columns}

Suppose that one ordinary coordinate has been restricted to
a row graph \(H\) of fixed large order \(n\) at ratio \(g-\delta\),
retaining its obstruction. Use all other coordinates
as transverse coordinates, possibly with the phase condition
just given. We may already have deleted boundedly many
entries in each of them. A transverse tuple gives a column
of \(n\) vertex labels on \(H\). We retain column types
without recording any bits. For a fixed \(K\ge k\) large
enough for all the bounded witnesses, whenever a present
column type can be eliminated by deleting at most \(K\)
entries from each transverse coordinate, do so, treating
all underlying phased coordinates separately. This costs
at most \(Kd^n\) entries per coordinate. Factor orders are
chosen large after \(n\), so that every relevant coordinate
neighborhood and every phase class is larger than the cost
of all deletions. Each phase occurs in a sufficiently large
phased factor and has at least the minimum codegree many
entries. Indeed one repeated phase forces its successor,
and we can repeat the argument twice more.

Every surviving type has a representative avoiding any
\(K\) prescribed entries in each coordinate. In particular
a list of at most \(K\) surviving types with repetitions
can be represented compatibly. Every compatible list of
\(k-1\) representatives, even with an original tuple in it,
has a surviving completion, by the product of the coordinate
neighborhoods. Write \([p_1,\ldots,p_k]\) for types of
columns on a transverse edge. They satisfy the vertex
lists in \emph{every} placement on every edge of \(H\).
We may choose any \(k-1\) surviving types, including repeats,
and find such a last type, or take one original tuple and
choose the other \(k-2\) representatives compatibly.
The empty transverse product uses one empty tuple with
every repeated list allowed.

Here is the last step of the argument whenever the surviving
columns have a common label on each row and the law of
these labels has full support with the strict symbol gaps
at the row ratio. Assume also that there are at least \(k\)
rows of each label. At a row tuple reading a bit choose
any compatible surviving representatives and extend them
on rows of the required padding labels. Every row neighbor
lifts to an edge by transverse completion. Two choices of
the bit would put the whole row neighborhood in the
intersection of its two lists. Thus the bit is independent
of representatives. For a vertex flag the same proof fixes
it on every representative by completing the private padding.
This includes a flag recorded by agreement on a private
class, since the same private row may be used throughout.
Edge conditions now descend by lifting the edge. A failed
discrete rule would lift by choosing compatible surviving
representatives of its distinct rows, using the same
representative for repeated variables. These rules on our
data use no simultaneous demands on edges beyond the one
edge being tested. A restriction on a union of links,
when used, will be checked separately. This recovers a
labeling in \(\C\) on \(H\), contrary to the retained
obstruction.

\section{Regular boundary values and direct integral tests}\label{sec:boundary}

The characterization makes a separate realization
construction unnecessary for many classes of constants.
There is also a direct way of prescribing solutions of
differential equations by degrees of pairs. We give both
the complexity bound and the direct tests, since the latter
give control of the whole trajectory.

Consider a polynomial vector field \(F\) in \(d\) variables
and a polynomial map \(H\) in \(2d\) variables, both with
\(d\) components and rational coefficients. Write \(\Phi_t(z)\)
for the solution at time \(t\) of
\[
             Y'=F(Y),\qquad Y(0)=z .
\]
We use solutions on \([0,1]\) subject to the boundary condition
\begin{equation}\label{eq:boundary}
       B(z):=H(z,\Phi_1(z))=0,\qquad \det DB(z)\ne0 .
\end{equation}
The derivative includes the dependence of the terminal value
on the initial point. The flow is defined on this time interval
for all nearby initial points. Let \(\B\) consist of the real
coordinates of such \(z\), over all finite dimensions and
systems. Terminal coordinates are included by adjoining a
constant variable equal to the desired terminal coordinate.

\begin{proposition}\label{prop:time}
Each fixed member of \(\B\) is computable to \(m\)
binary places in deterministic time polynomial in \(m\).
In particular
\[
           \B\cap[0,1)\subseteq\Gamma_k\qquad(k\ge3)
\]
by Theorem~\ref{thm:main}.
\end{proposition}
\begin{proof}
Let \(z_*\) be the prescribed zero. Choose a rational matrix
\(A\) close enough to \(DB(z_*)^{-1}\) that
\(z\mapsto z-AB(z)\) has Lipschitz constant less than
\(1/2\) on a small closed ball about \(z_*\). Fix a
rational starting point well inside this ball. All
neighborhood and precision constants in this proof may
depend on the chosen regular solution.

We detail the cost of evaluating \(B\) near the zero.
Trajectories from a smaller closed ball stay in a fixed
compact set on \([0,1]\). On a neighborhood of this set
local complex solutions have a uniform positive radius
and bound, by Picard iteration on a slightly larger
complex ball for the polynomial field. Choose a fixed
rational step dividing one, shorter than half this radius.
Taylor expansion through order \(O(m+1)\) then suffices
per step. For a rational initial point with \(O(m+1)\)-bit
coordinates, these coefficients can be formed exactly
in polynomial time. Indeed if \(D\) clears the initial
denominators and the coefficients of \(F\), the derivative
of order \(j\) is obtained by applying the derivation
\(F\cdot\nabla\) to a coordinate \(j\) times. Its degree
is at most \(1+j\max(1,\deg F)\) and its coefficient
denominators divide \(D^j\). A Taylor coefficient therefore
has denominator dividing
\(j!\,D^{1+j(1+\max(1,\deg F))}\), and the analytic bound
controls its numerator. Polynomially many rational
operations suffice, by the power series recurrence in
fixed dimension and degree, reducing fractions after each
operation. Round to dyadic coordinates after each step.
The fixed number of steps and a uniform Lipschitz bound
for each flow map make \(m+O(1)\) places sufficient overall.

Iterate the contraction \(m+O(1)\) times with each error,
including rounding the iterates, at most \(2^{-m-C}\).
For fixed large \(C\) this stays in the chosen ball and
the accumulated error is bounded by \(2^{1-m-C}\).
Increasing the constant in the iteration count controls
the initial error. This proves the claim for a fixed
solution, without requiring an algorithm to select the
solution of an arbitrary boundary problem.
\end{proof}

For example, to prescribe \(1/\e\) one may take \(Y'=Y\)
with \(Y(1)=1\). To prescribe \(\pi/4\), use
\(T'=1,\ U'=-2TU^2,\ V'=U\), starting at \((0,1,0)\).
Then \(U(t)=1/(1+t^2)\) and \(V(1)=\pi/4\). The equations
\(U'=-U^2,\ V'=U\) with initial values \(1,0\) give \(\log 2\).

The set \(\B\) is a field, is closed under taking real roots
of nonzero polynomials over it, and contains the exponential of
each of its elements. Indeed take the direct product of the
systems defining the inputs. For an arithmetic operation adjoin
a constant variable and a polynomial equation for the result,
clearing a nonzero denominator for division. For a real algebraic
extension use a minimal polynomial, whose derivative at the
root is nonzero. For the exponential of an input \(a\) add
\(U'=aU,\ U(0)=1\), using a constant variable for \(a\).
In this last construction the variable can be tied to an old
initial value by a boundary equation. In all cases the new
equations give block triangular Jacobians with invertible
diagonal blocks. The same argument allows successive evaluations
of polynomial flows. For background on functions generated by
polynomial differential equations see~\cite{BGP}.

\begin{corollary}\label{cor:independent}
For each \(k\ge3\), the intersection of \(\Gam_k\) with
any nonempty open subinterval of \([0,1]\) has infinite
transcendence degree over \(\Q\).
\end{corollary}
\begin{proof}
Choose infinitely many \(\Q\)-linearly independent algebraic
numbers in \((0,1)\), possible since algebraic numbers have
unbounded degree. Their exponentials are algebraically
independent by the Lindemann--Weierstrass theorem~\cite{LW}.
Indeed distinct monomials have distinct algebraic exponents.
A common affine change with rational coefficients and nonzero
slope places them in the prescribed interval.
\end{proof}

\subsection{Integration in a three-graph}

The equation for \(1/\e\) can be written
\[
             p(t)=a+\int_0^t p(s)\,\dd s,\qquad p(1)=1 .
\]
To read an integral in the degree of a pair \((v,r)\), order
a class containing \(v\) against a second class of vertices
\(u\). Accept \(u\) if it precedes \(v\) and a bit on \((u,r)\)
is one. Averaging over \(r\) gives a sum of the frequencies
\(p(u)\) over an initial segment. A third class lets us force
the normalized ranks to agree. An additional class with
cumulative mass \(\int_0^t p(s)\,\dd s\) allows us to integrate
\(w\) against \(p\,\dd t\). This gives quadratic systems.

For instance, replace the equality for \(p\) by two tests.
One gains \(a\) and the segment sum and loses \(p(t)\)
from a base neighborhood. The other reverses all three
changes. A gain uses a class initially outside the neighborhood.
A loss uses a class initially inside it. Thus lower bounds
on codegrees can enforce both sides of the same equation.

There are two precision issues even in the example. A cyclic
construction at a rational approximation \(b/q\) requires us to
recover a remainder that can change by order one when the input
changes by \(q^{-2}\). Simply enforcing the equation above to
error \(\eps\) could cost \(q^2\eps\) in the remainder. We
subtract rational Taylor polynomials and solve for the scaled
error instead. The number of tests and the loss of precision
are then polynomial in \(\log q\). Secondly, the useful labels
in a cyclic construction can be very few for an exceptionally
well approximable input. A clique restriction in a separate
link adjusts the approximation without changing the prescribed
density.

\section{Linear tests on ordered classes}\label{sec:ordered}

We first describe an auxiliary problem without hypergraphs.
A finite linearly ordered set is partitioned into finitely many
nonempty classes. Give each class \(A\) its own
uniform probability measure \(\mu_A\). Each of its elements
\(v\) has finitely many real entries in \([0,1]\), called
registers, and may carry an active or inactive flag. For a
register \(p\) of \(A\) write
\[
      I_A(p,v)=\frac1{|A|}\sum_{\substack{u\in A\\u<v}}p(u),
   \qquad
      I_A(p)=\frac1{|A|}\sum_{u\in A}p(u).
\]
The constant register 1 is allowed. A test on class \(B\)
is a linear inequality at each \(v\in B\) with terms of the following two kinds.
\begin{enumerate}
\item local registers at \(v\) and constants,
\item at most one \(I_A(p,v)\) or \(I_A(p)\), with \(A\ne B\).
\end{enumerate}
All nonzero coefficients are \(1\) or \(-1\). Tests may
be conditional on the flag at \(v\). Write \(\eps\) for an
allowed additive error per inequality and \(h_0=\max_A |A|^{-1}\).
All systems are finite. A system attains an output \(b\) if,
for arbitrary class sizes with \(h_0\to0\), there are orders
and data satisfying the tests with \(\eps=o(1)\) and a specified
register uniformly \(b+o(1)\) on its class. Stability will
refer to \emph{all} choices of orders and data satisfying the
tests to the given error.

\subsection{Linear notation and scalar equations}

An equality means the two opposite tests. Several integrals in
one equation are read into separate local registers first.
Repeated occurrences can use copies made equal by local tests.
An active indicator is a register set to one or zero according
to the flag. A masked register agrees with a given register
at active elements and is zero elsewhere. Each of these
conventions costs boundedly many tests per occurrence and
\(O(\eps)\) in error per occurrence.

We use scalars, common to all elements, by taking two extra
classes with a copy of the scalar in each. Equate every entry
in either class to the average in the other. Elsewhere read
the first average. With that average as representative the
resulting pointwise errors are \(O(\eps)\). We can enforce
\(z=xy\) for scalars in \([0,1]\) by a fresh class whose
active fraction is \(x\), imposing \(z\) as the average
of the masked copy of \(y\). Both averages can be read on one
of the two extra classes. The error is \(O(\eps)\),
and rounding the active fraction suffices for attainment.
Bounded signed quantities use fixed rational affine changes
of scale.

In what follows write \(L=\log(2q)\). The notation \(L^{O(1)}\)
allows constants depending on the fixed differential equation
and the fixed solution. Linear expressions with \(L^{O(1)}\)
terms, rational coefficients of at most \(L^{O(1)}\) bits and
magnitude at most \(L^{O(1)}\) can be used at a cost of
\(L^{O(1)}\) tests and \(L^{O(1)}\eps\) error. Here all
inputs and outputs are bounded, with intermediate linear
sums allowed to have polynomial size in \(L\).
To verify this, first clear denominators and divide by a
common power of two to bring the largest absolute coefficient
into \([1/2,1)\). This scales back with loss at most twice
the largest original magnitude. For a coefficient of absolute
value \(a/2^m\) after this change, generate its product with
\(x\in[0,1]\) by the recursion
\[
   w_0=0,\qquad 2w_i=w_{i-1}+a_i x\quad(1\le i\le m),
\]
where \(a_i\) are the bits of \(a\) starting at the least
significant. The errors are halved at each subsequent step.
Sum the results with their signs in a single test. This also
handles rational constants. We use the convention for one
linear relation at a time. The propagation of errors through
the successive operations below will be estimated separately.

\subsection{A common time parameter}

Use three classes \(U_1,U_2,U_3\). At each element of each
of them impose equality of the preceding fractions of the
other two. Define \(t(v)=I_{U_1}(1,v)\) on the entire order.

\begin{lemma}\label{lem:clock}
At every cut of the order the three fractions differ pairwise
by at most \(2\eps\) if the comparisons hold to error \(\eps\).
A time register at every element can therefore read \(t(v)\)
to \(O(\eps)\). Every gap between consecutive observations on
any one of the three classes, including the end gaps, has
time length \(O(\eps+h_0)\).
\end{lemma}
\begin{proof}
If the largest fraction exceeds the middle one by more than
\(\eps\), neither of the two smaller ones can next increase,
even after further increases of the largest. This contradicts
the common terminal fraction 1. If the smallest trails the
middle one by more than \(\eps\), work backwards. Removing
a step of either larger class would violate the comparison
at that step, and removing steps of the smallest preserves
the strict gap. This contradicts the common starting fraction
zero. To read the time use another primary class at an element
of \(U_1\) and \(U_1\) elsewhere. The gap assertion follows
by comparing the fractions at the ends of the gap.
\end{proof}

We give two details concerning sums in this order. Let \(\mu\)
be the measure of the active elements of some class, using
their original weights. If at the cuts just before the
\(U_1\)-elements and at the end its cumulative mass differs
from an increasing \(K\)-Lipschitz function \(A(t)\) by at
most \(E\), the same holds at all cuts with error
\(E+Kh_0\), by monotonicity. If estimates are available at
another primary class instead, the additional error is
\(O(K(\eps+h_0))\). We always take \(A(0)=0\).

If the discrepancy is at most \(D\) up to a given cut of
time \(t\), then, for a continuous function \(f\) of bounded
variation on \([0,1]\),
\begin{equation}\label{eq:stieltjes}
 \left|\sum_{u\text{ before the cut}} f(t(u))\mu(u)
                    -\int_0^t f(s)\,\dd A(s)\right|
 \le (\|f\|_\infty+\operatorname{Var} f)D
               +\operatorname{Var}(f)Kh_0 .
\end{equation}
Indeed replace the measure of each step by the increment
of \(A\) across that step. Summation by parts gives the first
term. Replacing left endpoint values on the moving steps of
\(U_1\) by the integral gives the second. Zero time steps,
including arbitrarily many consecutive steps of one other
class, cause no problem.

\subsection{Powers of time}

For every \(m\ge1\) the functions \(1,t,\ldots,t^m\) can be
read at every element to error \(m^{O(1)}(\eps+h_0)\) by
\(m^{O(1)}\) tests. We give the construction since sequential
differentiation of \(t^m\) would introduce large coefficients.

For each \(2\le j\le m\) use a class \(V_j\) with all members
active. Write \(a=\lceil j/2\rceil,\ b=j-a\), and take
\(V_1=U_2\). At the elements \(v\) of \(U_1\) require
\begin{equation}\label{eq:powers}
 I_{V_j}(1,v)=\frac ja I_{V_a}(p_b,v),
\end{equation}
where \(p_b\) reads the power \(t^b\) on \(V_a\).
Use two copies of each \(V_j\) for \(j\ge2\), imposing
the same requirement on each. Read \(t^b\) by the preceding
fraction of a copy of \(V_b\) different from the receiving
class, or by the time register when \(b=1\).
The identity behind the test is
\[
                  t^j=\frac ja\int_0^t s^b\,\dd(s^a).
\]
The total mass of each class is already correct at the end.
If \(D_i\) denotes the largest discrepancy up to degree \(i\)
at any cut, \eqref{eq:stieltjes} gives for degree \(j\) an
error at most
\(6D_{\lceil j/2\rceil}+O(j(\eps+h_0))\), allowing a fixed
additional constant factor if necessary. Here \(j/a\le2\),
the variation of \(s^b\) is one and the error of the binary
coefficient calculation is \(O(\eps)\) for this bounded
number of terms. The balanced recursion gives the claimed
polynomial bound. For attainment order the classes by
quantiles of the indicated continuous cumulative distributions,
breaking ties arbitrarily. The discrepancy tends to zero for
each fixed system.

\subsection{Quadratic differential equations}

We will use a fixed number of intervals, each with its own
system of fixed dimension, of the form
\begin{equation}\label{eq:integrate}
 y_i(t)=a_i+\int_0^t
   \left(R_i(s)+\sum_j S_{ij}(s)y_j(s)
                +\sum_{j,k}c_{ijk}y_j(s)y_k(s)\right)\,\dd s .
\end{equation}
The functions \(R_i,S_{ij}\) are rational polynomials of
degrees \(L^{O(1)}\), and the sums of absolute coefficients
in each row, including the constants \(c_{ijk}\), are bounded
independently of \(q\). All coefficients have \(L^{O(1)}\)
bits. States are scaled into \([0,1]\), with initial and
terminal scalars.

\begin{lemma}\label{lem:flow}
Systems \eqref{eq:integrate} admit \(L^{O(1)}\) tests
with the following properties.
\begin{enumerate}
\item Every solution taking values in \([0,1]\) gives
attainment of its initial and terminal data.
\item Suppose the exact solution from the represented initial
scalars stays in a fixed bounded set. Then at every element
all represented states differ from this solution at \(t(v)\)
by \(L^{O(1)}(\eps+h_0)\), and the same estimate holds for
the terminal scalars.
\end{enumerate}
\end{lemma}
\begin{proof}
Use local registers for the states on every class.
For each \(j\) take two classes \(C_j\) with active flags.
At all \(U_2\)-elements impose, on each copy,
\[
        I_{C_j}(\ind_{\rm active},v)=I_{U_1}(y_j,v),
\]
and impose the corresponding equality of total averages
at an extra class. The right side reads the register on \(U_1\).
In \eqref{eq:integrate} read the integral of \(s^b\) using a
primary class different from the receiving class. Read the
integral of \(s^b y_j\) by the sum of \(p_b\) on the earlier
active elements of \(C_j\), and that of \(y_jy_k\) by the
analogous sum of \(y_k\). Always choose a copy different
from the receiving class. Impose the resulting equations
locally at every element, and equations for the terminal
scalars using total averages. Each integral is first read
separately, as above. The different systems may share
the same primary classes.

For attainment let the active measure of \(C_j\) have
distribution \(y_j(t)\,\dd t\), putting the unused mass
at the end with inactive flag. More explicitly, round the
active fraction to the nearest available value and place
active elements at quantiles of the normalized measure
when its total is positive. Interleave all the classes by
their times, assigning the exact functions at those times.
Additional classes without prescribed distribution may be
placed at the end. All required prefix sums converge uniformly
to their prescribed integrals by \eqref{eq:stieltjes} or
direct Riemann summation. The scalar and local conventions
can use the corresponding exact values, with errors tending
to zero.

For stability let \(y^*\) be the exact solution and \(E_v\)
the largest error of the state registers at \(v\).
The coefficients give a common bound on the variation and
the Lipschitz constants of \(y^*\). Write
\(\Delta=L^{O(1)}(\eps+h_0)\) for an error large enough
to cover the linear tests and powers. At any cut the prefix
of the active measure \(\nu_j\) of \(C_j\) differs from
\(\int_0^t y_j^*(s)\,\dd s\) by at most
\begin{equation}\label{eq:cut}
              O(\Delta)+\sum_{u\text{ before the cut}}
                                     E_u\mu_{U_1}(u).
\end{equation}
At \(U_2\) this follows by Riemann summation. Between two
observations the active prefix is monotone, the variation of
the target is \(O(\eps+h_0)\), and the additional mass of
\(U_1\) is \(O(\eps+h_0)\). This proves \eqref{eq:cut}
even when a perturbed exact solution has a negative coordinate.
Formula \eqref{eq:stieltjes} also holds for signed \(A\)
with the same proof and its Lipschitz bound.

Apply \eqref{eq:stieltjes} with \(f(s)=s^b\) or \(y_k^*(s)\).
The variations of the powers are at most one. Replacing
\(y_k^*\) by its registers incurs the additional sum of
\(E_u\) against \(\nu_j\). The bounded sums of coefficients
therefore give
\[
              E_v\le O(\Delta)+C\sum_{u<v} E_u\,\mu(u),
\]
where \(\mu\) is the sum of the three primary and all the
\(C_j\) probability measures. Its total mass and \(C\) are
bounded independently of \(q\). Iteration bounds \(E_v\)
by \(O(\Delta)\prod_u(1+C\mu(u))=O(\Delta)\).
The total averages give the same result at the terminal
point.
\end{proof}

\section{Scaling a regular boundary value problem}\label{sec:scale}

We now show that the precision of these tests suffices for
a fractional linear function of the prescribed value even
when its derivative grows as a power of \(q\).

\begin{proposition}\label{prop:scale}
Fix \(\alpha\in\B\). Let
\[
        b_q=\frac{A+B\alpha}{C+D\alpha}\in[0,1],
        \qquad |C+D\alpha|\ge q^{-K},
\]
where the four rational numbers have numerators and positive
denominators of magnitude at most \(q^K\), for fixed \(K\ge1\).
There is a system of \(L^{O(1)}\) tests attaining \(b_q\).
Every assignment satisfying the tests to error \(\eps\) has
output within \(L^{O(1)}(\eps+h_0)\) of \(b_q\), uniformly
on the output class.
\end{proposition}
\begin{proof}
Take a system \eqref{eq:boundary} and solution \(Y^*\)
with first initial coordinate \(\alpha\). We may assume
that \(F\) has degree at most two. Indeed adjoin the
monomials through degree \(\deg F\) if the degree is greater
than two. Differentiate them by the product rule and split
each resulting monomial of degree at most \(2\deg F-1\)
into at most two available factors. Impose the initial
monomial identities as extra boundary equations. Uniqueness
preserves them, and eliminating the new initial variables
from the derivative leaves precisely the original nonsingular
derivative.

Put \(T=q^M\) for a fixed integer \(M>2K+4\).
Subdivide \([0,1]\) into a fixed number of equal intervals
so small that the exact trajectory on each, in time
\(s\in[0,1]\), has Taylor series at zero of radius greater
than two. This is possible by local complex existence for a
polynomial vector field and compactness along the solution.
Write \(F_i\) for the vector field in rescaled time on
interval \(i\). For a power series let \(\|\cdot\|_1\)
denote the sum of the absolute coefficients, summed over
coordinates as necessary. Choose rational polynomials \(P_i\)
of degree \(O(L)\) and coefficient bit size \(O(L)\) with
\begin{equation}\label{eq:approx}
  \|Y_i^*-P_i\|_1+\|(Y_i^*)'-P_i'\|_1\le T^{-2}.
\end{equation}
Indeed truncate the exponentially decreasing series and
round the retained coefficients on a sufficiently fine
dyadic grid. The construction is existential. It uses only
finitely many rational coefficients.

Write \(Y_i=P_i+T^{-1}w_i\). The equation for \(w_i\) is
\begin{equation}\label{eq:rescaled}
 w_i'=T(F_i(P_i)-P_i')+DF_i(P_i)w_i
                       +T^{-1}F_i^{[2]}(w_i),
\end{equation}
where \(F_i^{[2]}\) is the homogeneous quadratic part.
For the example \(Y'=Y,\ Y(1)=1\), one uses a rational
polynomial \(P\) approximating \(\exp(s-1)\). The new equation
is \(w'=w+T(P-P')\) with \(w(1)=T(1-P(1))\). In particular
one never has to represent the large terms \(TP\) and
\(TP'\) separately. They cancel in the rational coefficients
before any test is imposed.

In general the first term in \eqref{eq:rescaled} has coefficient norm \(O(T^{-1})\) by
\eqref{eq:approx} and submultiplicativity of the norm.
The linear term has bounded coefficient norm. Impose
continuity between intervals and the boundary equations
after the same substitution, multiplying each equation by
\(T\). In these polynomial equations the constant terms
are \(O(T^{-1})\) by \eqref{eq:approx}, and all other
coefficients are bounded. The bit sizes are \(L^{O(1)}\).
Use \(w=2y-1\) coordinatewise. The exact solution lies in
the interior of this range for large \(q\), and the
rescaled equations have the form of Lemma~\ref{lem:flow}.
For all represented initial scalars in the prescribed box,
the exact solution on an individual interval stays bounded
uniformly in \(q\). Indeed in the original variables the
initial perturbation is \(O(T^{-1})\), so continuous
dependence with a bounded local Lipschitz constant gives
perturbation \(O(T^{-1})\) throughout that interval.

Use the scalar product tests of Section~\ref{sec:ordered}
for the finitely many monomials in the boundary equations.
After undoing the scaling, Lemma~\ref{lem:flow} gives errors
\(O(\Delta/T)\) in each of the endpoint matches and in the
boundary condition, where
\(\Delta=L^{O(1)}(\eps+h_0)\). Following the exact flow
from the first represented initial point \(z\) through the
fixed number of intervals thus gives \(B(z)=O(\Delta/T)\).
Since \(z\) lies within \(O(T^{-1})\) of \(z^*=Y^*(0)\),
the inverse function theorem gives
\[
                |z-z^*|=O(\Delta/T).
\]
In particular the first represented initial coordinate of
\(w\) is within \(O(\Delta)\) of its correct value.

Finally put \(p=P_{1,1}(0)\), the first coordinate at the
beginning of the first interval. For the output \(u\in[0,1]\)
impose the scalar equation
\begin{equation}\label{eq:quot}
 u\left(1+\frac{D w_{1,1}(0)}{T(C+Dp)}\right)
       =\frac{A+Bp}{C+Dp}+\frac{B w_{1,1}(0)}{T(C+Dp)} .
\end{equation}
Here \(|C+Dp|\ge q^{-K}/2\), the coefficient of \(u\)
is \(1+o(1)\) uniformly, and every displayed rational
coefficient is bounded. For the constant on the right
this follows from \(b_q\in[0,1]\) and
\(|p-\alpha|\le T^{-2}\). The bit sizes remain
\(L^{O(1)}\). The correct values satisfy this equation
exactly. The stability assertion follows by subtraction,
and the quantile constructions give attainment. If \(\Delta\)
exceeds a fixed positive constant, the output bound follows
by increasing its implicit constant.
\end{proof}

\subsection{Reading integrals at test pairs}\label{sec:integratepairs}

\begin{proposition}\label{prop:encode}
Suppose the window parameters of Section~\ref{sec:code}
satisfy \eqref{eq:large} and \(\beta=b_q\) as in
Proposition~\ref{prop:scale}. In uniformity three
the conclusion of Lemma~\ref{lem:exact} holds with the
following ordered tests in place of the computation.
The same lists, bounded witnesses and pullback rule apply.
\end{proposition}
\begin{proof}

For one copy of the tests assign a special label to each
ordered class. Use symbol pairs between different classes
to specify which of two vertices comes first. Forbid directed
triangles and directed four-cycles. These rules give a
linear order extending the comparisons. Indeed a shortest
directed cycle has no chord and, in a complete multipartite
graph, a chordless cycle has length at most four. We never
use the order within one class. To encode a flag at a vertex
\(v\) of class \(A\), take a fresh special label and impose
that the bits between \(v\) and that label all equal the
flag. We include the flag as vertex data. Its value is
forced by any one such bit when the label is present.

Read the local registers and signs as in
Section~\ref{sec:reading}. A test at \(v\) of class \(A\)
has its own fresh label \(R'\) and is read at \((v,r)\)
for each \(r\) in \(R'\).

For a term \(I_B(p,v)\), \(B\ne A\), designate \((B,R')\)
as a symbol pair. At each \(u\in B\) require the average
of the bits from \(u\) to \(R'\) to equal its register
\(p(u)\). This takes two extra local tests with fresh root
labels and no integral terms. In the original test add or
delete the completion \(u\in B\) exactly when \(u\) precedes
\(v\) and the bit on \((u,r)\) is one. For \(I_B(p)\) omit
the comparison. For the constant integrand one may simply
omit the bit test. Averaging over \(r\) now gives precisely
the requested sum with the auxiliary average in place of
\(p\). Only one such term per test is needed.

For compatibility, a root label is used as a register
label only for these auxiliary bits at a different class.
Only the two extra tests there read it as a local register,
each with its own fresh root label. Thus a completion
at the other ordered class in an integral test encounters
only comparison and auxiliary pairs, or unrestricted pairs.
A completion at \(R'\) in one of the extra tests encounters
the symbol pair and an unrestricted pair of root labels.
All remaining checks are exactly the endpoint, symbol and
private-label checks of Section~\ref{sec:reading}. The
linear order pulls back by ordering the preimages of a
vertex arbitrarily.

Use \(N\) disjoint copies of the tests, placing all the
special labels of each copy, including its private and root
labels, in one group of Lemma~\ref{lem:blocks}.
In each copy add just one output test with \(\chi=1\),
subtracting its output register. For all other tests use
\(\chi=0\). The integer \(N=L^{O(1)}\) is chosen below.
Use disjoint auxiliary endpoints for all copies.

In the lower construction take \(\rho=\xi,\ f_w=b-q\xi\),
with all other \(f\)'s zero, and round the label proportions.
All special labels have mass \(M\), and \(f_w=M\beta\).
Use the orders, registers and flags that attain the auxiliary
system. Give the local register pairs independent bits with
the required means, and similarly for the auxiliary pairs
reading integrals. Comparisons and flag bits are deterministic.
Take every allowed triple. Pure pairs see their whole window,
and symbol pairs see at least their set \(D^{c'}\).
At a test pair the expected degree divided by \(n\) is
the base mass plus \(M\) times the signed expression being
read, up to \(o(1)\). At an integral test, for each fixed \(r\)
the summands have the required means separately. At the
output the expected loss is \(M\beta+o(1)\).
For a fixed test root the random bits used at different
completing vertices are independent. Thus a tail bound with
error \(n^{3/4}\) and a union bound over all pairs suffice.
We take \(q\) fixed before \(n\) tends to infinity.

For the upper bound at \(\rho>\xi\) use the same limiting
law, \(z,e_j,M_j\) and notation as in Lemma~\ref{lem:exact}.
For a fixed vertex \(v\) average its test degrees over the
root label. Every changed term costs at most \(Me_j+o(1)\)
when its class mass is replaced by \(M_j\), and the positive
base error apart from \(\chi f_w\) is at most \(Me_j+o(1)\).
Divide by \(M_j\). The extra local tests make the auxiliary
bit frequencies equal to the prescribed registers to
\(O(e_j)+o(1)\), uniformly in the vertices. Averaging
therefore gives the integral terms to the same accuracy.
All the ordered tests hold to \(L^{O(1)}e_j+o(1)\).
Since \(h_0=o(1)\), Proposition~\ref{prop:scale} and the
output test imply \(z\ge\beta-K_qe_j\) in the limit with
\(K_q=L^{O(1)}\) depending only on one copy. Choose
\(N>2K_q\), still possible by Lemma~\ref{lem:blocks}.
The least \(e_j\) again gives \(t/M\ge\beta\), impossible.
\end{proof}

\section{The small triple densities}\label{sec:small3}

\begin{proposition}\label{prop:small}
Let \(0<g<1/5\) be irrational in \(\LLlt{2}\) and put
\[
      x=\frac{g}{1-2g},\qquad
      h_*=\left\lceil\frac1{3x}\right\rceil,\qquad
      \theta_*=\frac1{6+3h_*}.
\]
Then \(g\) has a realization with alignment. In fact the
construction works for every \(\theta_*<\theta<1/3\)
in place of \(1/5<\theta<1/3\). For the class without
a link restriction described below this threshold is sharp
in the sense of a supremum. For \(g\in\B\) the same upper
assertion holds with the integral tests in place of the
computation.
\end{proposition}

Use the three coarse labels \(0,1,Y\), subdividing \(Y\)
into \(Y_i\) for \(i\in\Zq\). The computational version
uses \(\xi=x<1/3\), \(r=3\) and the choices in
\eqref{eq:families}. The ordered version permits more
tests, but needs space for them in the cyclic construction.
We adjust its target using a positive integer \(J>1\).
In the computational case write \(J=\infty\), with
\(1/J=1/(J-1)=0\), and interpret \(J/(J-1)\) as one.
The proportions will be \(g,gJ/(J-1),g/\xi\), where
\begin{equation}\label{eq:shift}
 \xi=\frac{g}{1-(2+1/(J-1))g}
          =\frac1{1/x-1/(J-1)} .
\end{equation}

\begin{lemma}\label{lem:farey}
For the ordered version there are arbitrarily large \(q\)
and integers \(J\asymp q^2\) such that the window parameters
of Section~\ref{sec:code}, including \eqref{eq:large}, hold
for \eqref{eq:shift}, with \(1/5\le\beta\le2/5\) and
\(b/q\to x\). Proposition~\ref{prop:scale} applies to \(\beta\)
as a function of \(g\).
\end{lemma}
\begin{proof}
Take any large upper continued fraction convergent \(B/Q\)
of \(x\). Choose \(P,D\) with \(PQ-BD=1,\ 0<D<Q\), and set
\[
             b=3B+P,\qquad q=3Q+D,\qquad h=Q,\quad a=B .
\]
Then \(bh-aq=1\) and
\[
              \frac1{qQ}<\frac bq-x
                        <\frac1{qQ}+\frac1{Q^2}.
\]
Choose \(J-1\) by rounding the reciprocal of
\(
           1/x-1/(b/q-1/(4q^2)).
\)
The number being inverted is positive of order \(q^{-2}\).
Consequently \(b/q-\xi=1/(4q^2)+O_x(q^{-4})\).
For an explicit margin let \(z=b/q-1/(4q^2)\) and
\(d_0=1/x-1/z\). If \(Qx\ge100\), then \(x<z<2x\),
\(d_0\le4/(3(Qx)^2)\) and rounding changes \(d_0\) by
at most \(d_0^2\). It follows that
\[
     q^2|\xi-z|\le 2q^2 z^2 d_0^2\le 228/(Qx)^2<0.023 .
\]
Writing \(u=q^2(b/q-\xi)\) gives
\(\beta=u/(1-hu/q)\), which yields the asserted bounds
since \(q/4<h<q/3\).
After substituting \eqref{eq:shift}, \(\beta\) is a fractional
linear function of \(g\) with coefficients of polynomial
height and denominator bounded below in magnitude by a
constant times \(1/q\), before clearing denominators.
\end{proof}

\subsection{A union of links}

Let \(\mathcal R\) be the first \(\lfloor q/2\rfloor\)
consecutive indices starting at zero. On the vertices of
label 1 form a graph \(G\) with an edge \(uv\) if \(uvy\)
is an edge for some \(y\) of label \(Y_i\), \(i\in\mathcal R\).

For finite \(J\) forbid \(K_{J+1}\) in \(G\). This is a
bounded restriction
on labeled subgraphs. A separate vertex \(y\) may witness
each pair, and repeated witnesses are allowed.

Use the following class \(\C\) of labeled triple systems,
with the data of Lemma~\ref{lem:exact} or
Proposition~\ref{prop:encode} inside \(Y\).

As usual a graph belongs to \(\C\) if it admits the data.
\begin{enumerate}
\item Allow \(001\) and \(11Y\), subject to the clique
restriction just stated.
\item Allow \(0Y_iY_j\) only for distinct indices whose
pair is not designated.
\item For triples in \(Y\) use the pure, test and symbol
rules of Sections~\ref{sec:reading} and~\ref{sec:integratepairs}. A triple of three distinct
indices must contain a designated pair.
\end{enumerate}
No other triples are allowed. In particular the clique
restriction is preserved by homomorphic pullback, since
the vertices of a clique in \(G\) must have distinct images.

Write \(M[A,B]\) for the list of possible third labels
under the vertex rules, ignoring the clique restriction
and allowing the union of the alternatives for flags and
bits. We will use two properties of these lists.
\begin{align}
 M[Y_i,Y_i]&=\{Y_j:j\in W_i\},\label{eq:purelist}\\
 \{l:Y_l\in M[Y_i,Y_j]\}
          &\subset S\cup D_*\cup\{i,j\}\qquad(i\ne j).
                                                    \label{eq:sparse}
\end{align}
Every allowed triple in \(Y\) consists either of a repeated
index with its successor in the window, or of two indices
in \(S\) and a third in \(S\cup D_*\). Compare each index
to its next \(\lceil(x+7\lambda)q\rceil\) successors, directed
forwards. Indices in an allowed triple are pairwise equal or
comparable, and no directed triangle is possible. In particular
a set of pairwise comparable indices has a maximum.

\begin{lemma}\label{lem:threshold}
The exact asymptotic minimum codegree ratio of \(\C\) is \(g\).
There is a fixed \(B_0\) such that each sufficiently large
graph at ratio at least \(g\) outside \(\C\) has a subgraph
on at most \(B_0\) vertices outside \(\C\).
\end{lemma}
\begin{proof}
For the lower bound take proportions \(g,\ gJ/(J-1)\)
and the remainder \(r=g/\xi\) for \(0,1,Y\).

For finite \(J\), take in label 1 \(J\) equal parts. At \(Y_i\) for
\(i\in\mathcal R\) allow only pairs in different parts
of 1. Elsewhere allow all pairs of 1.

For \(J=\infty\) take all pairs everywhere in these
\(11Y\) triples. Inside \(Y\) apply Lemma~\ref{lem:exact} or
Proposition~\ref{prop:encode}, keeping triples of distinct
indices only if designated as required above. This deletion
costs no edge at a pure or designated pair.
The pairs \(00,01\) have all of \(1,0\), respectively.
A pair \(1Y_i\) sees at least a fraction \(1-1/J\) of 1.
A pair \(11\) sees at least the complementary half of \(Y\),
of mass tending to \((1-2g)/2>g\) as \(q\to\infty\).
A pair \(0Y_i\) sees all of \(Y\) except for mass
\(o_{q\to\infty}(1)\). The ordinary distinct pairs in \(Y\)
see 0, and the tested pairs have the requisite internal
degree. Here \(q\) is taken sufficiently large and then
fixed before rounding the class sizes.

For the upper bound first impose the vertex lists \(M\)
and the restriction on \(G\) only. Consider a limiting law
at ratio \(g'\ge g\), writing \(u_0,u_1,r\) for the coarse
masses. If \(u_0=0\), the positive \(Y\)-indices are
pairwise comparable. At least one exists by the rule on
\(11\) if needed. A pure pair at the maximal positive
index forces a larger one, a contradiction. Thus \(00,01\)
give \(u_1,u_0\ge g'\), and \(11\) gives \(r>0\).
Positive \(Y\)-indices have no gap longer than \(b\) steps
between consecutive ones by the pure rule. In particular
some \(i\in\mathcal R\) has positive mass. For finite \(J\), at any vertex
of this label the link on 1 has minimum degree at least
\((g'-o(1))n\), and lies in \(G\). Turán's graph theorem
gives
\begin{equation}\label{eq:clique}
              u_1\ge g'J/(J-1),\qquad
              r\le1-g'(2+1/(J-1)).
\end{equation}

For \(J=\infty\) these inequalities already follow from
\(01\) and \(00\). Within \(Y\) apply \eqref{eq:inverse}
at \(\rho=g'/r\ge\xi\). For \(\C\) the test pairs must
also obtain their entire degree there, so Lemma~\ref{lem:exact}
or Proposition~\ref{prop:encode} excludes \(g'>g\).

For the bounded witness use Lemma~\ref{lem:obstruction} with
the vertex class just analyzed. We verify the separation
conditions. All labels have positive mass. Two different
coarse labels are distinguished by pairing with 0, since
the three resulting lists are in disjoint coarse classes.
For \(Y_i,Y_j\) with \(i\ne j\) pair with \(Y_i\).
The common list lies within \(Y\) in
\(W_i\cap(S\cup D_*\cup\{i,j\})\), of relative mass
strictly less than \(\xi\) by the uniform arc bound.
Thus its total mass is less than \(g\), using
\(r\le g/\xi\). The same strict bound for the intersections
\(r\le g/\xi\). The symbol list gaps follow from the
same bound on \(r\) and the choice of \(D^0,D^1\). All
other violations, including a clique with its witnesses,
have bounded size in the given data.
\end{proof}

\section{Projection and the alignment threshold}\label{sec:projection}

\subsection{Ordinary and phased rows}
We prove Proposition~\ref{prop:small}. Fix
\(\theta_*<d<\theta_0<\theta<1/3\).
Use the product of Section~\ref{sec:obstruction} with
these phase parameters. Regard the aligned factor as a
product on the phase diagonal, retaining the individual
coordinates. Suppose the full product has a labeling in
\(\C\).

If a coarse label varies on changing one ordinary coordinate,
sample \(n\) rows in that factor, retaining the varying
entries and the obstruction, with ratio at least
\(d'=g-2\eta\). If a coarse label varies on changing
one phased coordinate within one phase, sample \(n\) rows
in that factor retaining the two entries at ratio at
least \(d\). In either case the row graph \(H\) has a
column with a coarse variation. In the phased case there
are three row classes \(H_i\), \(i\in\Z/3\Z\), given by
the phases. A transverse column of phase \(i\) is defined
only on \(H_i\). When no other phased factor remains,
use three copies of the ordinary transverse tuples, one
for each phase. In the ordinary case all rows belong to
one class.

Prune as in Section~\ref{sec:columns}, counting types
separately for the row classes and performing the deletions
globally. The bound is \(3K(q+2)^n\) per coordinate.
Choose \(K\) also larger than \(J+1\) when \(J\) is
finite. In each row class some columns survive. Any two
surviving types have a compatible realization and a
surviving completion. An original column may be paired
with a compatible representative of any surviving type.
For phased rows the completion of types on \(H_i,H_j\)
is on \(H_{1-i-j}\). The relation \([p,s,h]\) applies
to every eligible placement on a row edge, respecting
row classes. In particular any two rows of the same class
can be interchanged as inputs, and their neighbors lie in
the next class. For ordinary rows the next class means
the same class. Write \(D_H=\cdeg(H)\), taken larger
than \(q^2+2q+4\).

Choose \(q\) large, fix the system, choose \(\eta\)
small, then take both possible row orders large. The
phased order \(m_0\) and ordinary order \(m\) can now
both be chosen large enough for the two sampling steps
and both deletion bounds. These choices are uniform in
the number of factors. Only the underlying factors of
the aligned product need large relative codegree.

\subsection{Agreement in the three coarse labels}
Call an index frequent in a column if it occurs at least
twice. Count \(Y\) as frequent when some fine index
is frequent. Some surviving column has frequent 0. Otherwise
all frequent \(Y\)-indices across all classes are pairwise
equal or comparable. Indeed, use two distinct input rows
of those indices. Incomparable inputs force all \(D_H\)
or more neighbors to have label 0 in the completing column.
There is a frequent index, using \(11\) to obtain one
if necessary. Since there is no directed triangle, the
frequent indices have a maximum. Two copies of it force
a larger frequent index in a completing column by
\eqref{eq:purelist}, a contradiction. This proof works
within any nonempty collection closed under completions.

Pair a surviving column with frequent 0 with the original
varying column. At the coarse level 0 interchanges \(0,1\)
and fixes \(Y\) on completion. Thus two different inputs
from the varying column force two frequent output colors.
A column with frequent \(0,1\) forces all three colors
in a self-completion by \(00,01,11\). Frequent \(0,Y\)
force \(1,Y\). If no column has all three, those with
frequent \(1,Y\) form a nonempty collection closed under
completions by \(11,1Y\), with no frequent 0. This
contradicts the maximum argument. From a column with all
three, self-completions propagate the same property to each
row class, with at least \(D_H\) entries of each coarse
color in a column of that class.

Fix such a column \(p\) in a class and write \(Y=2\)
modulo three. For any other surviving column \(s\) of
that class, let \((a,b),(c,e)\) occur on distinct rows
in \((p,s)\). The coarse completion lists at \((a,e)\)
and \((b,c)\) intersect by interchanging the inputs.
The list at \((u,v)\) is \(\{1-u-v\}\) enlarged by
\(2\) at \(u=v=2\). For each input color \(a\) choose
one image \(b_a\) occurring in \(s\) across from \(a\).
Comparing \(0,1\) gives \(b_1=b_0+1\). Comparing \(0,2\)
gives \(b_2=b_0+2\) unless \(b_0=2\), and in that
exception comparing \(1,2\) gives the same conclusion.
Thus every choice yields a translation. Distinct
translations have no common entry, so this determines
the whole column.

If \(s=p+v\) with \(v\ne0\) on coarse labels, take
\([p,s,h]\) and \([p,p,h']\) with surviving completions.
In the next class \(h'=h+w\) for a constant \(w\).
On any row edge \(u,u',z\) in that order of classes at
least one placement of \(p,s\) on \(u,u'\) avoids \(Y,Y\).
Hence
\[
                  p(u)+p(u')+h(z)=1-v\pmod 3 .
\]
The same sum with \(h'\) is constant and must equal 1
by taking two zeros. Two rows with a common fine index in
\(p\) would then require output 0 in \(h'\), contrary
to the pure rule. Thus all surviving columns of each class
agree on coarse labels. Each class contains at least \(D_H\)
rows of each coarse color.

\subsection{Repeated changes of fine indices}
Collapse \(S\) to a point \(*\), writing \(\bar i\)
for the image of \(i\). On the shortened circle of length
\(Q=q-|S|+1\) keep the comparison radius
\(D=\lceil(x+7\lambda)q\rceil\). Then \(3D<Q\),
and comparisons whose images are distinct retain their
direction. By the triple rules the only collapsed
all-\(Y\) edge types are
\[
                    A,A,B\ (A\prec B),\qquad *,*,* .
\]
In particular two distinct collapsed inputs on such an
edge have output the smaller of the two.

Suppose two rows of one class have the same change
\(Y_i\to Y_j\) between surviving columns \(p,s\),
with \(A=\bar i\ne\bar j=B\). Completing \(p,p\) shows
that all row neighbors have coarse label \(Y\). Completing
\(p,s\) gives comparability, so exchange \(p,s\) if
necessary to have \(A\prec B\). Take completions
\([p,s,h]\) and \([s,s,h']\). At every neighbor the
index in \(h\) collapses to \(A\), and the index in
\(h'\) lies in \(W_j\). More than \(q^2\) neighbors
give two rows with the same pair of indices \(i',j'\)
across \(h,h'\).

If \(\bar j'\ne B\), then \(B\prec\bar j'\), so
\(\bar j'\ne A\). Applying the same pure and mixed
argument to the new two rows shows that \(A,\bar j'\)
are comparable. There is no directed triangle, whence
\(A\prec\bar j'\). The forward distance from \(A\)
has increased strictly, since two steps total less than
\(Q\). If \(\bar j'=B\), then \(B=*\) and \(j'\)
is strictly later in the linear order of \(S\), since
\(b<q-|S|\). Thus we can repeat, keeping \(A\) fixed
and increasing the forward distance up to \(D\), with
stalls only at \(*\) and then strictly increasing the
fine position. This is impossible. Hence any two surviving
columns of one class disagree on at most \(q^2\) rows
after collapse.

\subsection{Recovery on ordinary rows}

Suppose first that the row coordinate is ordinary. Let
\(r'\) be the fraction of \(Y\)-rows. Then
\(d'\le r'\le1-2d'\). Let \(W_i^+\) be \(W_i\)
enlarged by \(|S|\) steps at both ends. Every surviving
column has
conditional law \(v\) on \(Y\) satisfying
\begin{equation}\label{eq:wide3}
             v(W_i^+)\ge\frac{d'-(q^2+q)/n}{r'}
                            \quad\text{for every }i .
\end{equation}
In detail, use the last index at or before \(i\) frequent
in some column. In a self-completion of that column at
most \(q\) of the neighbors of the frequent pair can have
skipped indices. Another column differs from the completion
on at most \(q^2\) collapsed entries, and enlarging both
ends by \(|S|\) accounts for all changes within \(S\).

For large \(q\), all laws with \(v(W_i^+)\ge x-1/q\)
for all \(i\) give \(\mathcal R\) mass greater than
\(1/3\), and give
\[
           W_i\cap(S\cup D_*\cup\{j,l\})
\]
mass below \(x\) by a fixed margin for every \(i,j,l\).
This follows by uniform convergence on arcs, since \(x\)
is irrational and the limiting intersection gap is strict.
The bound in \eqref{eq:wide3} exceeds \(x-1/q\) for
small \(\eta\) and large \(n\) at fixed \(q\). In particular
we have these gaps before using the link graph, even in
the ordered construction.

If two rows have the same change \(Y_i\to Y_j\), \(i\ne j\),
from \(p\) to \(s\), compare completions of \(p,p\)
and \(p,s\). All neighbors have color \(Y\), with indices
in \(W_i\) in the first completion, in
\(S\cup D_*\cup\{i,j\}\) in the second. The latter set
is a union of collapsed classes when \(S\) is one class.
Thus in the first column at least \(d'n-q^2\) rows
belong to the displayed intersection. This contradicts
the margin and \(r'\le1-2d'\). Every two surviving columns
therefore disagree on at most \(q^2\) rows even in their
fine indices.

For finite \(J\) the mass bound on \(r'\) still needs
the link correction. Fix \(p\) and choose rows \(u,v\)
of the same fine index \(i\in\mathcal R\), possible by
the half-circle bound. Every completion \([p,p,h]\)
has index \(i\) at both rows in \(h\). Indeed, a change
at \(u\) to \(j\) puts the neighbors of \(u,v\) in
\(W_i\) in \(h\) and in \(S\cup D_*\cup\{i,j\}\)
in \(p\), by permuting placements, again contradicting
the margin. In the row graph consider the link of \(u\)
on the rows of color 1. A clique of size \(J+1\) would
lift to a clique in the forbidden union of links. Choose
mutually compatible representatives of \(p\) for the
clique and complete them separately for each pair.
In every completion the row \(u\) still has index \(i\).
The link has minimum degree at least \(d'n\) because
\(1Y\) requires 1. Turán's bound therefore gives
\[
                 r'\le1-d'(2+1/(J-1)).
\]
This is already known when \(J=\infty\).

Fix \(q\), let \(\eta\downarrow0\) and \(n\to\infty\).
A completion of \(p,p\) agrees with \(p\) off at most
\(q^2\) rows, so there the labels of \(p\) obey the
vertex lists. The last bound gives the pure inequalities
at relative rate at least \(\xi\) in every limit.
Consequently there is full support and the strict
intersection and symbol gaps of Lemma~\ref{lem:threshold}.
If one row changes from \(Y_i\) to \(Y_j\ne Y_i\)
between \(p,s\), choose a second row of common label
\(Y_i\). A completing column for \(p,s\) must give all
their neighbors indices in
\(W_i\cap(S\cup D_*\cup\{i,j\})\), by exchanging the
assignments. The limiting strict gap for the completing
column rules this out for sufficiently small \(\eta\)
and large \(n\). Thus all columns coincide. A clique
in the full row union of links now lifts by the same
argument, using its own witnessing row for each pair.
The rest of the data descend by Section~\ref{sec:columns},
contradicting the retained obstruction.

\subsection{The bound on phased rows}

Suppose the varying coordinate is phased, so that
\(D_H\ge dn\). Recall that \(h_*=\lceil1/(3x)\rceil\ge2\).
Since \(x\) is irrational, for large \(q\) we have
\begin{equation}\label{eq:short}
                3(h_*-1)(b+1)<Q.
\end{equation}
For phase \(r\) let \(I_r\) be the set of collapsed
positions of fine indices frequent in some surviving
column on \(H_r\). Fix a reference column on this class
and put at \(A\in I_r\) mass \(\mu_r(A)\) equal to
the number of rows of the reference column at that
position. At most \(q\) of its \(Y\)-rows are omitted.
If \(*\in I_r\), let \(j_r\) be the last index of \(S\)
frequent in some such column.

For each \(A\in I_r\) take the interval \(J_{r,A}=(A,A+b]\)
on the shortened circle. Include its left endpoint only
if \(A=*\) and \(j_{r+1}\) exists and is strictly later
than \(j_r\). We claim that
\begin{equation}\label{eq:demand}
          \mu_{r+1}(J_{r,A})\ge D_0:=dn-q^2-2q>0 .
\end{equation}
Take a column witnessing frequency at \(A\), using \(j_r\)
when \(A=*\). In a self-completion the neighbors of the
frequent pair move forward by at most \(b\) steps after
collapse. Any zero step excluded by the endpoint convention
must come from a later index in \(S\) occurring at most
once in that completing column. This costs at most \(q\)
rows. Comparing to the reference column costs \(q^2\)
more, and passing to \(I_{r+1}\) at most \(q\) more.

We show \(\mu_r(I_r)\ge h_*D_0\) for every phase.
Consider all the intervals arriving from phase \(r-1\).
If they cover the circle, the gaps between consecutive first
points are at most \(B=b+1\). Starting at any first point,
repeatedly take the first one at least \(B\) steps ahead.
The advance is at most \(2B\). This gives \(h_*\) disjoint
intervals, since
\[
       2(h_*-1)B+B\le 3(h_*-1)B<Q .
\]
Use \eqref{eq:demand} on these intervals.

Otherwise cut at an uncovered point and intersect with
the linearly ordered set \(I_r\). If the total mass were
less than \(h_*D_0\), at most \(h_*-1\) points would
meet all the intervals. Indeed take the last point of
the interval ending first, remove every interval hit by
it, and repeat. The intervals selected are disjoint on
\(I_r\), so \eqref{eq:demand} bounds their number.
Call the resulting set \(T\subset I_r\). Starting from
any point of \(T\), follow its interval to a point in
\(I_{r+1}\), then similarly to \(I_{r+2}\), then use
the hitting property to return to \(T\). Each of these
three steps advances by at most \(b\). They cannot all
be zero, since that requires strict increase of the
indices \(j_r\) all around the three phases. Repetition
gives a return to the same point within \(|T|\) such
blocks, with total advance positive and at most
\(3b(h_*-1)<Q\). This is impossible.

There are also at least \(dn\) zeros and \(dn\) ones
in each row class. Thus
\[
                   n\ge 6dn+3h_*D_0 .
\]
For fixed large \(q\) and sufficiently large \(n\) this
contradicts \(d>1/(6+3h_*)\).

\subsection{Constant phases and sharpness}

Changing coordinates one at a time within a phase shows
that the coarse label depends only on the phase. If a
phase is all 0 its successor is all 1, by completing
two zeros. A phase of ones similarly forces its successor
to be \(Y\). A phase of color \(Y\) has \(q+1\) pairwise
compatible tuples, so a repeated fine index forces its
successor to have color \(Y\) as well. Hence every phase
has color \(Y\). Prune any fine index eliminable at a
cost of one entry per coordinate, at most \(q\) times.
Any two surviving indices can occur compatibly and have
a surviving completion. Thus all are comparable and a
maximal one used twice forces a larger one, a contradiction.
This finishes the product exclusion. Section~\ref{sec:obstruction}
uses only the strict sampling slack \(\theta_0<\theta\)
and positive phase sizes, so it applies at this threshold.

For the matching lower bound take \(J=\infty\). In each
phase put one class of zeros and one of ones. Choose
\(3h_*\) ordinary indices \(i_j\) in cyclic order at
nearly equal spacing with every successive distance at
most \(b\). This is possible since \(1/(3h_*)<x\)
and \(|S|=o(q)\), by shifting the equal spacing away
from zero. Put a class of \(Y_{i_j}\) in phase \(j\bmod3\).
Let each of these \(6+3h_*\) classes have size \(m\).
Take all triples of forms \(001,11Y,0Y_iY_j\) with
\(i\ne j\) in the last type, subject to phase sum 1.
Also take the triples \(Y_{i_j}Y_{i_j}Y_{i_{j+1}}\)
with indices cyclically continued. These satisfy both
the phase condition and the pure rule. No data on special
labels are needed, so the graph is in \(\C\).
Pairs \(00,01,11,1Y\) have at least \(m-1\) completions
in the prescribed output phase. Pairs \(0Y\) have an
available different index since \(h_*\ge2\). Different
indices see a zero class, and identical indices see their
successor class. Thus the ratios tend to \(\theta_*\).
By pullback no \(P\) outside this class can map to
these graphs, even as single phased factors. This proves
sharpness for the construction without a link restriction
and completes Proposition~\ref{prop:small}.

\section{The rest of the three-uniform spectrum}\label{sec:all3}

The transformations in~\cite[Theorem 15.1]{High} are stated
for rational inputs with prescribed tests. For clarity we give
the extension needed here. It uses the product part of that
proof, replacing its rational tests by
Lemma~\ref{lem:obstruction}.

\begin{proposition}\label{prop:extend}
Let \(a\in\{3,4,5\}\), \(0<y<1/(a-1)\), and
\(g=(1+y)/a\). If \(y\) has an ordinary realization for \(a=3\),
or a realization with alignment for \(a=4,5\), then \(g\)
has the corresponding realization.
\end{proposition}
\begin{proof}
For \(a=4,5\) prescribe \(\theta\) for the conclusion, and
choose \(1/5<\theta'<\theta_0<\theta\) with \(\theta'<g\).
Use an input \(F\) with alignment at \(\theta'\). For \(a=3\)
omit these phase parameters and take the ordinary input.
Use the palette \(B_a\) on \(\mathbb Z/a\mathbb Z\)
from~\cite[Section 15]{High}. It allows \(iii,\ i,i,i+1\)
and all distinct triples for \(a=3,4\). At \(a=5\) use just
\(i,i+1,i+3\) among the distinct triples. Forbid a homomorphism
of \(F\) into any one label. This last condition excludes
finitely many labeled subgraphs, the possible homomorphic
images, and the whole class is closed under pullback.
Use equal parts with the input examples inside. Every
monochromatic pair sees the next class and the internal
neighbors, and every mixed pair sees at least two classes up
to the entries of the pair. This gives the lower bound.

If the limiting minimum codegree ratio is \(g'\ge g\) and the
label proportions tend to \(u_i\), each positive \(u_i\) gives
\[
                       u_{i+1}+y u_i\ge g'
\]
by the definition of \(\gamma(F)\). Since \(g>y\), all classes
are positive. Summing gives \(g'=g\), with equality in each
inequality. The differences \(u_i-1/a\) have multiplier \(-y\)
around the circle, so all vanish. For two distinct labels
\(b,c\) some \(i\) has \(|M[i,b]\cap M[i,c]|\le1\), by
the palette check in~\cite[Section 15]{High}. Thus
\eqref{eq:separate} holds since \(g>1/a\). Take
\(\mathcal A=\C\) in Lemma~\ref{lem:obstruction}. We have
obtained ordinary factors of arbitrarily large fixed order
at ratio at least \(g-\eta\) containing a prescribed subgraph
of bounded order outside \(\C\), as required in
Section~\ref{sec:obstruction}.

We spell out the use of the product argument so that the
dependence on the input and the independent order bounds
are explicit. Choose \(d<g\) sufficiently close to \(g\),
above \(1/a,y\) and also above \(\theta'\) when present.
The balance estimate just proved holds with arbitrarily
small error for sufficiently large subgraphs in \(\C\)
of order at most \(n\) with minimum codegree at least \(dn\),
also forcing their order to be close to \(n\). This follows
from the same inequalities with \(\sum u_i\le1\).
Choose the constants in~\cite[Section 15.2]{High} with
this \(d\) and then take \(\eta\) smaller than half the
sampling slack there.

For the ordinary product apply the exclusion argument
of~\cite[Section 18]{High}. Its initial choice is a product
with as few factors as possible among counterexamples of
large minimum factor order. One factor is excluded by its
prescribed subgraph. In any chosen factor sample rows with
that subgraph retained. Their order \(n\) can tend to infinity
so slowly that \(a^n\) is negligible compared with all factor
orders and that the phase projection in
\cite[Proposition 16.2]{High} applies to every phased row
subgraph of order at most \(n\) for \(a=4,5\). These are
exactly the two uses of the ordinary factor preparation.
The support classification of~\cite[Lemma 17.1]{High} and
the common return time of~\cite[Lemma 12.2]{High} concern
only the palette and the lower bound \(d>1/a\).
In the nonconstant case Sections 18.2--18.4 of that proof
recover a coloring on all sampled rows, contradicting the
prescribed subgraph. The homomorphism of \(F\) needed there
exists in each retained transverse factor since its ratio
is at least \(d>y\). In the nearly constant case Section 18.5
projects to a shorter product, using the same inequality on
the remaining rows. The phased possibility in Section 18.1
uses Proposition 16.2 with \(d>\theta'\). These steps use
no test at \(y\) or \(g\).

Finally for \(a=4,5\) use \cite[Proposition 16.2]{High}
with \(A_0\) at \(\theta_0>\theta'\) to remove the aligned
factor from a putative coloring. This proposition uses the
input homomorphisms on large ordinary factors at ratio
\(d>y\) and on aligned products at ratio at least \(\theta'\),
both supplied here. The ordinary orders are taken large
after \(A_0\) is fixed. We obtain the required product
exclusion, giving the result by Section~\ref{sec:obstruction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorems~\ref{thm:degree} and~\ref{thm:uniform} give
\(\mathfrak T\subseteq\LL\), and \eqref{eq:families} gives
the finite-family assertion. For uniformities at least
four use Proposition~\ref{prop:four} and
Lemma~\ref{lem:join}, starting with a single edge for
density zero. This also covers \(1-1/h\) for integers
\(h\ge2\). Each inverse join on a target
strictly above \(1/2\) subtracts one from its complementary
reciprocal \(1/(1-g)\), so any irrational target eventually
lies in \((0,1/2)\). All steps preserve \(\LL_c\).

For \(k=3\) all rational values are covered by
\cite[Theorem 1.1]{High}. For irrational targets in \(\LLlt{2}\)
it suffices, by Lemma~\ref{lem:join}, to consider \((0,1/2)\).
Between consecutive reciprocals \(1/a<g<1/(a-1)\) for
\(a=3,4,5\), pass to \(y=ag-1\). This inverse preserves
membership in \(\LLlt{2}\) and irrationality and gives \(0<y<g\). While
the same \(a\) is used, the distance to \(1/(a-1)\) is
multiplied by \(a\) at every step. Thus after finitely many
steps the target lies below \(1/5\). Apply
Proposition~\ref{prop:small} and reverse the steps by
Proposition~\ref{prop:extend}. The steps with \(a=4,5\)
use only inputs below \(1/3\) and keep alignment, and the
steps with \(a=3\) require only ordinary realization.

This proves the single-graph bounds. Since
\(\LL=\bigcup_{c>0}\LL_c\), every member of \(\LL\)
occurs in every sufficiently large uniformity, proving the
equalities.
\end{proof}

For example, an irrational value in the four-color interval
is \(g=\sqrt{2}/5\). Its inverse \(4\sqrt{2}/5-1\) lies
strictly between 0 and \(1/5\). A single use of the
construction of Proposition~\ref{prop:small} gives the input
graph, with the phase property needed for the four-color
step. Inside each of four equal classes the input gives rate
\(4\sqrt{2}/5-1\). Adding all neighbors from the next class
contributes the other \(1/4\) in the full graph, giving
\(g\) on the limiting minimum.

\section{Degrees of fixed codimension}\label{sec:degree}

Write \(\Pi_\ell^k\) for the set of densities \(\pi_\ell(F)\)
of single forbidden \(k\)-graphs. Tang and Zhou~\cite[Section 6,
p.~15]{TZ} ask about all rational values for each
\(k>\ell>1\). We give the precise ranges here where the
codegree realization yields the larger approximation class.
The combinatorial transfer for this application is from
\cite{Degree}. We verify its variable inputs, including
the exceptional small parameters.

\begin{theorem}\label{thm:fixed}
For \(k>\ell\ge4\) let \(s=k-\ell\). There is a constant
\(c_{k,\ell}<1\) such that
\[
       \LLlt{\ell}\cap([0,1/2]\cup[c_{k,\ell},1))
                              \subseteq\Pi_\ell^k .
\]
When \(s\le\ell\) one has
\(\LLlt{\ell}\subseteq\Pi_\ell^k\).
\end{theorem}
\begin{proof}
For \(s=1\) this follows from Theorem~\ref{thm:main}
since \(\ell+1\ge5\). The algebraic cases are covered by
\cite[Theorem 1.1]{Degree}. Suppose \(s\ge2\) and the
target \(g\in\LL_c\) is transcendental, where \(0<c<\ell\).
The product criterion of \cite[Proposition 2.2]{Degree}
has no arithmetic hypothesis. To specify its use, one
tests candidate colors first against allowed weights,
so that each rejection at this step needs just one edge.
After weights have forced the colors, a failed restriction
on a shadow is witnessed by one edge per forbidden shadow
edge, with isolated vertices dropped. In the coordinate
argument a small color class in a factor is trimmed before
counting varying coordinates. Only the conclusion on that
trimmed product is needed, since the criterion retains
a forbidden subgraph after bounded deletions. Likewise
in an auxiliary link only components containing edges
are needed. These conventions leave all numerical
parameters unchanged. The only variable single
codegree inputs of Sections 4--6 there are in uniformity
\(\ell+1\), and every one in \(\LL_c\) is now available.

For a positive increasing change on a rational interval
about the input, a bounded derivative and polynomial-time
evaluation to absolute error \(2^{-m}\) on dyadics of
\(O(m)\) bits suffice to preserve \(\LL_c\). Clip,
truncate, shift precision by a constant, subtract the
certified evaluation error and round down as before.
In particular the positive rational rescaling by
\(1/T_s\), \(T_s=(1-1/s)^{s-1}\), is available on its
range of use. In codimension two the second construction
uses two equal codegree inputs \(2g-1/2\) for
\(1/4\le g\le1/2\), and the upper half uses inverse
joins. For \(s\ge3\) the subsequent construction also
uses values in codimension two, now available over the
whole interval.

For the remaining change of variable the construction uses
a fixed positive rational \(v\) and the maximum
\[
       g=\max_{0\le a\le1}\{vP_1(a)+\theta P_2(a)\},
       \qquad P_i(a)=\binom si a^i(1-a)^{s-i}.
\]
With \(x=sa\) at the maximizer its parameters satisfy
\[
 \theta=v\frac{2(s-x)(x-1)}{(s-1)x(2-x)},\qquad
 g=v\frac{P_1(x/s)}{2-x},\qquad 1\le x<2 .
\]
Both increase strictly with \(x\). On a compact interval
about the particular interior solution the inverse
\(g\mapsto\theta\) has bounded derivative, since the
derivative of the maximum with respect to \(\theta\)
is \(P_2(x/s)>0\). It is computable from rational arguments
to \(m\) places in polynomial time by bisection on \(x\),
using exact comparisons of rational values. Clip to a
smaller interval and round down as before. Thus this
change also preserves \(\LL_c\).

Indeed the first coefficient \(v\) is either one or
\((m)_{s-1}/m^{s-1}\) for a fixed integer \(m\), with
\((m)_j=m(m-1)\cdots(m-j+1)\). The interval covering
argument of \cite[Section 5]{Degree} uses continuity and
strict inequalities on these ranges. Its algebraicity
step is replaced by the preceding inversion.

At \(\ell=5\) the additional fixed parameter \(1/5\)
is already available in the initial interval of the same
codimension by \cite[Section 4.1]{Degree}. For
\((\ell,s)=(4,3)\) the extra crossing construction in
\cite[Section 6]{Degree} uses
\[
     a=g^{1/3},\qquad
     \theta=\frac{a}{3(1-a)}-\frac{1-a}{a},\qquad
     \frac{\sqrt3}{1+\sqrt3}\le a\le\frac7{10}.
\]
The cube root and the expression for \(\theta\) are
increasing with bounded derivatives on a neighborhood of
the interior input. Use rational bisection for the cube
root. All transition endpoints are algebraic. This proves
the lower half, and for \(s\le\ell\) the transfer
\(\Psi\) of \cite[Theorem 2.9]{ADLY} finishes the proof.

For \(s>\ell\) use \cite[Section 7]{Degree}. Put
\(y=(1-g)^{-1/s}\), \(L=2^{1/s}-1\), \(j=s-\ell+1\).
In this coordinate the two transfers translate by one
and apply the map
\[
  D(y)=y(1+z_y),\qquad
  \sum_{i=j}^s\binom si z_y^i=y^{-s},\qquad z_y>0 .
\]
They come respectively from \cite[Theorem 2.6]{ADLY}
and \cite[Theorem 1.1]{Tree}. Let \(M\) be an integer
large enough that \(\binom sj^{-1/j} M^{1-s/j}\le L\).
Then \(D(M)-M\le L\). Starting with \([M,M+L]\)
from translation, the successive images overlap and
cover \([M,\infty)\), since \(D\) is increasing and
strictly above the identity. To check the derivative,
put \(P(z)=\sum_{i=j}^s\binom si z^i\). Differentiation
gives
\[
 D'(y)=1+z_y-\frac{sP(z_y)}{P'(z_y)}
 =\frac{j\binom sj z_y^{j-1}}{P'(z_y)}>0 .
\]
The last identity follows by canceling like powers.
The inverse therefore has bounded derivative on compact
interior intervals. To compare \(D(u)\) to a rational
\(v>u\), compare \(P(v/u-1)\) with \(u^{-s}\), using
exact rational arithmetic. Bisection and the same argument
for the changes to and from \(y\) show that each inverse
step, expressed on densities, preserves \(\LL_c\).
Only finitely many are needed for each fixed target.
This gives \(c_{k,\ell}=1-M^{-s}\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:degree}]
For a fixed \(s\) and \(g\in\LL_c\) take
\(\ell\ge\max(4,s)\) with \(\ell>c\). Theorem~\ref{thm:fixed}
applies. Conversely every such density is in \(\LL\)
by Theorem~\ref{thm:degree}.
\end{proof}

\section{Effective local realization and arithmetic tests}\label{sec:effective}

A density known to belong to \(\LL_c\) may be given by
a program with a very long description. The alphabet of
the numerical construction can be fixed before that
description is available. The sizes of its forbidden
patterns and of the final product will depend on the
program. We show how to separate the two choices.

\begin{proposition}\label{lem:local}
Fix \(k\ge3\), a tape bound and a positive rational \(c\).
Assume \(c<k-1\).
We can enumerate open intervals with rational endpoints
in \((0,1)\), each with an algorithm, whose union contains
every irrational in \((0,1)\). For \(k\ge4\) the union
contains all of
\begin{equation}\label{eq:centres}
            (0,1)\setminus\{1-1/h:h=2,3,\ldots\}.
\end{equation}
On input of a program satisfying \eqref{eq:def} with
the tape bound, an explicit clock \(A2^{cm}\), and a value
in the interval, the algorithm returns a single \(k\)-graph
of that density.
\end{proposition}

The promise concerns the machine bounds and the location
of the value. There is no irrationality promise on the
input of the interval algorithm. In particular, any given
open interval contains such an interval after restriction.
To locate an input in the union, evaluate all branches to
increasing precision in parallel with the enumeration and
wait for an enclosure strictly inside one of its intervals.

\begin{proof}
We enumerate closed rational intervals of positive length
and finite certificates on them, returning their interiors.
We describe the checks and prove that certificates exist
near the stated centers. Fix the arity and tape bounds for
each use of Proposition~\ref{prop:system}, adding fixed
arithmetic tapes. Choose \(a\), the elementary tests, the
constants and the number of copies by the explicit bounds
in that proposition and Lemma~\ref{lem:exact}. All
these choices are effective. For a rational exponent we
can replace the clock by the integer bound
\(A2^{\lceil cm\rceil}\).

\medskip
\noindent\textit{Reductions of the target.}
Use inverse joins to enter \((0,1/2)\), with strict
interior conditions. For triples apply the inverse steps
of Proposition~\ref{prop:extend} to enter \((0,1/5)\).
All such choices are strict for an irrational center.
We use \(J=\infty\) and \(\xi=g/(1-2g)\) there.
For the needed alignment rates use only
\(1/5<\theta_0<\theta<1/3\). At each lifting step take
the rate for the input strictly below the lower endpoint
of the new target and the rate for the output, and
strictly above \(1/5\). All choices can be made rational
on a small interval.

For \(k\ge4\) use Proposition~\ref{prop:four}. At a
reduced center \(p\in(0,1/2)\) choose the fixed quadratic
\(X_B>p/(1-p)\) in that proof. For nearby reduced targets
\(g\) use
\[
                     X_A(g)=gX_B/(X_B-g).
\]
We enumerate both quadratic fields, all permitted choices
of \(X_B\), and all nonnegative numbers of joins on triple
shadows, checking the strict interval conditions directly.
At the center both core targets are irrational, even
when \(p\) is rational. Use the same \(a\) for the two
systems and take \(N>4C\) for the error bounds in
Section~\ref{sec:four}, using the common small-error
threshold and the larger losses from recovering the
individual systems. Indeed the proof of
Lemma~\ref{lem:twotrees} uses the sum of the two
numerical errors in Proposition~\ref{prop:system} and
the output row costs at most \(e_{A,l}\).

All these maps on the indicated intervals are increasing.
Check interior inequalities and bound derivatives using
endpoints. Coefficients may be quadratic algebraic.
Ordered comparisons of the resulting algebraic constants
are effective. Values on dyadics of \(O(m)\) bits can
be enclosed to \(m\) places in polynomial time by rational
bisection and interval arithmetic, as each denominator
is bounded away from zero on the interval. The argument
after Lemma~\ref{lem:dense} supplies the programs, with
explicit time bounds. For the final decreasing map to
\(\beta\) round upward after applying the map to a lower
approximation.

\medskip
\noindent\textit{Window certificates.}

Enumerate the integers, label placements, auxiliary sets
and row moves of Section~\ref{sec:code}, including
the change from \(g\) to \(\xi\) for the small triples.

Check the determinant and ordering, and
check \(0<b-q\xi<h\xi-a\) at both endpoints. Interpret
all windows, sets and moves as finite incidence vectors.
In particular the base set has indicator equal to the
initial window plus the signed window differences of the
chosen moves. Check all required memberships, fresh
endpoints and disjointness conditions. For a group \(j\)
the symmetric difference of the \(I_i\) of any two of its
labels is contained in \(E_j\), and each special \(I_i\)
contains \(w\). These checks imply the required identities
and error bounds for every \(\rho\ge\xi\).

All laws with \(v(W_i)\ge\xi\) for every \(i\) are convex
combinations of the \(q\) laws from \eqref{eq:inverse} at
\(\rho=\xi\) with \(f\) concentrated at a single index.
Each of these laws is affine in \(\xi\). Thus the strict
linear list inequalities of Section~\ref{sec:code},
including \eqref{eq:listgap}, can be checked at the two
endpoints on these \(q\) laws. In the lower law supported
at \(w\) in the slack coordinates require also
\[
 v\bigl((S\cup T)^c\bigr)>\xi
             \quad (|T|\le r-1).
\]
This ensures the ordinary completions in the dense
construction, and suffices at \(0Y_i\) in the small triple
case. For triples also require \(3(b+1)<q-|S|+1\) and
the endpoint compatibility for the special indices.

For the small triples check a forward comparison range
\(s_0\ge b\) with \(3s_0<q-|S|+1\), checking the
original comparisons and the collapsed edge types on
the finite relaxed lists. Require a rational
\(0<\omega<\min g/(1-2g)\) on the interval.
Write \(W_i^+\) for the enlargement of \(W_i\) by
\(|S|\) at both ends. Check the following implication
for probability laws on the \(q\) indices by rational
linear programming.
\[
\begin{split}
 &v(W_i^+)\ge\omega \quad\text{for every }i\\
 &\quad\Longrightarrow\quad
 v(\mathcal R)>1/3,\qquad
 v\bigl(W_i\cap(S\cup D_*\cup\{j,l\})\bigr)<\omega
                  \quad\text{for every }i,j,l .
\end{split}
\]
Equivalently check infeasibility of each closed
violation. This suffices in \eqref{eq:wide3} and the
argument excluding repeated changes, since the lower
bound there will be strictly above the checked rational
threshold. In the phased argument use \(h_*=2\) in
\eqref{eq:short} and the subsequent count. This suffices
since \(1/5>1/12\). These checks give product exclusion
even at rational inputs in the certified interval.

To see existence of these certificates near any irrational
center, use the convergents after \eqref{eq:families} at
that center. Their arithmetic and geometry do not require
an approximation machine for the center. For small triples
put \(x_0=g_0/(1-2g_0)\)
at the reduced center and choose
\(\omega\in(x_0-1/q,x_0)\) rational. If the linear
program check failed along arbitrarily large \(q\), a
sequence of violating laws would have a weak limit assigning
at least \(x_0\) to every closed arc of length \(x_0\).
The irrational arc argument forces length measure,
contradicting the strict gap for the limiting set or the
half-interval bound. Here the extra two indices and the
shrinking interval \(S\) have vanishing mass, uniformly
in their positions. All remaining comparisons hold strictly
at sufficiently large \(q\), by the same laws and placements
as in Section~\ref{sec:code}. The combinatorial tests are
independent of the input. The strict comparisons persist
on some closed rational interval containing the center in
its interior.

\medskip
\noindent\textit{Witnesses and auxiliary graphs.}
For the dense construction choose a rational
\(\eta>0\) with \(\xi_{\min}-2\eta>a/h\), where
\(\xi_{\min}\) is the lower endpoint for \(\xi\).
Choose \(m\) large enough for the sampling bound, with
\((r-2)q<\eta m\). If a sample labeling at ratio at least
\(\xi_{\min}-\eta\) obeys the pure rule, delete every
label occurring fewer than \(r-1\) times. In the remaining
sample every positive label has a pure root and its window
has relative mass at least \(\xi_{\min}-2\eta\). Full
support follows from the cycle argument. Thus no label was
missing or deleted. For example it suffices also to have
\(m>10r/\eta\) and \(2m^{r-1}\exp(-\eta^2m/4)<1/2\).
Use the displayed bound for \(M_0\) in Lemma~\ref{lem:dense},
after constructing the discrete prohibitions of the input
program. The list of graphs outside the dense class to
that order is decidable by exhaustively labeling them
and testing their edges and discrete rules.

For a completion choose \(Q\), a rational tolerance and
a grouping keeping \(S\) together, checking that the
proportions in the lower law meet the tolerance strictly
at both endpoints. In the triple case use \(Q\) a power
of three and require the bound of
Lemma~\ref{lem:tournament} to exceed the upper endpoint
of the input to that lemma. In the higher case check
\(1-2/Q-2\eta'\) with \(\eta'\) the tolerance in
Proposition~\ref{prop:many}. These tests succeed for
sufficiently large choices, by Lemma~\ref{lem:dense}.
In each triple join of Proposition~\ref{prop:complete}
take a rational exclusion rate \(s>0\), using half that
rate for the preceding class. The additional four-graph
of density in \((0,s/2)\) can itself be obtained without
joins. Take a fixed quadratic irrational
\(0<\xi'<\min(s,1/2)\), the dense construction at \(\xi'\),
the tournament completion and the two-family product
search below at \(\xi'/2\). This needs no further
four-graph. Positive rational lower bounds for surpluses
and the required map sizes then follow successively from
the strict inequalities in Proposition~\ref{prop:complete}.

\medskip
\noindent\textit{Effective obstruction bounds.}
After the program is given, the target at each step is
computable by evaluating all branches. Finite membership
is decidable. For triples apply the following procedure
to the relaxed vertex class in Lemma~\ref{lem:threshold}
and to the class in Proposition~\ref{prop:extend} at the
later steps. Suppose the limiting
hypotheses used above hold at a computable positive
threshold \(b'\), in a hereditary class of labeled triples
defined by bounded decidable rules. One can find a rational
\(\tau>0\) and a large \(m\) so that on all members of
order at least \(m\) of ratio \(b'-4\tau\) or higher,
all labels have mass at least \(5\tau\) and all requisite
intersection bounds hold with upper bound \(b'-5\tau\).

Indeed search for \(\tau,m\) and a rational
\(\hat b\) within \(\tau/10\) of \(b'\). Test at order
\(m\) that every labeling in the class at ratio at least
\(\hat b-6\tau\) has all masses above \(7\tau\) and the
required intersections below \(\hat b-7\tau\). A large
enough \(m\) also permits sampling down to that order
with loss less than \(\tau\) in normalized degree and
in each listed mass or intersection. This follows by
conditioning on the sampled pair for the degree bound,
using the hypergeometric tail bound and a union bound.
For example require \(m\ge 10/\tau\) and
\[
          2(m^2+2^a)\exp(-\tau^2 m/4)<1/4,
\]
where \(a\) is the alphabet size for vertices. All subsets
of labels are then covered. Search succeeds by compactness
of the limiting laws as \(\tau\) decreases, and sampling
proves the asserted margins for all larger orders. Strict
comparisons with the computable threshold are needed only
to verify the accuracy of \(\hat b\).

Take a sample at ratio \(b'-\tau\) such that all but
\(\tau n\) outside vertices have at least
\((b'-2\tau)m\) neighbors in it with each sampled vertex.
Increasing \(m\) to make \(2m\exp(-\tau^2m/4)<\tau/4\)
suffices by the same bound and Markov's inequality.

Also require \(5\tau m\ge 2k\) with \(k=3\) here.
The explicit formula of Lemma~\ref{lem:obstruction} now
gives the required bound.

\medskip
\noindent\textit{Products for triples.}
Given this bound, enumerate rational sampling thresholds
strictly below the desired computable density and finite
factor orders. Require that a sample of the ordinary order
retaining any one bounded witness in a sufficiently large
host of ratio at least the target has positive probability
of meeting the threshold. With slack \(\sigma>0\) certified
below the difference, a witness bound \(M'\) and ordinary
order \(m\), it suffices to take
\[
      m> 10(M'+2)/\sigma,\qquad
                  2m^2\exp(-\sigma^2 m/4)<1/2.
\]
Condition on the retained vertices and each possible
sample pair to obtain this estimate. For alignment use
rational phase thresholds separated from the required
rate and impose the same sampling bound without a witness.
Build the products of Section~\ref{sec:obstruction} for these
parameters, requiring nonempty factor lists, and test
nonmembership of the product in \(\C\) by finite search.
The exclusion proof guarantees termination. Every success
gives the required exact density by the lower construction
and the sampling and blowup argument, regardless of which
orders succeed first.

The steps \(y\mapsto (1+y)/a\), \(a=3,4,5\), use the
same search with the class of~Proposition~\ref{prop:extend}.
Its extra rule excludes a homomorphism of the input graph
into any one part, a decidable condition with violations
bounded by the order of the input. Its limiting law at the
new threshold is uniform and the separation gap follows
from \(g>1/a\) there. Thus the preceding effective witness
argument applies. For \(a=4,5\) one chooses a rational
input alignment rate strictly between \(1/5\) and both
the output rate and the target, as in that proof, and
includes the aligned factor. For \(a=3\) it is omitted.
These finitely many rates can be fixed on a smaller
interval. The join \(\Psi\) is explicit by
Lemma~\ref{lem:join}.

\medskip
\noindent\textit{Products in higher uniformities.}
We spell out the search for the transfer of
Theorem~\ref{thm:transfer}. The two finite families and
all completion classes in the construction are now given.
Membership in a completion class is decidable by finite
labeling, including the choices of partition and maps and
the exclusion of the additional four-graph when a triple
join is used. For an unused condition take the edgeless class.

Write \(b'\) for the target of the transfer and choose a
rational \(d'\) between the product exclusion rate and
\(b'\). Enumerate large base sizes \(m\), and form the
product of the graphs with a base of size \(m\) at ratio
\(d'\) satisfying condition \((*)\) of
Section~\ref{sec:transfer}. This finite test checks
nonextendibility of the remaining base colorings on
subgraphs connected to the base through one link.
For precision the order cutoff of that construction is
\[
  m+3^m H_0(D_0+1),\qquad
  H_0=\max\bigl(\{k\}\cup
       \{|V(F)|+(k-3)|E(F)|:F\text{ in either family}\}\bigr),
\]
where \(D_0\ge3/d'\) is an integer. It suffices for the
sample to meet every component of the link of each
sampled \((k-2)\)-set at least \(k\) times, as well as
to meet the degree requirement. With \(0<\sigma<b'-d'\),
impose
\[
 m>10k/\min(\sigma,d'),\qquad
  2m^{k-1}(1+1/d')\exp(-m\min(\sigma,d')^2/4)<1/2 .
\]
The conditioned hypergeometric bounds apply since each
component has at least \(d'n\) vertices and there are at
most \(1/d'\) components. Hence the bounded obstruction
argument of that theorem works for this cutoff. Test
that the list is nonempty and the product has no partition
in the lower class of the theorem, including the two
internal conditions. This is decidable and succeeds for
all large enough \(m\) by the product exclusion in that
proof. Success gives both bounds. The product cannot be
a subgraph of a lower example, and the obstruction property
and blowup argument give the upper bound.

\medskip
\noindent\textit{Certificates for the two trees.}
The preceding product search is needed, in particular,
to construct the auxiliary four-graphs for triple joins.
For the final product in Proposition~\ref{prop:four}
we give the additional checks. Only the fixed side
requires a forbidden family, namely \(\F_B\).
We have already specified all the core windows, numerical
rules, completions and join parameters. The new bits
use private sets of labels, a finite check. Write
\(d'_i=q_i+j_i\) and let \(O_l\) be the allowed output
labels of a monochromatic anchor root of label \(l\)
on side \(i\), under the basic rules. For a probability
law \(\mu_i\) on that side the basic bounds at \(\rho_i\)
are
\[
           \mu_i(O_l)\ge\rho_i\qquad
                         \text{whenever }\mu_i(l)>0 .
\]
We describe two finite tests on a closed target interval.
They are first-order real polynomial conditions with
algebraic coefficients, decidable by quantifier elimination
over real closed fields. All rational expressions are
used only with positive denominators.

First, for all targets and pairs of rates with
\(g\le\rho_i\le1,\ \rho_B\le X_B\) and
\(1/\rho_A+1/\rho_B<1/g\), consider all laws satisfying
the basic bounds. Require full support, \(T_{\min,i}>0\),
\(d_{\min,i}>a_{0,i}/h_i\) and
\(t_{\min,i}<h_i d_{\min,i}-a_{0,i}\) in the notation of
Section~\ref{sec:four}. Require that the two inequalities
\[
  \beta_B-z_B\le(2C/N)R_B,\qquad
  \beta_A-z_A\le(2C/N)(R_A+R_B)
\]
never hold together, computing \(z_i,R_i\) from the
conditional core laws as there. This test gives the upper
bound by the same numerical argument. It succeeds near
the center. Indeed \eqref{eq:rates4} holds with
\(K=1/(\min X_A)^2\), using the minimum over a small
interval about the center. The bound
\(\Delta\le b_A/q_A-\xi_A<1/q_A^2\) then keeps
\(d_{\min,B}\) in a fixed open neighborhood of \(\xi_B\)
satisfying the strict requirements. One may bound \(K_B\)
in \eqref{eq:loss} there before choosing \(q_A\).
The contradiction from \(q_A^2>K_B\) persists throughout
a sufficiently small interval, since the determinant
and \(0<t_i(\xi_i)<M_i(\xi_i)\) conditions persist.

Second, choose a rational \(\tau>0\). For all targets
and all rates in \([g,1]\) with reciprocal sum \(1/g\)
and \(\rho_B\le X_B+\tau\), consider all pairs of laws
satisfying the basic bounds at \(\rho_i-2\tau\).
Require all masses to exceed \(\tau\). Put
\[
             L_i=\sum_l \bigl(\mu_i(O_l)-\rho_i\bigr).
\]
For every two different anchor lists, and also for
the two lists of either value at each symbol type on
this side, require their intersection to have mass less
than \(\rho_i-L_i-\tau\). The symbol lists include
the block labels. At the center with \(\tau=0\), the
basic bounds on \(A\) give \(\rho_A\le X_A^+\).
Thus \eqref{eq:pin4} and the intersection estimates
following it give all the strict requirements.
Here \(L_i\) is exactly \(L\) in that identity.
The basic bounds define a closed condition, including
at zero masses. Compactness gives success with some
positive \(\tau\) on a small closed interval. This
proves existence for both tests simultaneously. All
the orders, sets, rates and intervals needed in the
search can be enumerated using rational or finite data.

We explain how the second test bounds the witness size.
Above the target by any fixed excess, either a weight
violation or a forbidden \(B\)-shadow is present, or the
baseline rates of Lemma~\ref{lem:weak} satisfy the tested
conditions for all sufficiently large orders. Take a
sample of fixed size \(m\) within each shadow at ratio
at least \(\rho_i-\tau\), retaining a witnessing edge
for each sampled shadow edge. The sampling bounds above
suffice with \(m>10k/\tau\),
\(2m^{k-1}\exp(-\tau^2m/4)<1/2\), and also require
\(m\tau>k\max_i d'_i\). In any basic labeling discard
the labels occurring fewer than \(r_i-1\) times on
each side. The remaining laws satisfy the tested bounds
at \(\rho_i-2\tau\), so no label could have been discarded.
For any assignment from the anchor lists, the full laws
satisfy the basic bounds at \(\rho_i\). The intersection
margins therefore cover the loss of unpinned vertices
and the bounded sample exceptions.

For an explicit order bound put \(D'=d'_A+d'_B\) and
\(J'=\sum_i(r_i-2)d'_i(d'_i-1)\). With the discrete
prohibitions now specified, compute an upper bound
\(W\ge k\) on the vertices in a fixed-label certificate
or an auxiliary failure. One may start with the maximum
number of variables in one prohibition or edge rule,
add \(3k\) per bit occurrence for its root and rejections,
and a further \(2kD'\) per occurrence for witnesses
of forcing. Include the case of one bit with both
values rejected, and count all bit occurrences used to
read the antecedents as well. Increase \(W\) to include
a copy of any member of \(\F_B\) and one witnessing
\(k\)-edge per edge of that copy. Set
\[
 \begin{aligned}
 K'&=W\left(1+D'\sum_{l=0}^{J'}(D'W)^l\right),\\
 L_1&=2m+2km^{k-1}+W\\
    &\quad +(D')^{2m}(1+kD')\left(
          K'+kD'\sum_{j=0}^k\binom{K'}{j}\right).
 \end{aligned}
\]
As in Lemma~\ref{lem:dense}, \(K'\) bounds the vertices
recorded in the search for each sample labeling. The
binomial sum budgets the auxiliary witnesses on these
vertices. The factor \(1+kD'\) adds the anchor
incidences needed to certify each pinned choice or
list. The extra vertices of an edge witnessing a shadow
incidence require only coarse colors, already given.
If a list is empty, use that single vertex and its
anchor incidences. This proves the asserted cutoff.

Finally repeat the base search with \(H_0=L_1\)
and with the path requirement of the proof of
Proposition~\ref{prop:four}. The weak conditions on the
forced vertices are decidable by checking a finite
list of shadow edges. Test exclusion of the product
from the strong class, including the internal graphs.
The proof of that proposition guarantees termination
and both density bounds. This completes the algorithm.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
The upper bounds follow from uniform computability
in Theorem~\ref{thm:degree}. Equality with a given rational, or
vanishing of a given polynomial, is a universal decidable
condition by certified approximation. Quantify over the
rationals or over nonzero integer polynomials.

Use Proposition~\ref{lem:local} in the prescribed interval.
Choose a rational \(p\in I\) and a positive dyadic \(r\)
with \([p,p+r]\subset I\). Given a machine, specify
the real \(p\) in case of nonhalting and \(p+r2^{-t}\)
if it first halts at step \(t\ge1\). Simulating a linear
number of steps gives polynomial-time approximations
with an explicit clock. Equality with \(p\) is therefore
\(\Pi^0_1\)-hard under the one-sided promise.

Take a fixed tape bound large enough for these reductions.
For instance one can simulate a program in a fixed encoding
on a fixed number of tapes with polynomial overhead by
scanning the entire configuration per step. Counting the
simulated steps and recording the outputs has a computable
polynomial bound in the program length and the number of
steps. Use \(c=1/4\), increasing the computable clock
constant to dominate this polynomial, and convert two-sided
bounds to lower ones as in Section~\ref{sec:main}.
Thus equality is hard at each rational in the enumerated
open set, in particular at every rational in
\eqref{eq:centres} for \(k\ge4\).

For the other assertions use \(\FIN\), the set of
programs enumerating finite sets. This is
\(\Sigma^0_2\)-complete. Finiteness means eventual absence
of new elements. For a predicate
\(\exists i\,\forall j\,R(x,i,j)\), at stage \(n\)
enumerate the least \(i\le n\) passing every test up to
\(j=n\), or \(n+1\) if none passes. This sequence is
eventually constant if the predicate holds and tends to
infinity otherwise.

Let \(e_j\) indicate that at simulation step \(j\) the
program has just completed the output of a new integer.
Use the real
\[
                       p+r\sum_{j\ge1} e_j 2^{-j!}.
\]
The sum is less than one. One can simulate through the
last \(j\) with \(j!\le m+O(1)\), using a list of the
completed outputs and computing factorials only up to the
cutoff. The omitted terms are bounded by a geometric
tail. This gives uniform polynomial-time approximations
with explicit clocks. A finite set gives a rational number.
For an infinite set, truncation at any late nonzero term
has denominator at most \(C2^{j!}\) and strictly positive
error at most \(2r2^{-(j+1)!}\). These estimates exclude
algebraicity. Indeed, evaluating a fixed integer polynomial at
the approximants gives a lower bound by the reciprocal
denominator to its degree whenever the value is nonzero,
while the derivative is bounded on the interval. This
proves both reductions.
\end{proof}

\section*{Acknowledgment}
I asked for a problem with a documented history of partial
results, a comparison with the strongest results on the
same question, and an extension whenever the method allowed
one. This led from the rational prescription problem to
prescribing individual real values and then to asking for
a converse to the approximation algorithm. I asked that work on the same extremal problem be
combined, leading to the present joint treatment of finite
families and single hypergraphs. Astra, an AI assistant
from OpenAI, identified the specific problems, developed
the constructions and proofs, checked the arguments and
sources, and drafted and revised the manuscript.

\end{document}